\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=160mm,top=25mm,bottom=27mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amssymb,mathrsfs,microtype}
\usepackage{enumitem}
\usepackage{hyperref}

\newcommand{\drafttitle}{Partition regularity of Pythagorean triples}
\hypersetup{hidelinks,pdftitle={\drafttitle},
 pdfauthor={James Leng (contributor)},
 pdfsubject={Hexagon 2612.11841v2, revised Sections 11 and 18}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\setlist{itemsep=0.15em,topsep=0.35em}
\title[Partition regularity of Pythagorean triples]{Partition regularity of Pythagorean triples}
\dedicatory{\normalsize\itshape Communicated by James Leng}
\date{December 2026. From \href{https://hexagonmath.org/2612.11841v2}{Hexagon 2612.11841v2}
(\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}), revised Sections 11 and 18}

\begin{document}
\pagestyle{headings}

\begin{abstract}
We prove partition regularity of the Pythagorean equation over the positive integers. Our proof builds on recent work on the partition regularity of Pythagorean pairs due to Frantzikinakis, Klurman, and Moreira, and the two-color partition regularity of Pythagorean triples due to Leng (obtained via ChatGPT 6-Astra). The main difficulty in passing from two colors to arbitrarily many colors is that control of pairwise correlations no longer suffices to guarantee monochromatic triples.
We address this by developing an ergodic-theoretic description of the remaining triple correlations, motivated by the methods behind the recent resolution of Rokhlin's conjecture. This allows us to translate the failure of monochromatic recurrence into a finite algebraic obstruction. We then rule out this obstruction by studying multiplicative maps into fields and local rings. The argument in positive characteristic combines the multidimensional Szemer\'edi theorem with bounds on inseparable degrees.
\end{abstract}
\maketitle

\tableofcontents
\medskip

\section{Introduction}
The partition regularity problem for the Pythagorean equation asks
whether every finite colouring of $\mathbb N$ contains a monochromatic
solution of $x^2+y^2=z^2$. For historical context and related homogeneous
quadratic equations, see Frantzikinakis~\cite{Survey}. The purpose of
this manuscript is to establish the following stronger recurrence statement.

Let $D=\mathbb Q_{>0}$ under multiplication. Write $\mathbb E_N$
for the uniform average over $1\le n<m\le N$ and put
\[
 P_1=2mn,\qquad P_2=m^2-n^2,\qquad P_3=m^2+n^2 .
\]

\begin{theorem}\label{thm:allcolours}
For every finite colouring of the positive integers there are
positive integers $x,y,z$ of the same colour with $x^2+y^2=z^2$.
More generally, if $C$ is any finite measurable colouring of a
probability-preserving $D$-system, then
\begin{equation}\label{eq:allcolours}
 \liminf_{N\to\infty}\mathbb E_N
 \,\mu\{x:C(T_{P_1}x)=C(T_{P_2}x)=C(T_{P_3}x)\}>0 .
\end{equation}
\end{theorem}

Frantzikinakis and Host~\cite{FH} developed higher-order uniformity
methods for multiplicative functions and obtained partition regularity
results for related quadratic equations. Frantzikinakis, Klurman and
Moreira~\cite{FKM} subsequently established partition regularity of
Pythagorean pairs and obtained monochromatic triples for colourings
arising from finite-valued multiplicative functions. These results do
not by themselves settle the arbitrary finite-colouring problem.
For two colours, Heule, Kullmann and Marek~\cite{HKM} established
the sharp threshold $7825$. The proofs of Leng~\cite{Leng} and
Wesley~\cite{Wesley} (both obtained via ChatGPT-6 Astra) use the identity
$4{\bf1}_{a=b=c}=1+ab+bc+ca$ for $a,b,c\in\{-1,1\}$.
For more colours the three pair probabilities leave room for
triples with three distinct colours. Our argument uses methods developed in the study of partition regularity of Pythagorean pairs \cite{FKM,FKM2}, and the
work on multiplicative actions and pretentious recurrence
in~\cite{Fr,FM}.

We adapt the method of sated extensions~\cite{Austin} and the
operator argument for Rokhlin's problem~\cite{OAI} to this weighted
joining. Theorems~\ref{thm:representation} and~\ref{thm:types}
describe conditional correlations by exact product relations among
orthogonal phase lines. Theorem~\ref{thm:obstruction} forces a
mismatch on a finite list of these lines if recurrence fails.
Theorem~\ref{thm:connectedgroups} constructs groups of labels in
which to test this condition. The arithmetic of their transport
is developed in Sections~\ref{sec:projective}--\ref{sec:deflift}
and applied in Section~\ref{sec:transport}. It rules out the
required mismatches for torsion-free groups and reduces torsion
to one scalar problem in each positive characteristic. We treat
that problem in Section~\ref{sec:sensors}. There we use
multidimensional Szemer\'edi to produce arrays of field elements.
Lemma~\ref{lem:frobslopes} forces large inseparable degrees along
one direction. Lemma~\ref{lem:transferaxes} and the multiplicative
law give a conflicting upper bound.

Two analytic estimates used in Sections~\ref{sec:mixed}--\ref{sec:weighted}
are proved later. Lemma~\ref{lem:scalartwist} uses only Bessel's
inequality and elementary prime estimates. The proof of
Lemma~\ref{lem:ldreplace}(1) uses the decomposition of
Frantzikinakis and Host~\cite{FH} as in Lemma~\ref{lem:atomic}.
The check on eight linear forms following the two rotations in
the proof of Theorem~\ref{thm:derivative} is algebraic. These
steps are independent of the weighted joining.

The proof uses measures and needs the whole partition in
Section~\ref{sec:obstruction}. A single set of positive measure need
not recur. For example, on the compact dual of $(\mathbb Q,+)$ with
Haar probability let $T_qx=q^2 x$. The set where $x(1)$ belongs to
$(1/3,2/3)$ modulo one has measure $1/3$ and never contains all three
translates, since $P_1^2+P_2^2=P_3^2$ and this arc is sum-free.

\section{AI use and methodology}
The proof (and this paper) was obtained via codex using ChatGPT 6.3-Astra on Persistent mode. The contributor asked ChatGPT-6.2 Instant how to prompt ChatGPT 6.3-Astra. The contributor prompted:

Finally, I'm interested in partition regularity of pythagorean triples. I'm in particular interested in an inverse theorem for correlations
\[\lim_{N \to \infty} \mathbb{E}_{m, n \in [N]}\int T_{m^2 + n^2}f,T_{2mn}g,T_{m^2 - n^2} h,d\mu.\]
in the style of Host-Kra. Attempt to formulate and solve an analogous "100\% finitary inverse theorem." Then use the solution to give an informed attempt at the inverse theorem. The inverse theorem is plausibly not required for a proof of partition regularity. If you find another method which bypasses it, pursue that route instead.

More information regarding this investigation can be found in \cite{GH}.\footnote{The cited github repository may contain numerous other relevant results.} A particularly amusing detail is that during the investigation, the contributor realized that codex was investigating the solution Rokhlin's conjecture \cite{OAI}, which seemed quite promising.
The contributor then had a different instance of codex download the transcripts of videos of Tao reading the solution Rokhlin's conjecture \cite{Tao1, Tao2, Tao3, Tao4} (which the contributor had been watching) and revise them for ChatGPT-6.3 Astra to ``distill" from.\footnote{The contributor makes no claims about whether this procedure helped or hindered codex's ability to solve this problem.}

\section{A reduction for arbitrary multiplicative actions}\label{sec:mixed}

Let $D=\mathbb Q_{>0}$ act by invertible measure-preserving
transformations on a standard probability space $(X,\mu)$. We write
$T_q U(x)=U(T_q x)$. For positive $u>v$ write
\[
 P_1=2uv,\qquad P_2=u^2-v^2,\qquad P_3=u^2+v^2.
\]
Unless specified otherwise, $\mathbb E_N$ denotes the uniform average
over $1\le n<m\le N$ and $u=m,\ v=n$. The coordinates of a test
$(U_1,U_2,U_3)$ always correspond to $(P_1,P_2,P_3)$ in this order.
We will also allow fixed \emph{grids and sectors}. Take
$u=Qm+a,v=Qn+b$ with $Q\ge1$ and $a,b\ge0$ integral, and restrict
$(m,n)\in[N]^2$ by $u>v$ and $u/v\in I$ for a fixed interval
$I\subset(1,\infty)$ of positive length. Normalize to mass one.
Write
\begin{equation}\label{eq:avg}
 \Lambda_N(U_1,U_2,U_3)=
 \mathbb E_N\int T_{P_1} U_1\,T_{P_2}U_2\,T_{P_3}U_3\,d\mu .
\end{equation}
With the absolute value on the difference of squares, the full box
off the diagonal gives the same average as the basic triangle, by symmetry.
The ratio $P_i/P_k$ is independent of a common dilation of $u,v$.
Likewise an extra common multiplier $k$ on $P_1,P_2,P_3$ has no effect
in \eqref{eq:avg}.

\subsection{Three spectral subspaces}
The compact dual $\widehat D$ consists of the completely multiplicative
phases $\xi$ on the positive integers, extended to $D$. Denote by
$\mathscr P$ the subgroup of pretentious phases (cf.~\cite{GS}), i.e.\ those for which
\begin{equation}\label{eq:pret}
 \sum_{p\nmid d}\frac{|\xi(p)-\chi(p)p^{it}|^2}{p}<\infty
\end{equation}
for a Dirichlet character $\chi$ modulo $d$ and $t\in\mathbb R$.
All phases outside $\mathscr P$ are aperiodic, meaning that
their averages on each fixed arithmetic progression tend to zero
(cf.~\cite[Proposition 4.1]{Fr}). Indeed a nonvanishing normalized
sum on a residue class yields a Dirichlet twist with nonzero
limiting mean on a subsequence, after dividing out a common
divisor and expanding in characters on the units. Thus
Lemma~\ref{lem:scalartwist} below gives \eqref{eq:pret}. For the classical mean-value perspective, see~\cite{GHS}.
Denote by $\mathscr F$ the subgroup
where equality $\xi(p)=\chi(p)p^{it}$ holds outside a finite set of primes.
These groups are Borel. For instance one can restrict $t$ to compact
intervals and the sum to a bounded sublevel set, then project compact sets
and take a countable union.

Use $\sigma_U$ for the spectral measure of $U\in L^2(\mu)$, so that
$\langle T_q U,U\rangle=\int \xi(q)\,d\sigma_U(\xi)$ with inner product
linear in the first argument. Let $\mathcal P$ be the factor whose $L^2$
space is the spectral subspace of $\mathscr P$. We recall the argument for this factor assertion
(cf.~\cite[Proposition 5.4 and Corollary 5.5]{Fr}).
Take $J=((1-\delta)N,N]\cap\mathbb N$, $0<\delta<1/2$.
For $U\in L^2$, the spectral theorem gives
\[
 \tfrac12\mathbb E_{m,n\in J}
   \|T_{M!m+1}U-T_{M!n+1}U\|_2^2
  =\int (1-|\mathbb E_{n\in J}\xi(M!n+1)|^2)\,d\sigma_U(\xi).
\]
This tends to $\sigma_U(\widehat D\setminus\mathscr P)$ in
successive $\limsup$ absolute error as $N,M\to\infty$ and
then $\delta\downarrow0$. Indeed off $\mathscr P$ this is
aperiodicity. On $\mathscr P$, for $M\ge d$, write
$\xi(M!n+1)=(M!n+1)^{it}W_n$. By Lemma~\ref{lem:conc} below
with $B=M$, $Q=M!$, $a=b=1$, $i=1$, the product $W_mW_n$
is approximated by a constant in mean square on $[N]^2$.
Hence $1-|\mathbb E_{[N]} W_n|^4$ tends to zero, and so does
the variance of $W_n$ on $J$, at a cost at most $1/\delta$
on restricting from $[N]$. The power has oscillation
$O_t(\delta)$ on $J$. Integrate by successive reverse Fatou.
The vanishing of the left side is preserved by Lipschitz
truncations, conjugation and products of bounded tests.
The bounded monotone class theorem now gives the factor.
Similarly write $\mathcal F$ for the spectral
subspace of $\mathscr F$ (the factor assertion is proved below).
Finally define the closed subspace
\[
 L^2(\mathcal H)=
 \bigoplus_{\gamma\mathscr P\in\widehat D/\mathscr P}
 {\bf 1}_{\gamma\mathscr P}(T)L^2(\mu),
\]
where the summands are spectral subspaces. In other words $\sigma_U$
is carried by countably many cosets of $\mathscr P$. The complementary
condition $U\perp\mathcal H$ means
\begin{equation}\label{eq:diffuse}
 \sigma_U(\gamma\mathscr P)=0\quad\text{for every }\gamma\in\widehat D.
\end{equation}
We use no measurable selection of representatives in the quotient.
The factor $\mathcal H$ contains both $\mathcal P$ and the Kronecker
factor of the $D$-action.

\begin{lemma}\label{lem:Hfactor}
The subspace $L^2(\mathcal H)$ is the $L^2$ space of an invariant factor.
Projection onto any one coset takes bounded functions to bounded functions
with no increase in the essential supremum.
\end{lemma}
\begin{proof}
On $X\times\mathbb S^1$ with independent Haar coordinate $z$ let
$T_q z=\overline{\gamma(q)}z$. The $\mathcal P$-projection of $Uz$ in
the extension equals $z$ times the projection of $U$ onto the coset
$\gamma\mathscr P$, by the spectral theorem. This gives the bound.
On the extension by two independent circles with twists $\gamma_1,\gamma_2$,
two bounded functions in the respective cosets become $\mathcal P$-measurable
after multiplication by the respective coordinates. Their product is still
$\mathcal P$-measurable. Removing the coordinates shows that the original
product lies in the coset $\gamma_1\gamma_2\mathscr P$.
Thus the finite sums of bounded functions in single cosets form a
unital self-adjoint algebra. The projection bound and truncation give
density in the indicated closed sum. The monotone class theorem identifies
this closure with the $L^2$ space of the generated factor.
\end{proof}

Write $U_{\mathcal B}=\mathbb E(U\mid\mathcal B)$ for any factor
$\mathcal B$ and $U^\circ=U-U_{\mathcal H}$. We prove the following
partial characteristic factor result.

\begin{theorem}[Mixed terms]\label{thm:mixed}
For any fixed grid and sector and any bounded functions,
\[
 \Lambda_N(U_1,U_2,U_3)
 =
 \Lambda_N((U_1)_{\mathcal P},(U_2)_{\mathcal P},(U_3)_{\mathcal P})
 +\Lambda_N(U_1^\circ,U_2^\circ,U_3^\circ)+o(1).
\]
In particular if just one test belongs to $L^2(\mathcal H)$, the
pretentious projections suffice. No ergodicity or finite generation is
required.
\end{theorem}

For comparison, the prime approximation argument of Davis and OpenAI
Codex~\cite{Davis} uses concentration in a single equivalence class of
multiplicative phases, together with scalar cancellation. We give the
factor version and the needed concentration argument explicitly.

\subsection{An elementary concentration estimate}\label{sec:concentration}
We record details to handle also the varying grids in
Section~\ref{sec:weighted}. Fix $\xi\in\mathscr P$ and $\chi,t,d$ as
in \eqref{eq:pret}. At primes $p\nmid d$ write
$\xi(p)=\chi(p)p^{it}\exp(i\theta_p)$ with $-\pi<\theta_p\le\pi$.
For $B\ge\max(2,d)$ and $i=1,2,3$ set
\[
 \rho_1(p)=\rho_2(p)=2,\qquad
 \rho_3(p)=1+\left(\frac{-1}{p}\right),\qquad
 D_i(B,N)=\sum_{B<p\le N^{1/10}}\rho_i(p)\theta_p/p .
\]
Here and below $p$ always denotes a prime.

\begin{lemma}\label{lem:conc}
Suppose $Q$ has no prime divisor above $B$. For each fixed $Q,a,b$,
on the full square $[N]^2$, omitting zero values, one has
\[
 \limsup_{N\to\infty}\mathbb E_{[N]^2}
 \left|\exp\left(i\sum_{p>B}v_p(|P_i|)\theta_p\right)
                 -\exp(iD_i(B,N))\right|^2
 \ll \sum_{p>B}\frac{|\theta_p|^2}{p}+\frac1B .
\]
The implied constant is absolute, in particular independent of the fixed
grid. We use the estimate in the order $N\to\infty$ first.
\end{lemma}
\begin{proof}
For $B<p\le N^{1/10}$ put $I_p={\bf 1}_{p\mid P_i}$.
The proportion of zeros modulo $p$ is
$\delta_p=\rho_i(p)/p+O(p^{-2})$ by counting the distinct lines,
or just the origin if $-1$ is a nonsquare in the norm case.
A square of residues modulo $l$ with $(l,Q)=1$ has distribution
within $O(l/N)$ in total variation of uniform for $l\le N$.
Apply this for $l=p,p^2,pp'$ and use the Chinese remainder theorem.
The variance estimate is
\[
 \mathbb E\left|\sum_{B<p\le N^{1/10}}\theta_p(I_p-\delta_p)\right|^2
 \ll \sum_{p>B}|\theta_p|^2/p+O(N^{4/10-1}).
\]
The difference of the two deterministic centerings is $O(B^{-1})$.
The fraction on which any such $p^2$ divides $P_i$ is
$O(B^{-1})+o(1)$. Indeed modulo $p^2$ there are $O(p^2)$ zeros,
as follows by lifting the nonzero zeros modulo $p$ and counting multiples
of $p$ in both variables separately. Zero values of $P_i$ occur on
$O(N)$ pairs. These estimates suffice for the indicated small primes,
since the exponentials are bounded.

For larger primes, each nonzero value has $O(1)$ factors above
$N^{1/10}$ counted with multiplicity once $N$ is sufficiently large
for the fixed grid. The probability that $p\mid P_i\ne0$ is
$O_{Q,a,b}(1/p)$. For the split forms, use the separate linear factors
in a box of side $O_{Q,a,b}(N)$ and $p\ll_{Q,a,b}N$.
For the norm form the zeros belong to at most two lattices of shortest
nonzero vector at least $\sqrt p$, since every nonzero norm there
is a positive multiple of $p$. Packing in the box gives
$O_{Q,a,b}((1+N/\sqrt p)^2)$ points and $p\ll_{Q,a,b}N^2$.
Cauchy--Schwarz bounds the mean square contribution to the phase from
these primes by $O_{Q,a,b}(\sum_{p>N^{1/10}}|\theta_p|^2/p)=o(1)$.
This proves the claim.
\end{proof}

\begin{lemma}\label{lem:finitecells}
Let $i\ne k$ and $\sigma_U$ be supported on $\gamma\mathscr P$.
For every $\epsilon>0$ and fixed grid and sector, there is a finite
partition into congruence classes and subsectors, independent of $N$,
and vectors $V_{N,C}$ of norm at most $\|U\|_2$, such that
\[
 \limsup_N\mathbb E_N
 \|T_{P_i/P_k}U-\gamma(P_i/P_k)V_{N,C(m,n)}\|_2^2<\epsilon .
\]
\end{lemma}
\begin{proof}
Take the cell averages of
$\overline{\gamma(P_i/P_k)}T_{P_i/P_k}U$. Use successively finer
partitions by residues of $m,n$ modulo $j!$ and dyadic intervals
of length $2^{-j}$ in $v/u$.
By the spectral theorem the mean square error is the integral against
$\sigma_U$ of the scalar mean square cell error for
$\xi(P_i/P_k)$, with $\xi$ the spectral variable divided by $\gamma$.
These errors are bounded by 1. It suffices by reverse Fatou and dominated
convergence to prove, for each fixed $\xi\in\mathscr P$, that their
$\limsup_N$ tends to zero as $j\to\infty$.

Choose $B$ arbitrarily large including all primes dividing $Qd$. By
Lemma~\ref{lem:conc} the tails above $B$ can be replaced by constant
phases with mean square errors tending to zero as $B\to\infty$.
Restricting to the given sector costs a fixed factor.
For $l=i,k$ put $s_l=\prod_{p\le B}p^{v_p(P_l)}$. The remaining factors
after taking out $P_l^{it}$ are
\[
 \xi(s_l)s_l^{-it}\chi(P_l/s_l).
\]
They are constant on congruence classes once the valuations are bounded
and the modulus sufficiently divisible. For each fixed prime the proportion
of pairs with arbitrarily high valuation tends to zero in the successive
limits, since a nonzero polynomial has zero set of Haar measure zero on
$\mathbb Z_p^2$ (apply Fubini and the univariate root bound).
Finally $(P_i/P_k)^{it}$ is continuous as a function of $v/u$ away
from 0 and 1, with the two endpoint intervals of vanishing mass.
This supplies cell approximations with the required errors. Cell
averages give at most these errors.
\end{proof}

\subsection{The scalar cancellation that is needed}
For $\xi_1,\xi_2,\xi_3\in\widehat D$ with $\xi_1\xi_2\xi_3=1$ and at
least one outside $\mathscr P$,
\begin{equation}\label{eq:scalar}
 \mathbb E_N\prod_{l=1}^3\xi_l(P_l)\longrightarrow0 .
\end{equation}
Indeed at least one of $\xi_1,\xi_2$ is aperiodic, since $\mathscr P$
is a subgroup. This is Frantzikinakis--Klurman--Moreira~\cite[Theorem 3.1]{FKM2}.
Here is a direct deduction from the linear-forms estimate
Lemma~\ref{lem:ldreplace}(1) below. On Gaussian integers $w=u+iv$,
extend this product by zero off the given grid, box and sector,
optionally imposing a cell as in Lemma~\ref{lem:finitecells}.
Call the result $A_N(w)$. Take a fixed finite set of Gaussian
primes $\pi$ of distinct odd prime norms, with
$S=\sum_\pi|\pi|^{-2}$ arbitrarily large, using primes
$1\bmod4$. Indeed $L(\sigma,\chi_{-4})$ has positive limit
at one by the alternating series. The Euler product of
$\zeta(\sigma)L(\sigma,\chi_{-4})$ therefore diverges at one,
while its factors away from $1\bmod4$ have bounded product.
On an enclosing square of side $O(N)$ the count
$\sum_\pi{\bf1}_{\pi\mid w}$ has mean $S+o(1)$ and variance
at most $S+o(1)$ by the Chinese remainder theorem.
Consequently
\[
 S\left|\sum_w A_N(w)\right|
 \le\left|\sum_z\sum_\pi A_N(\pi z)\right|+O(\sqrt S\,N^2).
\]
All preimages $z$ lie in a common square of side $O(N)$.
Apply Cauchy--Schwarz in $z$. In
$\sum_z|\sum_\pi A_N(\pi z)|^2$ the diagonal costs $O(SN^2)$.
In any cross term the common norm phase cancels. The remaining
eight linear forms are pairwise nonproportional as verified
in the proof of Theorem~\ref{thm:derivative}, and at least
one test is aperiodic. The support is a fixed dilated polygon
with fixed residue conditions up to $O(N)$ boundary points,
so the cross term is $o(N^2)$ by the cited lemma. Thus the
normalized $\limsup$ is $O(S^{-1/2})$, as desired.
The constants here may depend on the original grid and sector,
and the little-oh terms may also depend on the fixed primes.
\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Suppose first $U_i$ is supported on $\gamma\mathscr P$. Choose a
permutation $(i,j,k)$ of the three indices. By invariance divide all
arguments by $P_k$, so that $U_k$ stays fixed. Apply
Lemma~\ref{lem:finitecells} in slot $i$, at a cost at most
$\epsilon^{1/2}\|U_j\|_\infty\|U_k\|_\infty$ in the limit superior.
On each of the finitely many cells the absolute value of the resulting
term is at most
\[
 \|U\!{}_i\|_2\|U_k\|_\infty
 \left\|\mathbb E_N{\bf1}_C\,\gamma(P_i/P_k)\,T_{P_j/P_k}U_j\right\|_2 .
\]
Its squared norm factor is the integral of
\[
 \left|\mathbb E_N{\bf1}_C\,
       \gamma(P_i)\psi(P_j)\overline{\gamma\psi}(P_k)\right|^2
\]
against $\sigma_{U_j}(\psi)$. By \eqref{eq:scalar} and dominated
convergence it tends to zero if $\gamma\notin\mathscr P$ or
$U_j\perp\mathcal P$. As $\epsilon$ was arbitrary, a nonpretentious
single coset in any slot gives zero in the limit. A pretentious test
in one slot permits projection of both other tests onto $\mathcal P$,
by choosing $j$ in turn and using bounded conditional expectations.

If a test belongs to $L^2(\mathcal H)$, approximate its component
orthogonal to $\mathcal P$ by finite sums of bounded nonpretentious
single-coset tests in $L^2$. The other two functions are bounded so
the error is uniform in $N$. This proves the assertion with at least
one test from $\mathcal H$. Expanding each original test as its
$\mathcal H$ projection plus its orthogonal complement proves the formula.
\end{proof}

A consequence for pair averages is useful. If $U\perp\mathcal H$,
$V\in L^2(\mu)$ and $i\ne k$, then
\begin{equation}\label{eq:pairabsolute}
 \mathbb E_N|\langle T_{P_i/P_k}U,V\rangle|^2\longrightarrow0 .
\end{equation}
Indeed $U\otimes\overline U$ on the product system is orthogonal
to $\mathcal P$ by \eqref{eq:diffuse}, Fubini and the convolution formula
for its spectrum. Apply the spectral theorem and \eqref{eq:scalar}
to its ratio average, and test against $V\otimes\overline V$.

\section{A weighted joining with one structured test}\label{sec:weighted}

Here we use the common family of averages introduced by
Leng~\cite[\S\S2--3]{Leng}. The same parameters allow us to apply
a consequence of the pair argument to products of tests.
Write $\mathcal I$ for the invariant factor.
For $6\le r<K<Y$, independently sample
\[
 q_1=\prod_{p\le r}p^{e_p},\quad r<e_p\le3r/2,\qquad
 q_2=\prod_{r<p\le K}p^{e_p},\quad K<e_p\le3K/2
\]
with uniform integral exponents. Put $Q=\prod_{p\le Y}p^{4Y}$.
Choose $0\le b<Q$ by the Chinese remainder theorem as follows.
\begin{itemize}
\item At the primes up to $r$ require $b\equiv q_1/2\bmod q_1^2/2$.
\item At $r<p\le K$ take $b\equiv1+p^{e_p}\bmod p^{e_p+1}$.
\item At $K<p\le Y$ avoid the roots of $b(b^2-1)(b^2+1)\bmod p$.
\end{itemize}
Let $u=Qm+1$, $v=Qn+b$. On $m,n\in[N]$ put the probability weights
proportional to
\[
 (m/n)\,{\bf1}_{[L,2L]}(\log(m/n)),\qquad L\ge2 .
\]
These choices ensure $u>v$ on the support. Use $\mathbb E_*$ for the
joint average. Statements of convergence mean that the successive
$\limsup$ of the absolute error is zero, taking
$N,Y,K,r,L$ to infinity \emph{in this order}. This convention also
applies to vector norms. With $L$ and the arithmetic parameters fixed,
the weighted average on the square is approximated by finite linear
combinations of the sector averages of Section~\ref{sec:mixed}.
Indeed the shift in the ratio from $m/n$ to $u/v$ is asymptotically
negligible away from $n/N=0$, and the piecewise continuous weight has
positive integral. On the unit square its integral is $L/2$, by the
substitution $s=\log(m/n)$ with $m$ fixed in the corresponding continuous
integral.

\begin{theorem}\label{thm:weighted}
The spectral subspace of $\mathscr F$ is an invariant factor
$\mathcal F$. For bounded $U,V,W$, if at least one belongs to
$L^2(\mathcal H)$, then
\begin{equation}\label{eq:weighted}
 \mathbb E_*\int T_{P_1}U\,T_{P_2}V\,T_{P_3}W\,d\mu
 \ \longrightarrow\
 \int U_{\mathcal I}\,V_{\mathcal F}\,W_{\mathcal F}\,d\mu .
\end{equation}
\end{theorem}

\begin{proof}
First we detail the required phase estimates. At every $\xi\in\mathscr P$
use \eqref{eq:pret}. Once $r$ is sufficiently large for $\xi$, $d\mid q_1$.
The parts of $P_1,P_2,P_3$ supported on primes $\le Y$ are exactly
$q_1,q_2,1$ respectively, and
\[
 P_1/q_1\equiv 1,\qquad P_2/q_2\equiv q_2^{-1},\qquad
 P_3\equiv1\pmod {q_1}.
\]
In particular the character contribution on $P_1/q_1$ is $1$,
even when $q_1$ is a multiple of the conductor. For $i=1,2$ set
\[
 R_1(s)=\frac{2e^{-s}}{1+e^{-2s}},\quad
 R_2(s)=\frac{1-e^{-2s}}{1+e^{-2s}},\quad
 \Delta=D_1(Y,N)-D_3(Y,N)=D_2(Y,N)-D_3(Y,N).
\]
By Lemma~\ref{lem:conc}, $\xi(P_i/P_3)$ is approximated in mean square
by
\begin{equation}\label{eq:crtscalar}
 e^{i\Delta} R_i(\log(m/n))^{it}\,a_i(q_i),\qquad
 a_1(q)=\xi(q)q^{-it},\qquad
 a_2(q)=\xi(q)q^{-it}\overline{\chi(q)} .
\end{equation}
The error tends to zero as $N$ then $Y$ tend to infinity with the other
parameters fixed and $r$ as above. In fact the weight costs only a
constant depending on $L$, the concentration bound is uniform over
the fixed grids after taking $\limsup_N$, and $P_i/P_3$ is asymptotic
to $R_i(\log(m/n))$ in probability on the given sector.
The drift $\Delta$ may depend on $N$ but is common to the grids.

The two ratio operators have the strong limits
\[
         \mathbb E_* T_{P_1/P_3}\longrightarrow
         \mathbb E(\cdot\mid\mathcal I),\qquad
         \mathbb E_* T_{P_2/P_3}\longrightarrow
         {\bf1}_{\mathscr F}(T).
\]
Indeed on aperiodic characters use \eqref{eq:scalar}. For
$\xi\in\mathscr P$ use \eqref{eq:crtscalar}. Unless $\xi(n)=n^{it}$,
the first average vanishes by geometric summation in $q_1$ at
one prime of discrepancy. In the remaining case the ratio has
no drift and $s=\log(m/n)$ is asymptotically uniform on $[L,2L]$.
For $t\ne0$,
\[
 \frac1L\int_L^{2L}R_1(s)^{it}\,ds
 =\frac{2^{it}}{L}\int_L^{2L}e^{-its}\,ds+O_t(e^{-2L})
 \longrightarrow0.
\]
For the second average $R_2(s)^{it}$ tends uniformly to one.
Outside $\mathscr F$ sum geometrically in $q_2$ at a discrepant
prime beyond $r$. On $\mathscr F$ both $a_2$ and $e^{i\Delta}$
are one for $r$ large enough. This proves the limits by the
spectral theorem and successive reverse Fatou for bounded errors.

The second projection preserves positivity, constants and integrals
and contracts the supremum norm. For a bounded function in the
range, Jensen's inequality makes the projection of its squared
modulus at least that squared modulus, hence equal by integration.
Polarization and bounded approximation prove the factor assertion.

By Theorem~\ref{thm:mixed} and sector approximation it remains to
treat pretentious tests. Divide the three times by $P_3$. Up to
vanishing mean squared $L^2$ errors we may make the replacements
\[
 T_{P_1/P_3}U\ \longmapsto\ \mathbb E_{q_2} T_{P_1/P_3}U,\qquad
 T_{P_2/P_3}V\ \longmapsto\ \mathbb E_{q_1,m,n} T_{P_2/P_3}V .
\]
In fact, at each spectral character \eqref{eq:crtscalar} bounds
the two conditional variances. Its first expression is independent
of $q_2$, and its second depends only on $q_2$ after replacing
$R_2^{it}$ by one. Integrate the variances by successive reverse
Fatou. The remaining random vectors depend on disjoint independent
variables, so the expectation of their product is the product of
the ratio averages. Cauchy--Schwarz and the two strong limits
give $\int U_{\mathcal I}V_{\mathcal F}W\,d\mu$, as required.
\end{proof}

\section{Relative mixing and the least factor}\label{sec:tower}

We use joinings of extensions and iterated joinings. For general background, see Glasner~\cite{Glasner}. All systems below are standard probability systems
with an action of $D$. We work modulo null sets. A factor is
$D$-invariant as a $\sigma$-field. We write $Y|U$ for an extension
of a factor $U$ and $\eta_u$ for its conditional measures. All the
actions preserve the corresponding measures, and conditional measures
are equivariant almost surely by uniqueness of disintegration and
countability of $D$.

\subsection{The weighted joining}
Fix successive free ultralimits in the order of Section~\ref{sec:weighted},
using the same procedure on every system. In the innermost average
we can restrict to any prescribed sequence of sizes tending to infinity.
Write $\lim_*\mathbb E$ for the resulting expectation. It defines
a joining $J_*(Y)$ on $Y^3$, with coordinates $y_i$, by
\begin{equation}\label{eq:functor}
 \int \prod_i f_i(y_i)\,dJ_*(Y)
 =
 \lim_*\mathbb E\int \prod_i T_{P_i} f_i\,d\eta .
\end{equation}
Here $Y$ has measure $\eta$ and the $f_i$ are bounded measurable.
Indeed, realize $Y$ on a compact metric space and take weak limits
of the laws. The fixed marginals allow $L^1$ approximation by
continuous functions one at a time. This gives \eqref{eq:functor},
uniqueness, invariance under the diagonal action, and compatibility
with all factor maps. In particular these are again standard
$D$-systems. Any nonnegative bounded error tending to zero in
unweighted triangular mean still tends to zero in a weighted limit,
by comparison to a larger triangle for each fixed grid and weight
before taking the outer limits.

\subsection{A least factor for relative mixing}

Use $r=P_1/P_2$ on the ordinary triangle and an independent copy
$r'$ at the same size. For a factor $U$ of $Y$ write $M(Y|U)$
if, for all bounded $f,g$ on $Y$ with $f_U=0$,
\begin{equation}\label{eq:M2}
 \mathbb E_{r,r'}\big\|\mathbb E(T_r f\, T_{r'}g\mid U)\big\|_2^2
 \longrightarrow0 .
\end{equation}
We give a test for this property that produces a least such factor
directly by intersection. It will also allow us to enlarge
the base of a joining while retaining prescribed conditional laws.

Say a bounded $h$ has the approximation property over $U$ if for
every $\epsilon>0$ there are $k,L<\infty$ with approximations
\begin{equation}\label{eq:module}
 T_r h\simeq\sum_{a=1}^k b_{N,r,a}(u) F_{N,a}(y),\qquad
 |b_{N,r,a}|,|F_{N,a}|\le L,
\end{equation}
whose mean squared $L^2$ error over $r$ has limit superior
below $\epsilon$. This property passes to extensions with any
enlarged base. Every bounded $U$-test has this property, with $F_{N,1}=1$.
It is closed under the action, conjugation,
linear combinations, products and bounded $L^2$ limits. For
products first approximate one factor using the bound on the
other, then approximate the latter using the uniform bound of
the first approximation. Hence these functions are precisely
the bounded tests of a factor by the monotone class theorem.

\begin{lemma}\label{lem:stationary}
The following conditions are equivalent.
\begin{enumerate}
\item $M(Y|U)$.
\item Every bounded $h$ satisfying \eqref{eq:module} belongs to $U$.
\item On the relatively independent square over $U$,
\begin{equation}\label{eq:relativeP}
              \mathcal P(Y\times_U Y)\subseteq U .
\end{equation}
\end{enumerate}
They imply for $f,g$ as above
\begin{equation}\label{eq:M1}
 \mathbb E_N\big\|\mathbb E(T_{P_i/P_j}f\cdot g\mid U)\big\|_2^2
       \longrightarrow0 \quad(i\ne j).
\end{equation}
In particular $U$ contains the invariant factor.
\end{lemma}
\begin{proof}
For the first implication, on the relative square apply
Cauchy--Schwarz to $\mathbb E_r T_r(f\otimes\bar f)$ against
$\bar F_N\otimes F_N$, obtaining
\begin{equation}\label{eq:leastcauchy}
 \mathbb E_r\|\mathbb E(T_r f\cdot\bar F_N\mid U)\|_2^2
 \le\|F_N\|_\infty^2
 \Big(\mathbb E_{r,r'}\|\mathbb E(T_r f\,T_{r'}\bar f\mid U)\|_2^2
 \Big)^{1/2}.
\end{equation}
Thus $\langle f,h\rangle=\mathbb E_r\langle T_r f,T_r h\rangle$
vanishes for $h$ as in \eqref{eq:module} by testing each term
and then letting the error tend to zero.

For the second implication take bounded $K$ from the left side
of \eqref{eq:relativeP}. Every function
\[
 h(y)=\int K(y,z)V(z)\,d\eta_u(z)
\]
with $V$ bounded has property \eqref{eq:module}. Indeed by
Lemma~\ref{lem:finitecells} with $\gamma=1$ the translates $T_rK$
are approximable in mean squared $L^2$ norm by boundedly many
representative translates depending on $N$. One actual translate
on each cell suffices, since the mean squared distance of two
draws from a cell is twice the cell variance. Approximate $K$
once in $L^2$ by a sum of bounded product tests and translate
this sum for the representatives. Integrating against $T_rV$
gives \eqref{eq:module} by equivariance, at cost at most
$\|V\|_\infty$ times the norm error. Thus $h$ belongs to $U$.
Using countably many determining $V$ and reversing the two
variables makes $K$ constant on almost every fibre product.

Finally $f\otimes\bar f$ is orthogonal to $U$ on that square.
Under \eqref{eq:relativeP}, the spectral theorem and
\eqref{eq:scalar} make its averages along all $P_i/P_j$ tend
to zero in norm. Test against $\bar g\otimes g$ or the independent
average of its $r'$ translates. This gives \eqref{eq:M1} and
\eqref{eq:M2}. Apply \eqref{eq:M1} to a centered invariant
function and its conjugate for the last assertion.
\end{proof}

Given $U$, set
\[
 \mathsf C(Y|U)=\bigcap_{V\supseteq U:\ M(Y|V)} V .
\]
By condition 2 of Lemma~\ref{lem:stationary} this intersection
itself has $M$, since an approximation over the intersection
works over every $V$ in it. The same test proves functoriality.
If $Y'$ extends $Y$ and $U'$ contains the pullback of $U$,
the intersection of $\mathsf C(Y'|U')$ with $Y$ has $M$ in $Y$,
so contains $\mathsf C(Y|U)$. Also $\mathcal H(Y)$ lies in
$\mathsf C(Y|\mathbf0)$ for the trivial factor $\mathbf0$, by
applying the representative argument above to bounded tests in
single cosets in Lemma~\ref{lem:finitecells}, retaining the scalar
phases in the coefficients. These tests span a dense subspace
by Lemma~\ref{lem:Hfactor}.
Thus $\mathsf C(Y|\mathcal H(Y))=\mathsf C(Y|\mathbf0)$.

\begin{lemma}[Preservation of a conditional law]\label{lem:preserve}
Let $X,Y$ be jointly distributed systems with factors $B\subset U$
respectively and $\operatorname{Law}(x\mid U)=\mu_b$. Suppose
$M(X|B)$. Then
\[
       \operatorname{Law}(x\mid\mathsf C(Y|U))=\mu_b .
\]
It suffices that a spanning family of bounded functions $f$ on
$X$ centered over $B$ each satisfy either
$\mathbb E(f\mid Y)=0$ or \eqref{eq:M2} for $f,\bar f$ over $B$.
\end{lemma}
\begin{proof}
Take an inclusion-maximal extension $V$ of $U$ inside $Y$
preserving this law. Such a factor exists by
maximizing a positive summable weighted sum of the squared
projection norms of a dense list of unit tests along successive
enlargements. Preservation passes to an increasing join by
martingale convergence. At step $n$ approach the supremum over
enlargements of the current factor to within $1/n$. Any strict
enlargement of the join would increase the sum.

For $f$ satisfying the second test, the calculation
\eqref{eq:leastcauchy} on the joint system over $V$ has right
side tending to zero, since conditional correlations of the
$X$-tests are the original ones over $B$. Thus $f$ is orthogonal
to every test of \eqref{eq:module} over $V$. This is immediate
also for the first test. The factor of these approximable
functions therefore still preserves the law. By maximality
it equals $V$, so $M(Y|V)$ by Lemma~\ref{lem:stationary}.
Now $\mathsf C(Y|U)\subseteq V$ as required.
\end{proof}

\begin{lemma}\label{lem:stab}
Suppose $M(Y|U)$.
\begin{enumerate}
\item In $J_*(Y)$, given all the $U$-coordinates, any distinct
two states have product law $\eta_{u_i}\otimes\eta_{u_j}$.
This also holds given $\mathsf C(J_*(Y)|J_*(U))$.
\item Over any joining of copies of $U$, the conditionally
independent copies of $Y$ have $M$ over that joining.
\end{enumerate}
\end{lemma}
\begin{proof}
For the second assertion test products, centering in at least
one coordinate. Conditional correlations factor so \eqref{eq:M2}
on that coordinate suffices by bounded approximation. For the
first assertion test two states times arbitrary products on the
base coordinates, centering one state over $U$. Conditioning on
$U$ in the original system kills the limit by \eqref{eq:M1}
and fixed-grid comparison. This proves the claim over $J_*(U)$.
For the larger factor apply Lemma~\ref{lem:preserve} to the
indicated two-state marginal, which has $M$ over its own two
base coordinates by the second assertion.
\end{proof}

\begin{proposition}\label{prop:independentB}
In $J_*(X)$ for ergodic $X$, the factor $B=\mathsf C(X|\mathcal H)$
in position 1 is independent of the full pair in positions $2,3$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:preserve} with the opposite pair system $Z$
playing the role of $X$ there and with trivial initial factors.
For a centered bounded $\mathcal H(Z)$ test its projection onto
position 1 belongs to $\mathcal H(X)$ by spectral intertwining,
and vanishes by \eqref{eq:weighted}. For bounded $f\perp\mathcal H(Z)$,
$f\otimes\bar f\perp\mathcal P(Z\times Z)$ by convolution of
spectral measures as in \eqref{eq:pairabsolute}. This gives the
second test of the lemma by \eqref{eq:scalar}.
\end{proof}

\section{The operator argument at a crossing}\label{sec:crossing}

We use the three-slot case of the operator argument of
OpenAI~\cite[\S4, in particular Proposition 4.8]{OAI} on Rokhlin's
multiple-mixing problem. We give details here to specify all the
conditional independence needed for the application. Neither a
mixing theorem for a single transformation nor an extension of such
a theorem to $D$ is being assumed.

Let $\lambda$ be a law of $(x_1,x_2,x_3)$ with independent pairs,
with the three marginal laws possibly different. Following
\cite{OAI}, call the closed span in the $i$th $L^2$ space of
\[
 \mathbb E_\lambda(g(x_j)h(x_k)\mid x_i),\qquad \{i,j,k\}=\{1,2,3\},
\]
the \emph{active space}. An \emph{exact line} is the line through
a phase $\chi_i$ appearing in a relation
\begin{equation}\label{eq:exactline}
 \chi_1(x_1)\chi_2(x_2)\chi_3(x_3)=c,\qquad |c|=1
 \quad\lambda\text{-almost surely}.
\end{equation}
All phases are complex of modulus one. Each exact line lies in the
active space. Exact lines at one position form a countable abelian
group under multiplication modulo constants, with distinct members
orthogonal. The two partner lines in \eqref{eq:exactline} are unique,
and the matching is an isomorphism of groups. Indeed the three
absolute means satisfy $a_i=a_j a_k$, so are all zero or all one.
Apply this dichotomy to quotients of relations and use separability.

\begin{proposition}[Operator square, {\cite[\S4]{OAI}}]\label{prop:cross}
Suppose there is a square of nine random variables, in three rows
and three columns, with the following properties in every ordering
of its rows and columns.
\begin{enumerate}
\item Each row and each column has independent pairs.
\item Given one whole row, any two columns are independent, each
with its own column law conditioned on the cell in the given row.
\item For a cell off the given row, its conditional law given that
row and the two columns missing the cell is the law in its own
row given the other two cells of that row.
\end{enumerate}
At every cell the row-active and column-active projections commute.
Their intersection of ranges is spanned by the lines exact for
both laws at that cell.
Moreover the conditional Markov operators of each row intertwine
the column-active projections, and conversely. The operator from
one cell to a second is conditional expectation given the second
after fixing the third.
\end{proposition}

\begin{proof}
Use the layout
\[
 \begin{array}{c|cc}
 z&c&d\\\hline
 x&a&b\\
 y&e&f
 \end{array}
\]
and write the lower square of conditional-expectation operators as
\[
 \begin{array}{ccc}
 L^2(a)&\xleftarrow{\ F(x)\ }&L^2(b)\\
 \big\uparrow{\scriptstyle K(c)}&&\big\uparrow{\scriptstyle N(d)}\\
 L^2(e)&\xleftarrow{\ G(y)\ }&L^2(f).
 \end{array}
\]
Thus $F(x)$ sends a function of $b$ to its conditional expectation
given $a$ in the second row with $x$ fixed. The independent pairs
make these contractions between fixed Hilbert spaces. Reversal is
adjunction. The pairs $(x,y)$ and $(c,d)$ are independent given $z$,
with all four single marginals independent of $z$, by the first two
hypotheses. In particular any three of $x,y,c,d$ have product law.

Given $z,x,y,c,d$, the two column pairs $(a,e),(b,f)$ have their
own laws conditioned on $c,d$, respectively. The operator between
their $L^2$ spaces restricts on functions of $b,f$ to $F,G$
respectively, and its adjoint restricts on functions of $a,e$ to
$F^*,G^*$, by the third hypothesis. Computing the cross inner
products of functions of $a,f$, and then of $b,e$, therefore gives
\begin{equation}\label{eq:rect}
 FN=KG,\qquad F^*K=NG^* .
\end{equation}
All operator assertions use countable dense sets of tests on separable
Hilbert spaces, so are simultaneous outside null sets.

The smallest closed subspace containing the ranges of almost every
$F(x)$ is the row-active space at $a$. Indeed the generating
contractions are $\int w(x) F(x)h\,d\mu_x$ and one can vary $w,h$
in testing orthogonality. This holds on each oriented edge of the
square. By $FN=KG$ the operator $K(c)$ maps the row-active space
at $e$ into that at $a$, since $c,y$ are independent. The adjoint
of the second identity gives the reverse assertion for $K(c)^*$.
Thus $K$ intertwines the row-active projections. Similarly $F$
intertwines the column-active projections, using independence of
$x,d$ and $x,c$. The same arguments work on all edges. Consequently
the row projection at $a$ preserves the essential closed range span
of $K$, so commutes with the column projection.

Denote the intersection spaces by $D_v$ at each cell $v$. They are
closed under conjugation. Each edge intertwines the projections onto
the intersections, since it already has range in its own active
space and kills the inactive space at its source. On restricting
all edges to these intersections, the essential closed range spans
are the entire targets, also for reverse edges. This follows by
projecting the original spanning statements. One more consequence
is that contractions onto $v$ of product tests in the other two
intersection spaces of its row span $D_v$ and belong to $D_v$.
Indeed the projection on the output can be moved to either input
by the integral formula for contractions and the intertwining,
and hence to both by idempotence. This argument extends from bounded
tests by the bound $\|\mathbb E(gh\mid v)\|_2\le\|g\|_2\|h\|_2$
from pair independence. It applies also to columns.

Work now on the intersections. From \eqref{eq:rect} we get
\[
 KK^* F=F NN^*,\quad K^*K G=G N^*N,\quad
 F^*F N=N G^*G,\quad FF^* K=K GG^* .
\]
All eight positive squares are fixed operators. For example in the
first equation vary $c$ with $x,d$ fixed, using the product law.
The difference of two values of $KK^*$ kills the ranges of almost
all $F$, so is zero. The adjoint gives the assertion for $NN^*$,
and the other identities give the rest. These squares are injective
by the essential range spans of the operators and their adjoints.
The polar parts $A(x),B(y),C(c),D(d)$ of $F,G,K,N$ are therefore
unitaries, and
\[
 AD=CB .
\]
In fact $|F|N=N|G|$ by functional calculus, so $AN=KB$ by dense
range of $|G|$. Taking polar parts proves the identity. The polar
parts are measurable by strong approximation, for example using
$F(F^*F+\epsilon)^{-1/2}$.

For clarity we include the normalization of this unitary identity.
Use the strong topology on unitaries. For a typical fixed $z_0$
the identity holds on the product of the two conditional pair
supports by continuity and conditional independence. Choose a pair
from each support, and identify the four Hilbert spaces by these
reference unitaries. The identity makes the identifications consistent.
Thus both pair supports at $z_0$ contain $(1,1)$. Holding one pair
there shows that the other pair is diagonal throughout its support,
in both directions. The individual marginals are independent of $z$,
so $A,B$ have a common law $\rho$, and $C,D$ a common law $\sigma$.
Their supports contain the identity and commute with one another.

For general $z$, condition on $z,C,D$. The laws of $A,B$ are both
$\rho$, so $\rho=C\rho D^{-1}$. Unconditionally $C,D$ are independent,
so this holds for every pair in $\operatorname{supp}(\sigma)^2$ by
continuity. Likewise $\sigma=A\sigma B^{-1}$ throughout
$\operatorname{supp}(\rho)^2$. Taking one entry to be the identity
shows that the two supports coincide and are preserved by all their
own left translations. Thus their common support is an abelian
group $G$ of unitaries with invariant probability $\rho$. Conditional
independence and the identity give
\[
 AB^{-1}=CD^{-1}=h(z)
\]
for a measurable $G$-valued function $h$. Indeed the two ratios are
conditionally independent and equal.

The group has a simultaneous eigenbasis. Average the conjugates of
any positive injective trace-class operator by $\rho$. The result
is still positive, injective and trace-class, and commutes with $G$.
Diagonalize the commuting unitaries on its finite-dimensional positive
eigenspaces. Products of integer powers of finitely many of the
diagonal coordinates of $h(z)$ span $L^2(\sigma(h(z)))$ by
trigonometric approximation and increasing conditional expectations.
Each of these phases is exact in both directions at $z$, by the
two expressions for $h$.

Finally $D_x\subseteq L^2(\sigma(A(x)))$ because its spanning
contractions from $D_a,D_b$ are coefficients of $F(x)=A(x)|F|$
with $|F|$ fixed. Likewise $D_y\subseteq L^2(\sigma(B(y)))$.
Conditionally on $z$ the pair $(A,B)$ has law $(h(z)U,U)$ with
$U$ of law $\rho$. Thus the contractions from $D_x,D_y$ onto $z$
are functions of $h(z)$, giving $D_z\subseteq L^2(\sigma(h(z)))$.
This proves the spanning claim at $z$ and hence at every cell.
\end{proof}

\section{An inverse theorem for limits of triple correlations}\label{sec:joining}

We now turn the operator argument into a statement for multiplicative
actions. We use the conditional-expectation method of sated extensions
of Austin~\cite{Austin}, as used for arrays in \cite[\S3]{OAI}.
Two points here are important. The array laws will always be limits
of \emph{actual translates} of a system. Also, we will compare individual
lines of two triples at a single common cell. This needs less independence
on parameter spaces than an identification of the entire active group
from one coordinate.

For an extension $Y|U$ set
\[
 \mathcal Q_*=\mathsf C\big(J_*(Y)\mid J_*(U)\big),\qquad
 \pi_*=\operatorname{Law}(p),\quad p\text{ the }\mathcal Q_*
 \text{ coordinate}.
\]
Thus $p$ records every $u_i$, written $u_i(p)$. Let $\lambda_p$
be the conditional law of the triple given $p$, and $\nu$ the law of $U$.
Write $d$ for the ergodic component of $J_*(Y)$ and $\pi_*^d$ for
the corresponding conditional law of $p$.

\begin{theorem}[Representation]\label{thm:representation}
Let $X$ be ergodic and suppose $M(X|B)$. There exist an ergodic system $Y$ with factors $X,U$, $B\subset U$,
and a measurable countable family of phase lines $\mathcal L(u)$
in $L^2(\eta_u)$, with the following properties.
\begin{enumerate}
\item $M(Y|U)$ holds and $\operatorname{Law}(x\mid U)=\mu_b$.
The lines at $u$ are pairwise orthogonal and include the constants.
\item In $\lambda_p$, almost surely in $p$, the marginal
at $i$ is $\eta_{u_i}$ and the marginal at any distinct pair
is the product of these laws.
\item Almost surely in $p$,
the active space of $\lambda_p$ at each position $i$ is
spanned by its exact lines, all in $\mathcal L(u_i)$. In particular,
for every line in $\mathcal L(u_i)$, either it is exact there or
it is orthogonal to the active space there.
\end{enumerate}
The families can be chosen equivariant under $D$, acting on lines
by transport between fibres.
\end{theorem}

Here a measurable countable family means that the lines can be listed
by measurable partial sections, without repetitions. Its members
need not all be exact on the same triple. For example, a line
visible in one limiting correlation may be absent in another.

For a triple written in order $1,2,3$ choose unit representatives
$\chi_{u,\ell}$ of the listed lines. For bounded $f_i$ on $Y$ write
\[
 a_i(u,\ell)=\int f_i(y)\overline{\chi_{u,\ell}(y)}\,d\eta_u(y).
\]
The conditional triple correlation is exactly
\begin{equation}\label{eq:inverse}
 \int \prod_{i=1}^3 f_i(y_i)\,d\lambda_p
 =\sum_{(\ell_1,\ell_2,\ell_3)\ {\rm matched}}
 c_p(\ell_1,\ell_2,\ell_3)
 \prod_{i=1}^3 a_i(u_i,\ell_i),
\end{equation}
where $c_p$ is the constant product of the matching representatives.
To see this, a test orthogonal to the active space gives zero, and
one exact line in the first slot expresses its representative as
the product of its conjugate partners times a scalar. Pair independence
now gives the formula. For $L^2$ tests the trilinear functional is
bounded by the product of the three norms, by Cauchy--Schwarz and
pair independence, justifying all expansions. The sum is absolutely
convergent by uniqueness of matching and Bessel's inequality.

\subsection{Four conditional expectations}

Use ergodic extensions $Y|U$ satisfying $M(Y|U)$. An extension
$(Y',U')\to(Y,U)$ is required to preserve the old base as a
subfactor of $U'$ and to satisfy
\[
                 \operatorname{Law}(y\mid U')=\eta_u.
\]
These conditions compose. Start with $(X,B)$. Write
$\mathcal O_J=\sigma(y_j:j\in J)$ on $J_*(Y)$. The only fields
for which we need sating are
\begin{equation}\label{eq:data}
 \mathcal O_{\{1,2\}},\qquad
 \mathcal Q_*\vee\mathcal O_J\quad(|J|=2).
\end{equation}
They increase under extension by functoriality.

We can choose an object such that on every extension, for each
field in \eqref{eq:data} and every old $L^2$ test on $J_*(Y)$,
\begin{equation}\label{eq:sated}
              \mathbb E(F\mid\mathcal D')=\mathbb E(F\mid\mathcal D)
\end{equation}
after pullback. Here is the construction. At a sequential inverse
limit use the increasing join of the bases. The conditional laws
persist by martingale convergence, ergodicity by projection to
finite stages and \eqref{eq:M2} by bounded approximation, since
the conditional correlations of old tests remain unchanged.
On the joining too the old tests are dense by coordinate generation
and \eqref{eq:functor}.

Take a countable dense list of tests at each stage. In round $n$
process the first $n$ tests from each of the first $n$ stages
already built, against all four fields. For each pairing pass
to an extension where the conditional expectation norm is within
$1/n$ of its supremum over extensions of the current object.
These norms are bounded and nondecreasing. No extension of the
inverse limit can increase any of them, by the arbitrarily late
visits. Density and equality of norms of nested projections give
\eqref{eq:sated}.

Two consequences will be useful. First \eqref{eq:sated} also
holds for $\mathcal Q_*$ alone. Indeed given $\mathcal Q_*'$
the two old states indexed by $J$ have their old product law
$\eta_{u_i}\otimes\eta_{u_j}$, by Lemma~\ref{lem:stab} and the
extension condition. Thus after conditioning first on
$\mathcal Q_*'\vee\mathcal O_J'$ we may integrate out those
two states in the old conditional expectation. Second,
\eqref{eq:sated} holds for a single slot on every extension,
without any choice. In \eqref{eq:functor} an additional test
on that slot may be projected onto its old state at each actual
translate, since all other tests are old and translations commute
with conditional expectation.

\subsection{A square from an ergodic component}
Fix the chosen object. Part 2 holds by Lemma~\ref{lem:stab}.
Put $Z=J_*(Y)$ and $V=\mathcal Q_*$. Then $M(Z|V)$ holds.
On a typical ergodic component $Z_d$ with restricted base $V_d$
we still have $M(Z_d|V_d)$. Indeed $V$ contains the invariant
factor. Thus the relative square is the integral of the
component relative squares, with unchanged conditional laws.
Spectral measures similarly disintegrate by the Fourier coefficient
identities. Apply \eqref{eq:relativeP} to a countable bounded
generating algebra on the square centered over $V$. Zero mass
on the Borel set $\mathscr P$ passes to almost every component,
where density gives \eqref{eq:relativeP} again.

Each slot $a$ projects $Z_d$ onto $Y$ with the original measure
by ergodicity of $Y$. This gives two allowed extensions over
that projection, with bases
\[
                 V_d,\qquad \mathsf C(Z_d\mid V_d\vee y_b)
                              \quad (b\ne a).
\]
Indeed part 2 preserves the conditional law of $y_a$ on adjoining
$y_b$, and Lemma~\ref{lem:preserve} preserves it on taking
$\mathsf C$.

On $J_*(Z_d)$ use the matrix $(y_{a,j})$ and put
$E=\mathsf C(J_*(Z_d)|J_*(V_d))$. Write $q_j$ for the parameter
of column $j$ and $p_a$ for that of row $a$. Both are functions
of $E$, the latter by functoriality. The enlarged parameter field
using the second base above contains $E$ and the whole row $b$.
Consequently conditional on $E$ the following hold.
\begin{enumerate}
\item Any two columns are independent with their respective
laws $\lambda_{q_j}$, by Lemma~\ref{lem:stab}.
\item Each row has law $\lambda_{p_a}$, even given one other
row $b$, by \eqref{eq:sated} for $\mathcal Q_*$ on the second
extension.
\item Given row $a$, two columns indexed by $J$ are independent,
each with its own law conditioned on the cell in row $a$.
Indeed \eqref{eq:sated} for $\mathcal Q_*\vee\mathcal O_J$ on
the first extension says that the row law given both columns
depends only on those two shared cells. Apply item 1.
\item Given row $b$ and two full columns, the missing cell
of another row $a$ has its own row law conditioned on its two
row partners. Apply the same projection on the second extension,
then condition down.
\end{enumerate}
These are the hypotheses of Proposition~\ref{prop:cross}.
Countable determining tests make the conclusions simultaneous.

Here and below $p_a$ is a function of the whole row and
$q_j$ a function of the whole column.
For a single column $j$, \eqref{eq:sated} for that slot makes
the row and column independent given their shared state. Since
the joint law of column parameter and shared state is
$\pi_*^d(dq)\eta_{u_a(q)}(dy)$, the posterior of the column
parameter depends only on the $U$-coordinate of the state. Hence
\begin{equation}\label{eq:singlecross}
 \operatorname{Law}(q_j\mid p_a)
 =\pi_*^d(\,\cdot\mid u_a(q)=u_j(p_a)).
\end{equation}
In fact columns 1 and 2 are independent before conditioning by
\eqref{eq:weighted} on $Z_d$. Thus \eqref{eq:sated} for
$\mathcal O_{\{1,2\}}$ and the same conditioning at the two
shared cells make $q_1,q_2$ conditionally independent given
$p_a$ as well. More explicitly, given the whole row their
joint posterior is the product of their posteriors given their
respective shared cells. Both kernels already depend only on
$p_a$, so the product remains unchanged upon conditioning down.

\subsection{From crossings to one list of lines}
We give the measurability details. Coordinate the separable Hilbert
spaces $H_u=L^2(\eta_u)$ by applying Gram--Schmidt to a countable
generating algebra of bounded simple tests, with zero padding in
$\ell^2$. Active projections are measurable fields. Indeed, the
contractions of a countable set of product tests have measurable
coefficients by disintegration and span the active space. Take
increasing finite span projections. We may also list all exact lines
at a given conditional triple measurably. Use unit vectors in these
coordinates normalized by requiring the first nonzero coefficient
to be real positive. Modulus one is a Borel condition in the fibres,
as seen by taking the $L^2$ norm of $|\chi|-1$. For each triple of
such vectors the absolute integral of the product being one is Borel
by the trilinear bound following \eqref{eq:inverse} and approximation
in Hilbert coordinates. The sections of the resulting Borel relation
over the parameter are countable by orthogonality and uniqueness
of partners. The Lusin--Novikov theorem~\cite[Theorem 18.10]{Kechris}
therefore gives the desired enumerations. Here we restrict to the
Borel conull parameter sets satisfying the stated marginal identities.
Measurable sections can be realized as jointly measurable functions
by approximation with simple sections to summable $L^2$ errors.
All references to lines or tests in variable Hilbert spaces below
use this convention.

For each position, fix $u$ and let $P$ be the random active
projection under the conditional distribution of $p$ given $u$
at that position. By \eqref{eq:singlecross} and
Proposition~\ref{prop:cross}, for almost every $u$ two independent
draws $P,P'$ from any two positions, possibly the same, commute and
their intersection is spanned by common exact lines. Indeed, the
property is measurable by the preceding paragraph. For almost all
$d$ it holds under the product kernel with column law $\pi_*^d$.
Since $d$ is independent of each $U$-coordinate by ergodicity of
$Y$, integrating those kernels gives precisely the assertion with
column law $\pi_*$. This avoids any measurability requirement on
the outer ultralimits as functions of $d$.

Here is the projection argument of \cite[Lemma 5.1]{OAI}.
Fix such a $u$ and a single position, and let $A=\mathbb E P$
be the weak operator average. Almost surely $\operatorname{Ran}P$
is perpendicular to $\ker A$, by testing on a countable dense
subset of $\ker A$ and using positivity. For a typical first draw,
let $v$ be in its range and perpendicular to all its exact lines.
For almost every second draw, $P'v$ lies in the intersection of the
ranges, hence $\|P'v\|^2=\langle v,P'v\rangle=0$. Therefore $v$
is in $\ker A$ and is zero. This proves the spanning assertion of
part 3 for each position.

For two independent draws as above, every exact line of one is either
identical or orthogonal to each exact line of the other. Indeed, the
projection of a line of the first onto the second range equals its
projection onto the intersection, which is spanned by a subset of
the orthogonal lines of the first. This projection either fixes or
kills the line. Now for each $u$ form a probability distribution on
lines by mixing all the conditional enumerations with strictly positive
summable weights, including the constant line and using it as a
default for missing indices. Represent lines by rank-one orthogonal
projections in the Hilbert--Schmidt metric on $\ell^2$. Two independent
samples are equal or orthogonal almost surely. These alternatives
form a closed relation, so apply to the whole support. The support
is thus a countable orthogonal set, each point an atom. Its graph is
Borel, since being in the support is tested by positive mass in all
balls of radii $1/n$. Apply Lusin--Novikov again to list this support
$\mathcal L(u)$.

This construction depends only on which lines occur with positive
conditional probability, and is therefore equivariant by uniqueness
of conditional measures, simultaneously for the countably many
group elements. It proves Theorem~\ref{thm:representation}.

\section{Which lines persist on an ergodic component?}
\label{sec:components}

Use the extension of Theorem~\ref{thm:representation}.

\begin{theorem}\label{thm:types}
In the weighted joining let $d$ denote the ergodic component,
with distribution $\rho$. The weighted exact lines admit the
following description.
\begin{enumerate}
\item There is a countable collection of measurable sets $A$
in the component space of positive $\rho$-measure, distinct
modulo null sets. Each line occurring with positive conditional
probability in any weighted slot at $u$ is assigned one such
set $A$. This assignment is measurable and invariant under
transport by $D$. Write $L_A(u)$ for the lines assigned $A$.
\item For almost every weighted parameter $p$ with component $d$,
the exact lines at position $i$ are precisely
\[
 \bigcup_{A:\ d\in A} L_A(u_i(p)).
\]
In particular this is a group, although a single $L_A(u)$ need
not be one. The matching isomorphisms preserve the assigned
sets. All these assertions hold at every slot of a typical
parameter, simultaneously for all the listed lines.
\item Fix a set $A$ in the collection and put
$Z_A=\{(u,l):l\in L_A(u)\}$, with measure $\zeta_A$ obtained
by counting over $\nu$. For almost every $d\in A$, let $K_{ij}^d$
be the transition operator on $L^2(\zeta_A)$ from a point of
slot $i$ to its matched point of slot $j$ in that component,
as defined below. For
\[
 M_{12}=\frac1{\rho(A)}\int_A K_{12}^d\,d\rho(d)
\]
one has, for each $i\ne j$ and almost all $d\in A$,
\begin{equation}\label{eq:componentidentity}
 M_{12}=(K_{ij}^d)^* M_{12} K_{ij}^d .
\end{equation}
All these transitions act unitarily on the closed range span of
$M_{12}$ and commute there with $M_{12}$ and with the $D$-action.
\end{enumerate}
\end{theorem}

\begin{proof}
\noindent\emph{Membership of a weighted line.}
Use the square of Section~\ref{sec:joining}, with the inner component $d$ fixed. Given the full parameter
$p$ of row $a$, the parameters of columns 1 and 2 are conditionally
independent, with laws
\[
 \pi_*^d(dq\mid u_a(q)=u_j(p)),\qquad j=1,2.
\]
This and the individual law for column 3 were proved with \eqref{eq:singlecross}.

Take a measurable choice of a matched triple of row lines at $p$.
At each of its cells, the line either belongs to the column exact
lines or is perpendicular to the column-active space. These facts
hold for the chosen inner components outside one null set by
the common list theorem and disintegration. The three membership
indicators are equal almost surely. Indeed by the intertwining in
Proposition~\ref{prop:cross}, the row Markov operators intertwine
the column-active projections. On an exact line the relevant
operator takes a unit representative to the conjugate of its
matched partner times a scalar of modulus one depending on
the remaining cell. The projections commute with conjugation,
which proves equality.

Thus the conditional probabilities of the three memberships given
$p$ agree and equal zero or one, by conditional independence for
the first two. If $l$ is a listed line at $u$, put
\[
 \theta_a(u,l;d)=
 \pi_*^d\{q:l\text{ is exact at }a\mid u_a(q)=u\}.
\]
We use a jointly measurable version obtained by conditioning on
$(d,u_a)$ in the original weighted parameter measure. The preceding
argument says that on any weighted match the three functions of
$d$ given by $\theta_a(u_j,l_j;d)$ agree in $L^1(\rho)$ and are
indicator functions there. This follows first for each fixed
typical $d$ and all countably many row choices almost surely in
$p$, then by Fubini. Hence these facts apply at $\nu$-almost
every $u$ to all lines occurring with positive conditional
probability in a weighted slot. Call these lines weighted lines.

The vector of three indicator functions indexed by $a$ is a
measurable invariant of a weighted line under transport by $D$.
Indeed $d$ is invariant and the conditional measures are equivariant.
It takes only countably many values up to null sets. To see this
use the matching of slots 1 and 2 and $u_1,u_2$ independent with
law $\nu$. For a line occurring at slot 1 with positive conditional
probability, its vector occurs with positive probability among
the countably many listed vectors of a random second fibre.
Only countably many vectors can do that, by taking the atoms of
the countably many partial sections. The argument for lines
occurring at slots 2 or 3 uses slot 1 as the independent partner.
This is an equality test in a separable $L^1$ space.

The three indicator functions of each such vector coincide
modulo $\rho$-null sets. Indeed a vector occurring on a set of
fibres of positive measure occurs on almost every fibre by
ergodicity and invariance. At a typical $d$ indicated by the
$a$th function, a typical parameter in that component therefore
has a matched triple with this vector, by the zero-one conclusion
at position $a$. All its other positions have partners with the
same vector, so their functions also indicate $d$.
Use countability of the vectors and conditional enumerations
to make the statements simultaneous. The common set has positive
measure by occurrence in a weighted slot. This proves parts 1
and 2.

\smallskip
\noindent\emph{Transport of counting measure.}
For $d\in A$ typical, lift $\pi_*^d$ by counting all matched
triples of this type. That is, integrate the sum over $l_i\in
L_A(u_i)$, taking its unique partners at the other slots. The
lift does not depend on the choice of $i$ and has each one-slot
marginal $\zeta_A$. It is $\sigma$-finite, by restricting any slot
to its first $n$ labels and increasing $n$. Given $(u,l)$ at
slot $i$, the parameter law is $\pi_*^d(dp\mid u_i=u)$ since
every such $p$ gives a unique completion. Apply the matching to
get the point at $j$. This probability kernel acting on functions
defines $K_{ij}^d$. It is contractive, with adjoint $K_{ji}^d$,
by the marginal and symmetry assertions. Equivariance makes it
commute with $D$. The kernels can be taken measurable also in
$d$, by the same disintegration convention as before.

In the weighted square with inner component $d\in A$ fixed,
take a match of type $A$ on row $i$. It can be extended down
each column, since all these lines belong to the appropriate
column groups by part 2. The other two rows are then also matched.
Indeed, conditioning on the full square parameter as in
Section~\ref{sec:joining}, the product of all nine representatives
is constant by the column relations. So is its quotient by the
row $i$ product. The two remaining rows are independent given
this parameter, making each of their two products constant as
well. This proves exactness. The columns preserve type, so these
row matches have type $A$. It also follows that all row components
belong to $A$ whenever one does. The argument works in each
row order and with every possible initial label on a common
conull set.

Restrict to this event, of probability $\rho(A)$, normalize,
and lift by counting the compatible arrays. Every row now has
the lift of the weighted parameter law conditioned on its component
in $A$. In particular its transition from 1 to 2 is $M_{12}$.
Given a labelled row $i$, the transitions along columns 1 and 2
to row $j$ are independent applications of $K_{ij}^d$ by the
conditional independence of the two column parameters proved
above. Indeed fixing the row label does not reweight the parameter
kernel, since completion is unique on every compatible square.
Testing the pair in row $j$ with two $L^2(\zeta_A)$ functions and
conditioning on row $i$ proves \eqref{eq:componentidentity} as
in \cite[Lemma 5.3]{OAI}.

Write $M=M_{12}$ and $K=K_{ij}^d$. We have $M=K^*MK=KMK^*$,
the second identity by reversal. Hence $M=PMP$ for both
$P=K^*K$ and $P=KK^*$. Iteration and strong convergence of
$P^n$ to the projection onto its fixed space show that both
$P$ act as identity on the closed range spans of $M$ and $M^*$.
It follows from $M=K^*MK$ that $KM=MK$, and likewise for $K^*$.
Thus the closed range span is reducing and $K$ is unitary on it.
This proves the theorem.
\end{proof}

\section{A finite obstruction to recurrence}\label{sec:obstruction}

Use the weighted joining in Theorem~\ref{thm:types} with
$B=\mathsf C(X|\mathcal H)$ for an ergodic $X$. Write $b(u)$ for the
$B$ factor of $u$. Fix a measurable enumeration of the nonconstant
lines in Theorem~\ref{thm:representation}, with no repetitions.
Use unit phase representatives $\chi_{u,k}$,
$1\le k\le n(u)\le\infty$. Write $\ell_k(u)$ for their lines.
We compare a line at one position with a \emph{conjugate} line at
another. For example, in the law $(x,y,x+y)$ on a compact abelian
group, positions 1 and 3 have matched lines indexed by a character
and its conjugate.

\begin{theorem}\label{thm:obstruction}
Suppose a finite measurable colouring on $X$ has zero monochromatic
probability in its weighted joining. For $i=2,j=3,s=1$, there are
\begin{itemize}
\item a set $D_0$ of positive measure in $B$,
\item a positive-measure set $A\subseteq\{u:b(u)\in D_0\}$ in $U$,
\item a finite integer $M$, with all first $M$ lines defined on $A$,
\end{itemize}
such that for almost every parameter $p$ with
\begin{equation}\label{eq:obstructionregion}
 u_i,u_j\in A,\qquad b(u_s)\in D_0 ,
\end{equation}
there is a match of $\ell_k(u_i)$ to $\overline{\ell_{k'}(u_j)}$
with $1\le k,k'\le M$ and $k\ne k'$.
The event \eqref{eq:obstructionregion} has positive probability
even if $A$ is replaced by \emph{any} positive-measure subset of $A$.

One may prescribe any positive-measure set in $U$ and require
$A$ to be contained in it. One may also start with any measurable
ordering and choice of representatives of the lines.
\end{theorem}

\begin{proof}
For each colour $a$ write $f_a$ for its indicator, pulled back to $Y$,
and put
\[
 d_a(b)=\mathbb E(f_a\mid B)(b),\qquad
 v_{a,k}(u)=\int f_a\overline{\chi_{u,k}}\,d\eta_u .
\]
The conditional mean of $f_a$ at $u$ is $d_a(b(u))$.
Choose $D_0$ where the set of colours of positive conditional
mean is a fixed set $I$ and all their conditional means are
at least $\delta>0$. Its preimage can be taken to meet
the prescribed set in positive measure, by a countable cover.

For every positive-measure $A$ over $D_0$,
\eqref{eq:obstructionregion} has positive probability.
In fact $B$ pulls back inside $\mathsf C(Y|\mathcal H(Y))$
by functoriality, so Proposition~\ref{prop:independentB} applies
to the indicator of $D_0$ in position $s$. By \eqref{eq:weighted} the probability is
\[
 \mu_B(D_0)\int\mathbb E({\bf1}_A\mid\mathcal F(Y))^2>0 .
\]

Choose $0<\epsilon<\delta^2/5$. By Bessel's inequality restrict
the prescribed set over $D_0$ to a positive-measure subset on
which the first $M$ lines exist and
\[
 \sum_{k>M}|v_{a,k}(u)|^2\le\epsilon^2\qquad(a\in I).
\]
If a finite length occurs on positive measure take it for $M$,
allowing zero. Include $k=0$ with $\chi_{u,0}=1$. Shrink the
set further to a positive-measure $A$ on which
\begin{enumerate}
\item for each $a\in I$ the vectors $(v_{a,k}(u))_{k=0}^M$
have Euclidean diameter at most $\epsilon$,
\item the phase vector $(\chi_{u,k})_{k=1}^M$ visits a single
fixed box of coordinate diameters at most $\epsilon$ with
positive $\eta_u$-probability at every $u\in A$.
\end{enumerate}
For the second condition partition the finite torus into such
boxes and take one visited on a positive set of fibres.

Fix a typical parameter in \eqref{eq:obstructionregion}
without the indicated off-diagonal match. Let $J$ be the indices
in $\{0,\ldots,M\}$ matched to their own conjugates, including
zero. For $k\in J$ the phase
$b_k=\chi_{u_i,k}(y_i)\overline{\chi_{u_j,k}(y_j)}$ is determined
by $y_s$. By \eqref{eq:inverse} the conditional probability that
$i,j$ both have colour $a$, given $y_s$, is
\[
 p_a(y_s)=\sum_{k\in J}
   v_{a,k}(u_i)\overline{v_{a,k}(u_j)}\, b_k +R_a(y_s),
                 \qquad \|R_a\|_\infty\le2\epsilon .
\]
Indeed test against any bounded function of $y_s$. In the series
of phases determined by matched partners each of the two tails
costs at most $\epsilon$ uniformly by Bessel and Cauchy--Schwarz.

The uniform tail estimate is important here, since no quantitative
lower bound on the measure of the box is available.
By pair independence the two phase vectors visit the chosen box
simultaneously with positive probability. There $|b_k-1|\le\epsilon$
for all $k\in J$. Replacing $b_k$ by one and then the coefficient
vector at $u_j$ by that at $u_i$ costs at most $2\epsilon$ more,
again by Cauchy--Schwarz. Thus simultaneously for all $a\in I$,
\[
       p_a(y_s)\ge \sum_{k\in J}|v_{a,k}(u_i)|^2-4\epsilon
                  \ge\delta^2-4\epsilon>0 .
\]
This is impossible because $y_s$ has a colour in $I$ almost surely
and the probability for that colour must vanish. In particular
$M=0,1$ cannot occur.
\end{proof}

\section{A restriction on projective actions}\label{sec:projective}

Here we exclude an infinite commutator quotient for exact relations
at positive weighted frequency. The proof works in arbitrary
characteristic. It uses the spread of the three ratios in discrete
groups, and two different rank bounds for a finite algebra.

Write $\mathbb P_*$ for any of the successive ultralimits of
the weighted probabilities of Section~\ref{sec:weighted}, as a
finitely additive probability on sets of pairs. As before put
$r_i=P_i/P_3$ for $i=1,2$.

\begin{lemma}\label{lem:boundedquot}
For a surjective homomorphism $\eta:D\to H$ onto an infinite group of bounded
exponent, every fixed value of each of
$\eta(r_1),\eta(r_2),\eta(r_1/r_2)$ has $\mathbb P_*$-measure zero.
For every homomorphism $\xi:D\to E$ onto a finite group, the
law of $\xi(r_1)$ conditioned on a value of
$\xi(r_2)$ of positive probability is uniform on $E$.
\end{lemma}
\begin{proof}
First consider a quotient $H'$ of $D$ of bounded exponent.
For $r_1$ and $r_1/r_2$ the scalar ratio averages have limit
zero at every nontrivial character by Theorem~\ref{thm:weighted}
applied to circle rotations. For $r_2$ the limit is the indicator
of $\mathscr F$. The characters of any given bounded order in
$\mathscr F$ form a countable set. Indeed the exponent $t$ must
be zero, by raising to a common power also killing the Dirichlet
character, and the possible finite modifications take values
among roots of unity of bounded order. Thus if $H'$ is infinite
the limits vanish almost everywhere for Haar measure on
$\widehat{H'}$. Integrating the scalar averages now gives the
assertion about atoms by orthogonality. This uses the successive
error bounds and reverse Fatou as in Section~\ref{sec:weighted},
before taking ultralimits.

For a finite quotient $D/\ker\xi$ the same theorem, applied to
the translation action with its uniform measure, says that the
first point is uniform and independent of the last two. Subtract
the last point from the other two in additive notation. The first
difference remains uniform independent of the second.
\end{proof}

Let $k$ be a field, $V$ a vector space over $k$, and
$U:D\to\mathrm{GL}(V)$ a projective representation. Thus
$U(1)=1$ and $U(q)U(t)$ is a nonzero scalar multiple of $U(qt)$.
Its commutators are scalars
\[
 U(q)U(t)U(q)^{-1}U(t)^{-1}=\beta(q,t)1 .
\]
The ordinary commutator identities show that $\beta$ is an
alternating bicharacter.

\begin{theorem}\label{thm:projective}
Suppose $\beta$ has finite image. Let $v_1,v_2,v_3\in V$ be
fixed, not all zero. Suppose on a set of
positive $\mathbb P_*$-measure one has
\begin{equation}\label{eq:projective}
 c_1U(r_1)v_1+c_2U(r_2)v_2+c_3 v_3=0,
 \qquad c_1c_2c_3\ne0 .
\end{equation}
The coefficients may vary arbitrarily in $k^\times$ with the pair.
More generally they may be units of a fixed commutative unital
$k$-subalgebra $C$ of $\operatorname{End}_k(V)$ commuting with
every $U(q)$.
Then $\beta$ is trivial on a finite-index subgroup of $D$
paired with \emph{all} of $D$. On this subgroup the projective
representatives can be rescaled to give an ordinary representation.
\end{theorem}

\begin{proof}
Write $R=\{q:\beta(q,\cdot)=1\}$ and $H=D/R$, in additive
notation on $H$. Suppose $H$ is infinite. Its exponent divides
the order of the finite cyclic group generated by the commutators.
That order is prime to the characteristic in positive characteristic.
We have a nondegenerate bicharacter on $H$.

\smallskip
\noindent\emph{Making the centre act by scalars.}
Take the module generated by the three vectors over the unital
$k$-algebra generated by $C$ and the $U(q)$, taking $C=k$ in the scalar case. It is nonzero and finitely
generated, so has a simple quotient. Indeed a union of a chain
of proper submodules is proper by finite generation.
The images of the three vectors are not all zero and satisfy the
same relations. The images of the operators for $R$ commute with
the algebra, so every nonzero element of the ring they and $C$
generate on the simple quotient is invertible as a module map.
Adjoin their inverses there. This gives a field of scalars over
which the action is linear. We may then extend scalars further to
an algebraically closed infinite field $K$. The nonzero vectors
remain nonzero. There is now a choice of operators $U_h$ indexed
by $h\in H$ with $U_0=1$ and $U_x U_y$ proportional to $U_{x+y}$.
Write $v_i$ for the resulting vectors.

Two surviving vectors alone are impossible. Otherwise the
corresponding ratio of the two indices in $H$ sends a fixed line
to a fixed line on the positive-measure set. The stabilizer $S$
of the line is isotropic for $\beta$, by restricting the commutator
to the line. It has infinite index. In fact if its index were finite,
$s\mapsto\beta(s,\cdot)$ would inject $S$ into the finite group
of characters of $H/S$, forcing $H$ finite. The ratio thus lies
in a fixed coset of $S$, impossible by Lemma~\ref{lem:boundedquot}.
Just one surviving vector is impossible as well.

\smallskip
\noindent\emph{A small span from many equations.}
Write $a,b\in H$ for the images of $r_1,r_2$. For any $n$ select
$n$ occurrences of \eqref{eq:projective} such that the $a_i$ are
all distinct, the $b_i$ are all distinct and the differences
$a_i-b_i$ are all distinct. This is possible by
Lemma~\ref{lem:boundedquot} and finite additivity. Let $L$ be
the finite subgroup generated by all the selected elements,
and put
\[
 W_L=\operatorname{span}_K\{U_x v_j:x\in L,\quad 1\le j\le3\}.
\]
For each $x\in L$ the vector $U_xv_1$ is a linear combination
of the two vectors with indices $(x-a_i+b_i,2),(x-a_i,3)$,
for every $i$. Indeed multiply the $i$th equation by $U_{x-a_i}$
and absorb the scalars. These $n$ pairs of indices are disjoint.
The same statement holds for each of the other two positions,
using the other two distinctness conditions.

Sample each of the $3|L|$ indices independently with probability
$t=n^{-1/3}$. For any index the probability of missing at least
one entry of every one of its recovery pairs is $(1-t^2)^n$.
Add all such missed indices to the sample. The resulting vectors
span $W_L$, so by expectation
\begin{equation}\label{eq:smallrank}
 \dim W_L\le3|L|\big(t+(1-t^2)^n\big)=o_{n\to\infty}(|L|).
\end{equation}

\smallskip
\noindent\emph{A large span from the commutators.}
For $h\in H$ write $\xi_h=(\beta(x,h))_{x\in L}$.
This character of $L$ is valued in $K^\times$ and the map to the
finite character group is onto. Indeed its image has trivial
annihilator by nondegeneracy. Finite character duality applies
since $|L|$ is invertible in $K$ and all required roots of unity
exist there. By Lemma~\ref{lem:boundedquot}, if the probability
of \eqref{eq:projective} is at least $\epsilon>0$, there is a
fixed value $\psi$ of $\xi_b$ such that the equation occurs
with $\xi_b=\psi$ for at least $\epsilon |L|$ distinct values
of $\xi_a$. This follows by conditioning on $\xi_b$.

Choose a linear functional $\phi$ with $\phi(U_xv_1)\ne0$ for
all $x\in L$. This avoids finitely many proper hyperplanes on
the finite span, and we extend it to the whole vector space.
Let $R_j\subset K^L$ be the range of
\[
 \theta\longmapsto(\theta(U_xv_j))_{x\in L}
\]
over all linear functionals. Its dimension is at most $\dim W_L$.
For any one of the selected character values of $\xi_a$, choose
a corresponding occurrence with $\xi_b=\psi$. Apply $U_x$
to its equation for every $x\in L$, then apply
$\phi\circ U_a^{-1}$. Commuting the operators gives
\[
 \big(\xi_a(x)\phi(U_x v_1)\big)_{x\in L}
       \in R_3+\psi R_2 ,
\]
where multiplication on the right is pointwise. The indicated
vectors are linearly independent as $\xi_a$ varies, by character
independence and the choice of $\phi$. It follows that
$\epsilon |L|\le2\dim W_L$, contradicting \eqref{eq:smallrank}
for large $n$. Hence $R$ has finite index. Finally $R$ is free
abelian as a subgroup of $D$. Choosing the given representatives
on a free basis and multiplying their powers gives the asserted
rescaling.
\end{proof}

\section{Prime values and finite defects}\label{sec:scalar}\label{sec:defects}
Say a homomorphism $\eta:D\to A$ into an abelian
group has the \emph{finite-value property} if there is a finite
subgroup $F\le A$ with
\[
 \sum_{p:\eta(p)\notin F}1/p<\infty .
\]
The terminology refers to values at the primes with a summable
exceptional set. In a rational vector space the only possible $F$ is trivial.
For each $\epsilon>0$, some finite $E_\epsilon\subset A$ contains
all three $\eta(P_i)$ except on a set of upper triangular density
$<\epsilon$. Discard large exceptional primes using Lemma~\ref{lem:conc}
and truncate the valuations at finitely many small primes.

\subsection{The dependence of multiplicative averages on scale}

Let $w_N(n)$ be vectors of norm at most one in a Hilbert
space depending on $N$. Assume $w_N(pn)=T_{N,p}w_N(n)$
for unitaries $T_{N,p}$ and primes outside a fixed finite set.
Write $B_N(s)$ for the average of $w_N$ up to $e^sN$.
These functions are uniformly Lipschitz up to $o(1)$ on fixed
compact intervals by counting the difference of intervals.
For fixed $P,s$,
\begin{equation}\label{eq:scalebessel}
  \sum_{p\le P}\frac{\|B_N(s)-T_{N,p}B_N(s-\log p)\|^2}{p}
        \le1+o(1),
\end{equation}
omitting the exceptional primes. Indeed on this interval
the centered divisibility indicators have limiting squared
norms $(p-1)/p^2$ and zero limiting cross terms. Use Bessel
with their Gram matrix on each coordinate and sum.

We use one elementary observation. For $0<\epsilon<1$ there
is a $\delta>0$ such that after deleting any set of primes of
finite reciprocal sum, arbitrarily large remaining primes $p,q$
satisfy $\delta\le\log(q/p)\le\epsilon$. Indeed if this fails,
divide each late log interval $[j,j+1)$ into at most
$2/\epsilon$ pieces of length at most $\epsilon$. All remaining
primes in each piece then have logs in a subinterval of length
$\delta$. On $[X,e^\delta X]$ the reciprocal mass of primes is
$O(\delta\log(1/\delta)/\log X)$ for small fixed $\delta$ and
large $X$, by bounding their product via
$\binom{\lfloor X\rfloor+\lceil2\delta X\rceil+1}
         {\lceil2\delta X\rceil+1}$, allowing the lower endpoint
prime separately. Summing contradicts
$\sum_{p\le e^J}1/p\ge\log J-O(1)$ for small enough $\delta$.
The latter bound follows by including the harmonic sum in the
truncated Euler product.

For fixed $h\ge0$ and any fixed finite list of $s$, there are
unitaries $U_N$ in the group generated by the $T_{N,p}$ such that
\begin{equation}\label{eq:scaletranslate}
 B_N(s+h)=U_N B_N(s)+o(1)
\end{equation}
simultaneously for the list. Indeed fix $\epsilon,\delta$ as
above and put $\tau=\epsilon\delta/(1+h)$. Use
\eqref{eq:scalebessel} at a fixed $\tau$-mesh covering all
intervals $[s,s+h]$. For fixed cutoff and large $N$ the primes
giving a numerator norm above $\tau$ at any mesh point have
bounded total reciprocal mass depending only on this mesh
and $\tau$. Thus for sufficiently large fixed cutoff we find
good $p,q$ with $a=\log(q/p)\in[\delta,\epsilon]$ by the
same binomial estimate. By the Lipschitz bound, uniformly
for $t,t+a$ in any one of these intervals,
\[
 B_N(t+a)=T_{N,q}T_{N,p}^{-1} B_N(t)+O(\tau).
\]
Indeed $t+a-\log q=t-\log p$. Iterate $\lfloor h/a\rfloor$
times, costing $O(h\tau/\delta)$ by unitarity. The final gap
is at most $\epsilon$. Let $\epsilon$ tend to zero to obtain
the assertion. Negative shifts follow by inversion.

\begin{lemma}\label{lem:finiteatom}
Let $u_N:D\to H_N$ be homomorphisms to discrete abelian groups.
If some value on $[N]$ has mass at least $\delta>0$, then
there are subgroups $F_N\le H_N$ of order at most $1/\delta$
with
\[
 \sup_{P\ge2}\limsup_N\sum_{p\le P:\,u_N(p)\notin F_N}1/p\ll_\delta1.
\]
\end{lemma}
\begin{proof}
Use $w_N(n)=\delta_{u_N(n)}$ in $\ell^2(H_N)$, with translation
by $u_N(p)$. Choose a threshold between
$1/(\lfloor1/\delta\rfloor+1)$ and $\delta$ at distance
$\gg_\delta1$ from all entries of $B_N(0)$, possible since
only boundedly many exceed half the lower endpoint. Let $F_N$
stabilize the nonempty superlevel set under translations,
so its order is at most $1/\delta$.

By \eqref{eq:scaletranslate} with $s=0$, $B_N(h)$ is within
$o(1)$ of a translate of $B_N(0)$, uniformly on fixed compact
intervals of $h$ by a finite mesh. Thus the threshold remains
separated there. On each such interval containing zero the
superlevel set stays fixed for large $N$, since individual
jumps are $o(1)$. Apply \eqref{eq:scalebessel} at zero.
The numerator norms at primes outside the stabilizer are
bounded below in terms of $\delta$ for each fixed cutoff,
proving the claim.
\end{proof}

\begin{lemma}\label{lem:scalartwist}
For completely multiplicative phases $f_N$ converging pointwise
to $f$ and a fixed Dirichlet character $\chi$, take
$w_N=f_N\overline\chi$. Along any subsequence where $B_N$
converges on the rationals it converges to a continuous $B$
on the line. If $B$ is nonzero then
\[
 B(s)=B(0)e^{its},\qquad
 \sum_p |f(p)-\chi(p)p^{it}|^2/p<\infty
\]
for some real $t$.
\end{lemma}
\begin{proof}
Now the operators in \eqref{eq:scaletranslate} are unit scalars,
so for each $h$ we have $B(s+h)$ equal to one constant phase
times $B(s)$ by including a fixed point of nonvanishing in the
list. These phases form a continuous character. The prime
estimate follows from \eqref{eq:scalebessel} at zero.
\end{proof}

For $t\ne0$ we have $\sum_p|1-p^{it}|^2/p=\infty$. Otherwise,
on deleting the primes with $|1-p^{it}|>1/n$ in the elementary
observation, we obtain a limiting gap $0<h<2\pi/|t|$ with
$e^{ith}=1$. For a nonprincipal Dirichlet character $\chi$ the
sum of $1/p$ over primes with $\chi(p)\ne1$ also diverges.
Otherwise $|L(\sigma,\chi)|/\zeta(\sigma)$ stays bounded below
as $\sigma\downarrow1$ by the Euler product, contradicting
bounded partial sums of $\chi$. These facts give uniqueness by
taking powers killing finite-order characters.
In particular if $f(p)$ belongs
to a fixed finite group off primes of finite reciprocal sum,
the exponent is zero and $f(p)=\chi(p)$ outside another such set.

\begin{lemma}\label{lem:fixedatom}
Let $\eta:D\to A$ be a homomorphism. Suppose the largest atom of
the law of $\eta(n)$ on $[N]$ or of $\eta(r_2)$ on the ordinary
triangle has mass bounded away from zero along a subsequence.
Then $\eta$ has the finite-value property. The location of
the atom may depend on $N$.
\end{lemma}
\begin{proof}
For $[N]$ use Lemma~\ref{lem:finiteatom}, taking a pointwise
subsequential limit of subgroup membership on $\eta(D)$.
The limit subgroup retains the size bound, and Fatou gives
the assertion. For the ratio use the two rotations in the
proof of Theorem~\ref{thm:derivative} below on the set where
the specified atom occurs. Subtracting the two equalities
cancels $\eta(|z|^2)$, giving
\[
 \eta(L_1)+\eta(L_2)-\eta(L_3)-\eta(L_4)=a
\]
on a positive proportion of a fixed dilated polygon,
for the four pairwise nonproportional linear factors of
the two rotated $P_2$ and a constant $a$. By
Lemma~\ref{lem:atomic} below some value of $\eta$ on
$[\lfloor CN\rfloor]$ has mass bounded below. This reduces
to the first case.
\end{proof}

We record one elementary real-parameter observation. If $v$
is a real homomorphism and $\exp(itv)\in\mathscr P$ for a
positive-measure set of $t$, then for all $t$ it has trivial
Dirichlet character and exponent $\alpha t$ for one $\alpha$.
Indeed in \eqref{eq:pret} fix one Dirichlet character and
bounds on $|t|$, the exponent and the prime sum so as to
retain positive measure. These conditions give a compact
set by projecting closed conditions on bounded parameters.
The differences of the compact set contain an interval about
zero by continuity
of translations in $L^1$. On this interval the Dirichlet
character is trivial and the exponent bounded. By uniqueness in
\eqref{eq:pret} and taking products, the interval generates the
whole real line with trivial characters and an additive exponent,
necessarily linear by the local bound.

Say a map $f:D\to A$ to an abelian group has \emph{finite defect}
if
\[
 \{ f(qt)-f(q)-f(t):q,t\in D\}
\]
is finite. We sometimes write the target multiplicatively, with
the corresponding quotient in this definition. No further condition
on the dependence of the error on $q,t$ is imposed.

\begin{lemma}\label{lem:floor}
Any map of finite defect can be written
\begin{equation}\label{eq:floor}
 f(q)=\lambda(q)+\sum_{j=1}^d a_j\lfloor u_j(q)\rfloor+e(q),
\end{equation}
where $\lambda:D\to A$ and $u_j:D\to\mathbb R$ are homomorphisms,
the $a_j$ generate the free part of the subgroup generated by the
defects, and $e$ takes finitely many values.
\end{lemma}
\begin{proof}
Lift the quotient homomorphism modulo the subgroup of defects
to $\lambda$ by lifting on primes. On subtracting $\lambda$,
project to each free coordinate of that finitely generated group.
For the resulting integer function $v$ the limit
$u(q)=\lim_{n\to\infty}2^{-n}v(q^{2^n})$ exists by a geometric
series bound on successive differences. It is additive under
multiplication by commutativity and bounded defect, and $v-u$
is bounded. The remaining integer errors and the torsion
coordinate give $e$.
\end{proof}

For every homomorphism $h:D\to G$ to a compact metrizable abelian
group, the pair $(h(r_1),h(r_2))$ has limiting law equal to
Haar on $\overline{h(D)}$ times Haar on a closed subgroup
of it. The latter is the annihilator of the characters pulling
back into $\mathscr F$. This is Theorem~\ref{thm:weighted}
for translations, or follows by testing characters of this pair.
We use the resulting upper bound for closed sets also under
$\mathbb P_*$, by continuous majorants.

\begin{lemma}\label{lem:defatom}
Let $f:D\to A$ and $g:D\to B$ be maps of finite defect.
For any quotient maps $\pi:A\to A'$, $\sigma:B\to B'$,
any finite set $E\subset B'$ and any function $a:E\to A'$,
\[
 \mathbb P_*\{\sigma g(r_2)\in E,\
           \pi f(r_1)=a(\sigma g(r_2))\}
 \le \frac{C(f,g)}{|\pi f(D)|},
\]
with right side zero for an infinite image. If $A'=B'$ the
same bound holds for $\pi f(r_1)+\sigma g(r_2)=b$ at any
fixed $b$, without restricting either value. In particular a
single value of $f(r_1)$ of positive weighted frequency forces
$f$ to have finite image. The same single-value conclusion holds with $r_1/r_2$
in place of $r_1$.
\end{lemma}
\begin{proof}
Here is a finite list of possible outputs on compact coordinates.
For $f$ take any finite collection of circle characters of $A'$
and denote the combined map on $A$ via $\pi$ by $\chi$.
Use compact coordinates
\[
 h_f(q)=\left(\chi\lambda(q)+\sum_j u_j(q)\alpha_j,\
                 (u_j(q)\bmod 1)_j\right),
\]
where the $\alpha_j$ are real vector lifts of $\chi(a_j)$ and
the first entry is taken modulo the integer lattice.
These coordinates form a homomorphism. For a point $(y,z)$ in
the resulting torus, allow as outputs
\[
 y-\sum_j s_j\alpha_j+\chi(e),\qquad
 s_j\in[0,1],\quad s_j\bmod 1=z_j,\quad e\in e(D).
\]
This list contains $\chi f(q)$ at $h_f(q)$, has uniformly bounded
length, and the event that any fixed output is allowed is closed.
Use the analogous construction for $g$.

Choose $n$ elements $q_l$ with all $\pi f(q_l)$ distinct.
Take enough characters to separate these and the finitely many
specified values of $a$ in $A'$, and correspondingly the
elements of $E$ in $B'$. This is possible by duality for
discrete abelian groups. By the compact law above we may bound
our probability by the probability for independent compact
points of the two slots that the two lists permit the required
values. In particular the list in the second slot allows at most
a fixed number of members of $E$.

For any fixed target in the first slot the probability it is
allowed is $O_f(1/n)$. Indeed translate the first Haar point
by $h_f(q_l)$ for each $l$. At a fixed point, comparison of
an allowed output at the translated point with an allowed
output at the initial point gives the difference $\chi f(q_l)$
up to one of boundedly many errors. This follows by adding
the lifts $s_j$ and $\{u_j(q_l)\}$, with carries from a fixed
finite set, and using the finite list of errors in
\eqref{eq:floor}. Thus the fixed target is allowed for only
boundedly many $l$, since the $\chi f(q_l)$ are distinct.
Integrating and using translation invariance proves the bound.
Condition on the second list and then take $n$ as large as
possible to obtain the assertion. For the sum condition take
the same characters on the common target, separating the $n$
specified first values. The condition that two allowed outputs
sum to the prescribed point is again closed, by compactness of
the lift parameters. Each allowed second output specifies only
one first target, giving the same estimate by conditioning.
For $r_1/r_2$, the compact
coordinate alone is again Haar on the full image closure, since
the coordinate at $r_1$ is independent of that at $r_2$.
\end{proof}

One observation works for any of our limits, even finitely
additive ones. If a real variable $Z$ lies in a fixed bounded
interval with positive probability, the frequencies $t$ with
$\mathbb E\exp(itZ)\ne0$ cannot lie in a Lebesgue null set.
Otherwise choose arbitrarily small $t>0$ with every nonzero
integer multiple outside that set. Then $\exp(itZ)$ is uniform
on the circle by trigonometric approximation, bounding the
interval probability by the normalized length of its image
arc, which tends to zero.

In particular for real homomorphisms $u,v$,
\begin{equation}\label{eq:escape}
 u(r_1)+v(r_2)\ \text{escapes bounded intervals if }u\ne0
\end{equation}
in weighted probability. Indeed the compact law gives zero
average at every frequency except the countably many with
$\exp(itu)$ trivial on $D$. This covers $u(r_1)$ and
$u(r_1/r_2)$.

\subsection{Finite sets depending on the outer parameters}
We need one more feature of the order of the weighted limits.
For the next lemma allow an event to depend also on the cutoff
$r$ and the sector parameter $L$ of Section~\ref{sec:weighted},
and still use the same successive ultralimits.

\begin{lemma}\label{lem:defmoving}
Let $f:D\to A$ have finite defect. Suppose that with positive
weighted probability
\[
 f(r_2)\in E_{r,L},
\]
where each $E_{r,L}\subset A$ is finite with no bound on its
size. Then there is a fixed finite set containing $f(r_2)$
with weighted probability one. Also there are finite sets
$G_{r,L}$ containing $f(r_1)$ with weighted probability one
in this same successive sense.
\end{lemma}
\begin{proof}
Take one fixed pair $r,L$ for which the inner successive
probability is positive. Write $B$ for the finitely generated
subgroup of defects, and $\eta=f\bmod B$, a homomorphism.
By fixing further parameters down to an unbounded sequence
of $N$, some fixed value of $\eta(r_2)$ has positive upper
triangular density. Thus $\eta$ has the finite-value property
by Lemma~\ref{lem:fixedatom}.
Divide its image by the finite subgroup there. In this quotient,
$\eta$ is trivial on primes outside a summable set.
Consequently $\eta(r_2)=\eta(q_2)$ in the quotient up to an error
in probability tending to zero in the inner limits, by the
same prime counts as in Lemma~\ref{lem:conc}.
The images of the primes above $r$ in this quotient must generate
a finite subgroup. Indeed if some has infinite order, its exponent
alone precludes an atom as $K\to\infty$. Otherwise take any finite
list of them. The exponent products for this list converge to
uniform measure on the finite subgroup they generate,
independently of the other primes. Thus the mass of the fixed
finite set is at most its size divided by that subgroup order
in the limit, proving bounded order for all the lists.
Restoring the finite subgroup shows that $\eta(D_{>r})$ is finite,
where $D_{>r}$ is generated by primes exceeding $r$.

Therefore $f(D_{>r})$ lies in a finitely generated abelian subgroup.
Project it to each free integer coordinate. The resulting map
differs by a bounded amount from a real homomorphism $v$ on
$D_{>r}$ by the doubling argument of Lemma~\ref{lem:floor}.
Extend $v$ by zero at the remaining primes. We claim that
\[
 v(p)=\alpha\log p\qquad(p>r)
\]
for some $\alpha\in\mathbb R$ depending on the coordinate.

Indeed $v(r_2)$ lies in a fixed bounded interval at positive
inner probability since $r_2\in D_{>r}$ on these grids.
By the frequency observation at \eqref{eq:escape},
the inner scalar average of $\exp(itv(r_2))$ is nonzero
for a set of $t$ of positive outer measure. Each such phase
is pretentious by \eqref{eq:scalar} on the fixed grids.
The real-parameter observation following Lemma~\ref{lem:fixedatom}
therefore gives exponent $\alpha t$ and trivial character
for all $t$. If for some prime $p>r$
we had $v(p)\ne\alpha\log p$, then for all but countably many
$t$ the scalar average of $\exp(itv(r_2))$ would tend to zero
in the inner successive limits. Indeed \eqref{eq:crtscalar}
applies even at this fixed $r$ since the Dirichlet character is trivial. The drift is independent of the choices in $q_2$, and
averaging its exponent at $p$ gives cancellation as $K\to\infty$.
This would leave only countably many frequencies,
a contradiction.

Keep this first cutoff fixed, now denoted by $r_0$. On all later
grids with $r\ge r_0$ the second ratio belongs to $D_{>r_0}$
and has bounded logarithm, so all free coordinates are bounded
by fixed constants. For the first ratio divide out its part
supported on primes up to $r_0$, which has just finitely many
possibilities for each $r$. The remaining logarithm is bounded
in terms of $r,L$ since $r_1$ is bounded away from zero for
each fixed sector in the inner limit. This again leaves finitely
many choices for every free coordinate. Restoring the removed
part adds only finite choices by the finite-defect condition,
proving both claims.
\end{proof}

\subsection{Scalar equations in characteristic zero}
\begin{theorem}\label{thm:defscalar}
Let $f:D\to k^\times$ have finite defect, $k$ a field of
characteristic zero. Suppose for fixed nonzero coefficients
\begin{equation}\label{eq:defscalar}
 A f(r_1)+B f(r_2)+C=0
\end{equation}
on a set of positive weighted frequency. Then either $f$ has
finite image or $q^{-2}f(q)$ has finite image. In the second
case, on solutions outside a set of triangular density zero,
\[
 A r_1^{-2} f(r_1)=B r_2^{-2} f(r_2)=-C .
\]
\end{theorem}
\begin{proof}
Embed the countable subfield generated by the data in $\mathbb C$.
By Lemma~\ref{lem:floor} we can write
\[
 f(q)= e_0(q)\exp(l(q))\,\theta(q)
               \exp\left(-\sum_{j=1}^d s_j\{u_j(q)\}\right)
\]
where $e_0$ is finite valued, $l,u_j$ are real homomorphisms,
$\theta$ is a circle-valued homomorphism and the $\exp(s_j)$
are multiplicatively independent. Indeed choose logarithms
of the free defect generators and absorb the unrounded linear
parts into the modulus and argument of the homomorphism.
Use compact coordinates $h=(\theta,(u_j\bmod1)_j)$.

We first note a property of a closed subgroup $G$ of this
torus. If on a set of positive Haar measure in $G$ the expression
\begin{equation}\label{eq:expgraph}
 \theta\exp\left(-\sum_j s_j x_j\right),
 \qquad x_j\in[0,1]\text{ lifting the last coordinates},
\end{equation}
can take a fixed nonzero value, then $G$ is finite.
Indeed each component of a closed subgroup of a finite-dimensional
torus is a translate of a subtorus, and there are finitely many
components, by the lattice description of the annihilator.
In real coordinates on a fundamental parallelepiped the equation
requires the exponential of a complex affine function to be
constant, with just finitely many branch choices. Hence its
linear part vanishes on the tangent subspace, since otherwise
each such level has measure zero. For any integer vector
$(k_0,k_1,\ldots,k_d)$ in the tangent subspace this gives
$2\pi i k_0=\sum_j s_j k_j$. Multiplicative independence forces
all $k_j$ to vanish. These integer vectors span the tangent
subspace, proving the assertion.

If $l=0$, use the compact law and allow independently the
finite choices of $e_0$ and the endpoint choices in
\eqref{eq:expgraph}. The resulting constraint on the two compact
points is closed. Conditional on the second point, the first
expression must take one of finitely many values. Thus positive
probability forces $\overline{h(D)}$ finite by the observation.
In this case $f$ has finite image.

Suppose $l\ne0$. On solutions outside sets of weighted frequency
zero the first summand must become small and the second must
approach $-C$. Precisely, for each $\epsilon>0$ the solutions
with $|f(r_1)|\ge\epsilon$ have frequency zero. In fact both
$l(r_1)$ and $l(r_1/r_2)$ escape bounded intervals, whereas
the two largest of the three absolute summands are within a
factor two. The discrepancy between $\log |f|$ and $l$ is
bounded. It follows in particular that $l(r_2)$ is bounded on
a set of positive weighted frequency.

By the frequency observation at \eqref{eq:escape} and the
compact law, $\exp(itl)\in\mathscr F$ on a set of positive
measure, hence for every $t$ since a measurable subgroup of
positive measure contains an interval about zero. The
real-parameter observation following Lemma~\ref{lem:fixedatom}
gives exponents $\alpha t$ and trivial characters. Taking $t=1$
and $\sqrt2$ shows
\[
 l(p)=\alpha\log p
\]
at every prime outside a finite set. Therefore $l(r_2)$ tends
to zero in weighted probability. Indeed $P_2,P_3$ avoid the
finite exceptional primes eventually and $\log r_2$ tends to
zero on the prescribed sectors.

The second compact point now has to satisfy
\eqref{eq:expgraph} with one of the targets $-C/(B e_0)$ on
a set of positive probability. To see this apply the closed-set
bound with an arbitrarily small closed neighbourhood of these
targets and then shrink the neighbourhood. The compact subgroup
supporting its Haar law is therefore finite. Raising each
coordinate character to a common power killing this subgroup
gives a character pulling back to $\mathscr F$, by the
annihilator description of the law. Consequently, off a fixed
finite set of primes,
\[
 \theta(p)=p^{i\beta}\epsilon(p),\qquad
 u_j(p)=b_j\log p+e_j(p)/d_0 ,
\]
where $b_j,\beta$ are real, $e_j(p)$ are integers, $d_0$ is
fixed and the $\epsilon(p)$ are roots of unity of bounded order.
Here we have taken further powers to remove the Dirichlet
characters.

Return to ordinary triangular density. Outside a set of arbitrarily
small upper density the ratios lie in a fixed compact subinterval
of $(0,1)$ and their valuations at the finitely many exceptional
primes are bounded. On this restriction the preceding formulas
show
\[
 f(r_i)=c_i r_i^\gamma,\qquad
 \gamma=\alpha+i\beta-\sum_j s_j b_j ,
\]
with just finitely many possible $c_i$. Indeed the integer parts
removed in reducing $b_j\log r_i$ plus a bounded residue and the
exceptional corrections modulo 1 also take finitely many values.
Positive upper density thus requires an identity
$A c_1\sin^\gamma(x)+B c_2\cos^\gamma(x)+C=0$ for $0<x<\pi/2$,
by real analyticity and $x=2\arctan(n/m)$. Indeed a nonidentity
has only finitely many zeros on any compact subinterval. If
$\gamma\ne0$, differentiation gives
$A c_1\sin^{\gamma-2}(x)=B c_2\cos^{\gamma-2}(x)$, forcing
$\gamma=2$ and $A c_1=B c_2=-C$.
If $\gamma=0$, the second term $f(r_2)$ takes just finitely
many values on a set of weighted frequency one. Indeed the
same finite list calculation applies to $r_2\in[1/2,1]$ with
all exceptional valuations zero. Thus \eqref{eq:defscalar}
forces finitely many possibilities for $f(r_1)$ on a set of
positive weighted frequency. Lemma~\ref{lem:defatom} forces
finite image of $f$.
If $\gamma=2$ the analytic argument gives the stated alignment
on all solutions apart from a set of triangular density zero,
by letting the truncation error go to zero. Hence
$r_1^{-2}f(r_1)$ has an atom in weighted probability, and
Lemma~\ref{lem:defatom} gives the result.
\end{proof}

\subsection{Scalar equations in positive characteristic}
We assume the following statement for the characteristic $\ell$ in
use. Its proof occupies the last part of the paper.
\begin{quote}
$(\mathrm S_\ell)$ For any field $k$ of characteristic $\ell$,
if a homomorphism $\lambda:D\to k^\times$ satisfies
\[
 a_1\lambda(P_1)+a_2\lambda(P_2)+a_3\lambda(P_3)=0
\]
with fixed nonzero coefficients in $k$
on a set of positive upper triangular density, then $\lambda$
has the finite-value property of Section~\ref{sec:scalar}.
\end{quote}
\begin{lemma}\label{lem:torsionscalar}
Assume $(\mathrm S_\ell)$. Let $k$ be a field of characteristic
$\ell$ and $f:D\to k^\times$ a map of finite defect. If
\[
 A f(r_1)+B f(r_2)+C=0
\]
with $ABC\ne0$ on a set of positive weighted frequency, then
$f(D)$ is finite.
\end{lemma}
\begin{proof}
We can restrict to the countable field generated by the data.
Let $B_0$ be the finitely generated subgroup of $k^\times$
generated by the defects, and choose a free summand $B_1$ complementary
to its torsion subgroup. There is a finite list of valuations $v_j$
of $k$ whose combined map $v$ is injective on $B_1$. Indeed, each
nontrivial element of $B_1$ is transcendental over $\mathbb F_\ell$.
Include it in a transcendence basis, use the valuation at zero
in this variable and extend to $k$ by the valuation extension theorem~\cite{EP}.
Whenever the current kernel on $B_1$ is nonzero, this construction
decreases its rank, since the value group is torsion-free.

For each $j$ set $u=v_j\circ f$ in additive notation. The minimum
valuation of the three summands in the equation is attained at
least twice. If the first is among the minima at positive weighted
frequency, either $u(r_1)$ or $u(r_1)-u(r_2)$ has an atom there.
The latter differs from $u(r_1/r_2)$ by only finitely many errors.
Lemma~\ref{lem:defatom} for $r_1$ or $r_1/r_2$ forces finite image. In the other case $u(r_2)$ has an
atom at positive weighted frequency. Lemma~\ref{lem:defmoving}
then puts $u(r_1)$ in finite lists depending on the outer parameters
$r,L$ with weighted probability one.

In both cases the two laws of $u(r_i)$ on the ordinary triangles
are tight in the discrete value group. In fact in the second case
the proof of Lemma~\ref{lem:defmoving} puts the image on the subgroup
generated by all primes beyond a fixed cutoff in a finitely generated
group. Its free coordinates differ from real multiples of $\log q$
by bounded amounts there. The logarithms of the two ratios are
tight on ordinary triangles, and one can truncate their valuations
at the finitely many remaining primes at arbitrarily small cost.
Restoring the removed factors uses only finitely many defect values.
This proves the claimed tightness. Take all the valuations together.

In the algebraic closure of $k$ choose a homomorphism $s$ from the
combined value group reversing $v$ on $B_1$. Indeed the inverse
on $v(B_1)$ extends by divisibility of the target. Thus
$f(q)/s(v(f(q)))$ has defects in the finite torsion subgroup of
$B_0$. Reducing modulo that subgroup and lifting on the primes gives
\[
 f(q)=e(q)\lambda(q)s(v(f(q))),
\]
with $e$ of finite range and $\lambda$ a homomorphism. The original
set of solutions has positive upper triangular density by fixed-grid
comparison. By tightness and finite pigeonholing we may fix both
valuation vectors and both errors on a subset of positive upper
density. This gives a three-term scalar relation for $\lambda$.
By $(\mathrm S_\ell)$ applied in the algebraic closure, $\lambda$ has the
finite-value property.

It follows that $\lambda(r_1)$ belongs to a finite list depending
on $r$ with weighted probability one. Indeed, outside a set of
vanishing probability the part from primes above $Y$ belongs to
the fixed finite subgroup, by Lemma~\ref{lem:conc}. The part at
primes up to $Y$ comes just from $q_1$. Combining this with the
lists for $v(f(r_1))$ gives the same assertion for $f(r_1)$ with
lists depending on $r,L$. On solutions the same is therefore true
of $f(r_2)$. By Lemma~\ref{lem:defmoving}, $f(r_2)$ belongs to a
\emph{fixed} finite list with weighted probability one. On a set
of positive weighted frequency $f(r_1)$ now has a fixed value.
Lemma~\ref{lem:defatom} proves the result.
\end{proof}

\section{Rigidity of additive perturbations of the square law}
\label{sec:derivative}

Here $V$ is a rational vector space. All densities refer to the
ordinary triangle. The estimates are uniform in the sizes
and positions of the defects, with just a bound $l$ on their
number. Write $\partial u(a,b)=u(ab)-u(a)-u(b)$.

\begin{theorem}\label{thm:derivative}
Let $a,b,c\in V$ and $u:D\to V$ vary arbitrarily with $N$,
subject to $|\operatorname{ran}\partial u|\le l$ for fixed $l$.
The set of solutions of
\begin{equation}\label{eq:derivative}
 P_1^2\big(u(P_1)+a\big)+P_2^2\big(u(P_2)+b\big)
     =P_3^2\big(u(P_3)+c\big)
\end{equation}
for which
\begin{equation}\label{eq:derivativeconclusion}
 u(P_1)+a=u(P_2)+b=u(P_3)+c
\end{equation}
fails has density zero.
\end{theorem}

\begin{proposition}\label{prop:derivativeerror}
For $u:D\to\mathbb R$ subject to the same defect bound, put
$D_i=u(P_i)+a_i$, with $(a_1,a_2,a_3)=(a,b,c)$,
and $\Delta=\max_{i,j}|D_i-D_j|$. For every $\epsilon_N\to0$,
\begin{equation}\label{eq:ldapprox}
 \mathbb P_N\{\Delta>0,\
     |P_1^2D_1+P_2^2D_2-P_3^2D_3|\le\epsilon_N P_3^2\Delta\}=o(1).
\end{equation}
\end{proposition}
The proof of Theorem~\ref{thm:derivative} below includes the
proof of Proposition~\ref{prop:derivativeerror}.
We will deduce the simultaneous result for arbitrarily many
levels from this estimate.

\subsection{A rare-value estimate on linear forms}
Fix $d\ge3$ pairwise nonproportional integral linear forms $L_i$ in
two variables and a bounded polygon of positive area on which they
are positive and bounded by $C$. Take the uniform distribution on
the lattice points of its $N$th dilate. Boundaries are immaterial.

\begin{lemma}\label{lem:atomic}
Let $u_i:D\to A_i$ be homomorphisms to discrete abelian groups and
let $E$ be a coset of a subgroup of $\prod_i A_i$. Suppose that in
$E$ the $i$th entry is determined by the others for a designated
$i$. Put $w(x)=\mathbb P_{n\in[\lfloor CN\rfloor]}(u_i(n)=x)$.
Uniformly over the groups, maps and cosets,
\[
 \lim_{\epsilon\downarrow0}\limsup_N
 \mathbb P\{(u_j(L_j))_j\in E,\ w(u_i(L_i))\le\epsilon\}=0 .
\]
\end{lemma}
\begin{proof}
We use only finite Fourier inversion on the data at hand.
After translating the coset condition to the quotient by the
subgroup, take a finite quotient of the subgroup generated by
the finitely many tested labels and target. Preserve all tested
equalities and distinctions there, as is possible by residual
finiteness of finitely generated abelian groups. Include the
differences of any two possible $i$th labels. These stay
nonzero for distinct labels by the uniqueness assumption.
Expand equality to the target by the uniform average over
characters of this finite quotient, extending the resulting
slot characters to the groups $A_j$ by divisibility of the
circle. Denote this law by $d\xi$ and the coordinates by $\xi_j$.
Thus the tests $\xi_i(x)$ for distinct sampled labels $x$
are orthogonal. Each integrand is a scalar phase
times a product of multiplicative phases $\xi_j\circ u_j$ on the
linear forms, with the rare-value indicator on form $i$.

Here are details verifying uniformity. Use a prime $M$ between
$BN$ and $2BN$ for a sufficiently large fixed $B$ and work in $\mathbb Z/M\mathbb Z$, identifying
residues with $[M]$ for the forms and using centered representatives for the input variables. Insert the polygon as a weight on the
two variables. For any $\eta>0$ it can be approximated to $L^1$
error $\eta$ on this group square by a trigonometric polynomial
of degree and coefficient sum bounded in terms of $\eta$.
Indeed approximate away from a thin strip around the boundary
by bounded continuous functions on the unit torus with uniform
Lipschitz bounds and use Fej\'er approximation. The two normalizations
of the averages differ by a bounded factor.

Apply the Frantzikinakis--Host decomposition
\cite[Theorem 1.1]{FH} with $s=d-1$ to the other phases on
$[M]$, leaving the designated, restricted test unchanged.
Each structured test is bounded by one and has variation at most
$R/M$ under a step $Q$ within the interval, where $Q,R$ are
independent of the phase and $M$. Replacing all the other phases by these
structured parts costs $O(\eta)$ for sufficiently small uniformity
error depending only on $\eta$. Indeed in each difference of
products the other tests are bounded by one. For a single
Fourier mode of the weight, its phase can be absorbed into two
of the other tests by nonproportionality modulo $M$. The weighted
term is then bounded by the $U^{d-1}$ norm of the difference test,
by the generalized von Neumann inequality (cf.~\cite{GT}) for $d$ pairwise
independent linear forms. This inequality follows by applying
Cauchy--Schwarz successively along the kernels of the other
forms. Each direction gives a uniform increment in the remaining
form. The choice of approximants may be made separately for each
$\xi$ since the bound below involves only the unreplaced test.

Returning to the polygon weight, approximate each structured
test uniformly to within $\eta$ by a function constant on a bounded
number of intervals intersected with residue classes modulo $Q$.
These cells are the same for all $\xi$, by the variation bound.
On each of the boundedly many resulting subsets $E$ of the
polygon, bound the structured factors by one after taking the
absolute value of the remaining average over $E$. Upon integrating
over $\xi$ its contribution, up to an absolute factor, is at most
\[
 \int\left|
 \frac1{N^2}\sum_{(m,n)\in E}
 {\bf1}_{w(u_i(L_i))\le\epsilon}\xi_i(u_i(L_i))\right|\,d\xi
 \ll \sqrt\epsilon.
\]
Indeed by orthogonality the second moment counts two copies with
the same rare value, which has at most $C\epsilon N$ preimages
in $[\lfloor CN\rfloor]$, each with $O(N)$ preimages under $L_i$ in the
polygon. The total bound is $O(\eta)+O_\eta(\sqrt\epsilon)$.
This proves the lemma.
\end{proof}

\subsection{A uniform estimate for maps of finite defect}

Suppose $u:D\to\mathbb R$ and $\partial u$ takes at most $l$
values. We claim we can write
\begin{equation}\label{eq:defuniform}
 u=h+\mathbf d\cdot w,\qquad
 h:D\to\mathbb R\text{ additive},\quad
 w:D\to\mathbb R^t,\quad \partial w\in\mathbb Z^t,\quad
 t\le l,\quad\|w\|_\infty\ll_l1 ,
\end{equation}
with no restriction on $\mathbf d\in\mathbb R^t$.
Here and below the additive law on the domain means the
homomorphism identity $h(ab)=h(a)+h(b)$.

To see this let $e_j$ be formal generators for the actual
values of $\partial u$, and write $v(a,b)$ for the generator
corresponding to $\partial u(a,b)$. Quotient the free abelian
group by the relations
\[
 v(a,b)+v(ab,c)=v(a,bc)+v(b,c)
\]
and by torsion. The resulting group is free of rank $t\le l$.
The relations hold for the actual real values, so $\partial u$
is obtained by applying some $\mathbf d\cdot{}$ to this quotient.
Choose coordinates in which all $v$ have norm $O_l(1)$, possible
since there are only finitely many different presentations.
Since actual defect values are symmetric, so is $v$. Its
cocycle identity gives
\[
 v(ab,ab)-v(a,a)-v(b,b)=v(a^2,b^2)-2v(a,b)
\]
by expanding the product of $a,b,a,b$ in two orders.
Consequently the bounded vector
\[
 w(a)=-\sum_{j=0}^{\infty} 2^{-j-1} v(a^{2^j},a^{2^j})
\]
satisfies $\partial w=v$ by telescoping. Thus
$h=u-\mathbf d\cdot w$ proves \eqref{eq:defuniform}.

Fix integers $c_1,\ldots,c_d$ with $c_i\ne0$ at a designated
slot $i$. Suppose $u$ may vary with $N$, with $l$ fixed.
There are sets $V_i(R)\subset\mathbb R$, nested as $R>0$
increases and each a union of $O_l(1)$ intervals of length
$O(R)$, such that
\begin{equation}\label{eq:ldrare}
 \lim_{\eta\downarrow0}\limsup_N
 \mathbb P_z\left\{
  \left|\sum_j c_j u(L_j(z))-s\right|\le R,\quad
  \mathbb P_{n\le\lfloor CN\rfloor}
  \{u(n)-u(L_i(z))\in V_i(R)\}<\eta\right\}=0
\end{equation}
uniformly in $s,R,u$. Constants may also depend on the fixed
forms and integers.

Indeed the map $\psi=(h,w\bmod1)$ is a homomorphism to
$\mathbb R\times\mathbb T^t$. Choose $B\ge1$ with
$\sum_j|c_j|\|w\|_\infty\le B$, bounded in terms of the
fixed data. In this group let $W$ be the image of
$[-R,R]\times[-B,B]^t$ under
\[
                 (y,z)\longmapsto(y-\mathbf d\cdot z,z\bmod1).
\]
Then $W$ is compact of positive Haar measure and
$|2W|\le2^{t+1}|W|$ by covering the doubled box by translates.
Here $mW$ means an $m$-fold sum. The first condition in
\eqref{eq:ldrare} puts $\sum_j c_j\psi(L_j(z))-(s,0)$ in $W$,
whose indicator is majorized by
$|W|^{-1}1_{2W}*1_{2W}$. This is the Fourier transform of
a positive measure of mass at most $2^{t+1}$ by symmetry
and Plancherel, and it vanishes off $4W$.

Apply the proof of Lemma~\ref{lem:atomic} with this measure in
place of the character average. In the final second moment
two inputs $n,n'$ at slot $i$ can contribute only if
$c_i(\psi(n')-\psi(n))\in4W$. By \eqref{eq:defuniform} this
implies
\[
 u(n')-u(n)\in V_i(R)=\bigcup_{\substack{m\in\mathbb Z^t\\
                                        |m|_\infty\le 6B}}
           \frac{\mathbf d\cdot m+[-4R,4R]}{c_i}.
\]
For a value satisfying the second condition in
\eqref{eq:ldrare} this leaves fewer than $\eta CN$ choices for
the second input. The resulting bound
$O(\epsilon)+O_\epsilon(\sqrt\eta)$ proves the assertion.

\subsection{Multiplicative phases and the continuous coordinates}

\begin{lemma}\label{lem:ldreplace}
Write $z$ for the lattice point and $x=z/N$. Let $f_i$ be
completely multiplicative phases, allowed to vary with $N$.
We permit a fixed congruence restriction on $z$, meaning any
nonempty union of residue classes, and a fixed bounded Riemann
integrable weight in $x$.
\begin{enumerate}
\item If one $f_i$ has sums $o(N)$ on every fixed residue class
intersected with any interval in $[\lfloor CN\rfloor]$, the
weighted average of $\prod_i f_i(L_i(z))$ is $o(1)$. This
includes a fixed aperiodic phase.
\item Suppose for each phase and each fixed modulus, on each
residue class the sums on all subintervals agree with the sums
of its own residue average up to $o(N)$. Here the residue average
is taken on that class in $[\lfloor CN\rfloor]$. Then the
product average is $o(1)$ for weights of integral zero.
If moreover for each phase the residue averages at every
fixed modulus agree with its full interval mean up to $o(1)$,
the unweighted average is the product of the means up to $o(1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Designate a slot satisfying the residue-average condition.
We can replace its phase in the product by its residue averages
at some fixed modulus to arbitrarily small error.
Indeed approximate the weight by polygonal steps. Replace
the other phases by interval and residue tests as in
Lemma~\ref{lem:atomic}. For fixed residue restrictions use
additive characters and approximate the residue phases on the
input box in normalized $L^1$ by boundedly many Fourier modes
on the ambient prime group, by rounding the frequencies and
approximating the bounded remaining frequencies on that box.
Earlier periodic replacements can simply be left among the
tests, by expanding them into congruence restrictions.
Take a common modulus for the cells and restrictions. Fix one
input variable so that the other has nonzero coefficient on
the designated form. On each cell and residue class this form
runs through boundedly many arithmetic progressions of step the
modulus times the absolute coefficient. Use residue averages at
this enlarged modulus and undo the other approximations. This
is allowed since all their bounds were uniform in the bounded
designated test.

If the residue averages are $o(1)$ this proves the first
assertion. For the second replace all slots in turn with each
modulus chosen after the earlier ones. Only periodic tests
remain, so the result follows by Riemann sums.
\end{proof}

\begin{lemma}[Logarithmic drift]\label{lem:torusdrift}
For a compact metrizable abelian group $G$ let $v_N:D\to G$
be arbitrary homomorphisms. On a subsequence there is one
continuous homomorphism $\alpha:\mathbb R\to G$ such that
\begin{equation}\label{eq:jointperiod}
 \big(v_N(L_i(z))-\alpha(\log L_i(x))\big)_{i\le d}
\end{equation}
is asymptotically independent of $x$, also under any fixed
congruence restriction on $z$. Precisely, any continuous
test of this tuple has average $o(1)$ against any fixed bounded
Riemann integrable weight in $x$ of area mean zero.
\end{lemma}
\begin{proof}
Take pointwise limits of $v_N$ on a subsequence and apply
Lemma~\ref{lem:scalartwist} simultaneously to
$f_N=\xi\circ v_N$ for all $\xi\in\widehat G$ and all
Dirichlet twists, by countability and diagonal extraction.
For the $\xi$ giving some nonzero limit $B$, the exponents
are independent of the twist and respect every integral
relation among these $\xi$. Indeed multiply the prime
approximations and use uniqueness.
Extend the exponents additively to $\widehat G$ by divisibility
of $\mathbb R$. By duality $\xi(\alpha(s))=e^{it(\xi)s}$
defines a continuous homomorphism $\alpha$.

By partial summation, $\xi(v_N(n))n^{-it(\xi)}$ satisfies
the residue-average condition of Lemma~\ref{lem:ldreplace}.
Indeed for every Dirichlet twist the limiting complex measure
of $n/N$ on bounded intervals before removing the power has
density a constant times $x^{it(\xi)}$, possibly zero.
Removing the power leaves a constant density up to an overall
phase depending on $N$. These estimates are uniform over
subintervals by boundedness. Divide out common divisors and
expand in Dirichlet characters to treat any residue class.
Apply Lemma~\ref{lem:ldreplace}(2) to each character of the
tuple in \eqref{eq:jointperiod}, absorbing constant factors
from $N^{it(\xi)}$. Continuous approximation gives the result.
\end{proof}

\subsection{A polynomial with random coefficients}

At a lattice sample $z$ freeze the values $u(L_i(z))$. The
resulting polynomial in a separate argument will be evaluated at
$x=z/N$. We allow all coefficient sizes.

\begin{lemma}\label{lem:logcoefficient}
Let $H_i$ be nonzero fixed homogeneous integral polynomials in
two variables, all of degree $d_0$, and $B_N$ any real homogeneous
polynomial of that degree. Let $u:D\to\mathbb R$ vary with $N$
with $\#\operatorname{ran}\partial u\le l$ for a fixed $l$.
Write
\[
 Q=\sum_i H_i\,u(L_i(z))-B_N,\qquad \rho=\|Q\|,
\]
using the Euclidean norm of the coefficient vector. Sample $z$
as in Lemma~\ref{lem:atomic}. For every $\epsilon_N\to0$,
\begin{equation}\label{eq:ldclaim}
             \mathbb P\{|Q(x)|\le\epsilon_N\rho,\ \rho>0\}=o(1).
\end{equation}
\end{lemma}
\begin{proof}
\smallskip\noindent\emph{One scale.}
For fixed $K>1$ and arbitrary $R=R_N>0$, we first prove
\begin{equation}\label{eq:ldannulus}
           \mathbb P\{|Q(x)|\le\epsilon_N\rho,\ R\le\rho\le KR\}=o(1).
\end{equation}
Scale $Q,u,B_N$ by $1/R$, so we can assume $R=1$.
Use \eqref{eq:defuniform}, keeping $t$ fixed by passing to
a subsequence. Write $\mathbf d=m+b_N$ with $m$ integral
and $b_N\in[0,1)^t$. Then
\[
 v=(h+m\cdot w,w),\qquad u=(1,b_N)\cdot v
\]
has integral vector defect. The unbounded integer coefficients
are thus included in the homomorphism $v\bmod1$ before any
approximation.

Use Lemma~\ref{lem:torusdrift} for this homomorphism, with
$\alpha(s)=s\gamma\bmod1$. Write
\[
 \mathcal L(x)=\sum_i H_i\log L_i(x),\qquad
 F(x)=\sum_i H_i(x)\log L_i(x),
\]
the first expression being a coefficient vector. Form the
tuple of real coefficient vectors
\[
 V_N=\sum_i v(L_i(z))H_i-(B_N,0,\ldots,0)-\gamma\mathcal L(x).
\]
Since the $H_i$ are integral, $V_N\bmod1$ is a continuous
homomorphic image of \eqref{eq:jointperiod} up to translation.
After further extraction, its joint law with $x$ tends to the
product of a torus law and normalized area. We can also assume
$b_N\to b$.

Restrict to a closed interior polygon, losing arbitrarily
little area. On the event in \eqref{eq:ldannulus} the whole
tuple $V_N$ is bounded there. Indeed the last $t$ entries
are bounded by construction and
\[
       Q=(1,b_N)\cdot(V_N+\gamma\mathcal L(x)).
\]
If the restricted event has probability bounded below, take a
nonzero weak limit of the joint subprobabilities of $(V_N,x)$
on this event. It is supported on pairs $(V,x)$ such that,
writing $A=(1,b)\cdot V$, $\beta=(1,b)\cdot\gamma$, we have
\[
   1\le\|A+\beta\mathcal L(x)\|\le K,\qquad A(x)+\beta F(x)=0 .
\]
For each fixed $V$ this is a set of area zero. Indeed the
degree-$d_0$ monomials and $F$ are linearly independent real
analytic functions on every open subpolygon. To see this,
restrict to a generic line transverse to every $L_i=0$ and
differentiate $d_0+1$ times. Each logarithmic term yields a
rational function with a genuine pole at its own root, by
expanding the nonzero restricted polynomial there, and the
roots are distinct. Now use the analytic zero-set bound.

After reducing $V$ modulo one we still have a null section
in $x$ at each torus value, since there are only countably
many lifts. But this projected subprobability is dominated
by the product limit above, a contradiction. This proves
\eqref{eq:ldannulus}.

\smallskip\noindent\emph{All scales.}
If \eqref{eq:ldclaim} fails, restrict its event to a set $E$
of probability bounded below where $|H_i(x)|\ge c_0>0$ for
every $i$. For each $i$ choose a nonzero coefficient of $H_i$.
Apply \eqref{eq:ldrare} at that coefficient of $Q$ with $R=r$.
Call a value $y$ in slot $i$ heavy at scale $r$ if
\[
  \mathbb P_{n\le\lfloor CN\rfloor}\{u(n)-y\in V_i(r)\}\ge\eta .
\]
On $E\cap\{\rho\le r\}$ every $u(L_i(z))$ is heavy at $r$
outside probability tending to zero as $N\to\infty$ then
$\eta\downarrow0$, uniformly in $r$.

Divide the range of $\rho$ into $m$ successive intervals
$(r_{j-1},r_j]$ of conditional mass at most $1/m+o(1)$ given $E$.
This is possible by \eqref{eq:ldannulus}, which bounds the
largest atom by $o(1)$. Start with $r_0>0$ below the smallest
positive value. Let $p_j$ be the sum over slots of their
marginal probabilities on the ordinary interval of changing
from light to heavy across interval $j$. Then $\sum p_j\le d$
by nesting. Discard intervals with $p_j>m^{-1/2}$ at cost
$O(m^{-1/2})+o_m(1)$. On the rest two slots change together
at cost $O(\sum p_j^2)=O(m^{-1/2})$, since any pair of forms
has joint law dominated by a fixed multiple of the product of
uniform interval laws.

Choose $m$ large, then $\eta$ small. At the upper endpoint
of the interval containing $\rho$ all slots are heavy outside
a small exception. Thus on a positive proportion we may fix an
interval and all but one slot which are heavy already at its
lower endpoint $r$. In each of these slots the translates
$y+V_i(r)$ for heavy $y$ have a maximal disjoint subfamily of
size at most $1/\eta$. Every heavy value lies in a translate
of $V_i(r)-V_i(r)$ by one of the chosen centres. This is a
bounded number of intervals of length $O(r)$, so by further
pigeonholing each such $u(L_i(z))$ is fixed up to $O(r)$.

Let $j$ be the remaining slot. Project $Q$ orthogonally off the
line of $H_j$ to obtain $Q^\perp$. This is within $O(r)$ of a
fixed vector $W_N$. Also $\|Q^\perp\|\gg\rho$ on $E$, since
for $Q=Q^\perp+tH_j$ evaluation gives
$|t|c_0\le\epsilon_N\rho+O(\|Q^\perp\|)$. Thus $\rho$ is
comparable to $r+\|W_N\|$ throughout this subset, contradicting
\eqref{eq:ldannulus}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:derivative} and Proposition~\ref{prop:derivativeerror}]
For the exact conclusion embed the countable rational span of
the data into $\mathbb R$ as a rational vector space. This
preserves the equations and the bound on the number of defects,
so the proposition implies the theorem.
Suppose the event in \eqref{eq:ldapprox} gives sets $E_N$ of
size $\gg N^2$ on a subsequence. Regard their elements as
Gaussian integers $m+in$.

\smallskip
\noindent\emph{Two rotations.}
There are fixed Gaussian integers $\alpha,\beta$ of distinct
odd prime norms such that for a subsequence there are $\gg N^2$
Gaussian integers $z$ with $\alpha z,\beta z\in E_N$.
In fact use a finite set of rational primes $p\equiv1\bmod4$
with arbitrarily large reciprocal sum $S$ and choose a Gaussian
prime $\pi_p$ of norm $p$ for each. By counting residues on the
triangle and the Chinese remainder theorem, the number of these
$\pi_p$ dividing a random Gaussian integer there has mean $S+o(1)$
and variance at most $S+o(1)$. On a subsequence with
$|E_N|\gg N^2$ this implies
\[
 \sum_p\#\{z:\pi_p z\in E_N\}>20N^2
\]
for $S$ sufficiently large and then $N$ sufficiently large.
All preimages lie in $[-N,N]^2$. Thus some two preimages overlap
on $\gg N^2$ points, and the pair can be fixed on a subsequence.
This is the elementary positive-set case of the Gaussian
K\'atai argument used in \cite{Katai,FH,FKM2}.

Consider the left side minus the right side of
\eqref{eq:derivative} at $\alpha z$ and $\beta z$, dividing
each discrepancy by the square of the corresponding prime norm.
Restrict to $\gg N^2$ points where the errors in evaluating
$u$ on the two norm products and on the four products in
the legs are fixed at each $N$. The number of joint choices
is bounded solely in terms of $l$. Absorb the errors in the
constants. The hypotenuse becomes $|z|^2$ in each, with
$u(|\alpha|^2)$ or $u(|\beta|^2)$ also absorbed into the
constants. Subtract to eliminate $u(|z|^2)$. Freezing the function
values at each sample gives a homogeneous polynomial
\begin{equation}\label{eq:eightlines}
        Q=\sum_{j=1}^8 c_j L_{j'}^2 L_j^2 u(L_j(z))-P ,
\end{equation}
where $P$ is a fixed homogeneous polynomial of degree four at
each $N$, $c_j$ are fixed nonzero rationals, and $j'$ denotes
the other factor of that leg. Indeed each leg has the form
$d L L'$ with $d=1$ or $2$, and $u(dLL')=u(d)+u(L)+u(L')$
up to the fixed errors. The eight integral linear forms are the
two coordinates and their sum and difference at each rotation,
with positive signs on the intersection polygon. They are
pairwise nonproportional. A coincidence between rotations would
make $\arg(\alpha/\beta)$ a multiple of $\pi/4$, hence its norm
a rational square or twice a rational square, impossible for
the ratio of distinct odd primes.

Write $A_\gamma,B_\gamma,C_\gamma$ for the three values $D_i$
at $\gamma z$ with $u(|\gamma|^2)$ and the fixed defect on the
norm product subtracted from all three, for $\gamma=\alpha,\beta$.
Then $C_\gamma=u(|z|^2)+c$ is common. Write $\Delta_\gamma$
for their diameter. On the unit circle $Q$ is the difference
of the two expressions
\[
             B_\gamma+(A_\gamma-B_\gamma)
                  \sin^2(2\theta+2\arg\gamma).
\]
The constant function and these two squared sines are linearly
independent since $\arg(\alpha/\beta)$ is not a multiple of
$\pi/4$. Thus $|A_\gamma-B_\gamma|\ll\|Q\|$ for both rotations.
At $\theta=\arg z$ each expression differs from the common
$C_\gamma$ by at most $\epsilon_N\Delta_\gamma$.
It follows that
\[
 \Delta_\gamma\le |A_\gamma-B_\gamma|+\epsilon_N\Delta_\gamma,
 \qquad
 |Q(z/N)|\ll\epsilon_N(\Delta_\alpha+\Delta_\beta).
\]
Hence $\|Q\|>0$ and $|Q(z/N)|\ll\epsilon_N\|Q\|$. Clear
denominators of the fixed coefficients in \eqref{eq:eightlines}
and use \eqref{eq:ldclaim} on the polygon specified by the two
rotations lying in the triangle. This contradicts the number
of points and proves the theorem.
\end{proof}

\section{Square relations through arbitrarily many levels}
\label{sec:levels}

\begin{theorem}[The first differing coordinate]\label{thm:levels}
For each $N$ take a finite ordered list of maps $u_j:D\to V_j$
into rational vector spaces and constants $a_{i,j}\in V_j$
for $i=1,2,3$. Assume the vector
$(\partial u_j(a,b))_j$ takes at most $l$ values as $a,b$
range over $D$, with $l$ fixed. Write
\[
 D_{i,j}=u_j(P_i)+a_{i,j}.
\]
On the event that the three lists are not identical let $J$ be
the first $j$ where the three entries are not all equal. Then
\begin{equation}\label{eq:firstcoord}
 \mathbb P_N\{J\text{ exists and }
 P_1^2 D_{1,J}+P_2^2 D_{2,J}=P_3^2 D_{3,J}\}=o(1).
\end{equation}
There is no dependence on the length of the list or on its entries.
\end{theorem}

\begin{proof}
Embed each countable rational span of the relevant values in
$\mathbb R$. At each $N$ combine the maps and constants into
a single real map and three constants by taking their sums with
weights $t^j$, $t>0$. The new map still has at most $l$ defects.
At any pair in the event of
\eqref{eq:firstcoord}, the diameter of the three combined
entries has a nonzero leading term of order $t^J$ as $t\to0$.
In the equation of \eqref{eq:ldapprox} every coefficient before
$J$ cancels by equality of the three entries and
$P_1^2+P_2^2=P_3^2$, and the coefficient at $J$ cancels by the
hypothesis on the event. Thus one may take $t=t_N$ so small
that all these pairs belong to the event of \eqref{eq:ldapprox}
with $\epsilon_N=1/N$, since the triangle at this $N$ is finite.
This proves the result.
\end{proof}

\begin{corollary}[Lifting from a residue field]\label{cor:local}
Let $R$ be any commutative local ring with residue field of
characteristic zero. Let $\lambda:D\to R^\times$ have at most
$l$ distinct multiplicative defects $\lambda(ab)/(\lambda(a)\lambda(b))$,
and let $b_1,b_2,b_3$ be units. Put
\[
 x_i=b_i\lambda(P_i)P_i^{-2}.
\]
The event that
\[
 P_1^2x_1+P_2^2x_2=P_3^2x_3,\quad
 x_1\equiv x_2\equiv x_3\pmod{\mathfrak m},\quad
 (x_1,x_2,x_3)\text{ not all equal}
\]
has density zero, uniformly in the data for fixed $l$.
Here $\mathfrak m$ is
the maximal ideal. In particular no finite generation assumption
on the ring or bound on nilpotence is needed.
\end{corollary}
\begin{proof}
For fixed $N$ let $G_1\le1+\mathfrak m$ be generated by the
ratios $x_i/x_3$ at all samples with equal residues. Starting
with this finitely generated group, form the ideals
$I_j=(g-1:g\in G_j)$ and homomorphisms
\[
 G_j\longrightarrow I_j/\mathfrak m I_j,\qquad g\longmapsto g-1,
\]
and let $G_{j+1}$ be the kernel. Each ideal is generated by the
differences at any finite list of group generators, so by
Nakayama's lemma~\cite[Tag 07RC]{Stacks}, each map is nonzero until $G_j=1$. The target is a
rational vector space. Thus the rank drops strictly and the
procedure terminates. Extend each map to a homomorphism $L_j$
on $R^\times$ by divisibility.

Apply Theorem~\ref{thm:levels} with $u_j(q)=L_j(\lambda(q)q^{-2})$
and $a_{i,j}=L_j(b_i)$. The whole tuple of defects is the
image of a single multiplicative defect under $(L_j)_j$.
Unequal entries of equal residue have
a first differing coordinate $J$ by construction. Then both
ratios $x_i/x_3$ lie in $G_J$. Divide the asserted relation
by $x_3$ and subtract $P_1^2+P_2^2=P_3^2$. Reduction in
$I_J/\mathfrak m I_J$ gives precisely the relation in
\eqref{eq:firstcoord}, proving the claim.
\end{proof}

\section{Principal units in both characteristics}
\label{sec:primary}
Let $R$ be a commutative local algebra over $\mathbb Q$ or
$\mathbb F_\ell$, with maximal ideal $\mathfrak m$, and $M$ an
$R$-module. Suppose $\lambda:D\to 1+\mathfrak m$ is a homomorphism.
We first treat the case of genuine homomorphisms.

\begin{theorem}\label{thm:primary}
If
\begin{equation}\label{eq:moduleidentity}
 \lambda(P_1)v_1+\lambda(P_2)v_2+\lambda(P_3)v_3=0
\end{equation}
holds with positive upper triangular density, then for each $i$
the map to the quotient of $D$ by the stabilizer of $v_i$ has
the finite-value property.
\end{theorem}

\subsection{Primes tending to infinity}
Fix $d\ge3$ pairwise nonproportional integral linear forms $L_i$ in two
variables, $1\le i\le d$, and a bounded polygon of positive area
on which they are positive and bounded by $C$. Take the uniform
distribution on the lattice points of its $N$th dilate, optionally
restricted to any fixed nonempty union of residue classes modulo
a fixed integer. We may ignore points on the boundary.

\begin{lemma}\label{lem:moving}
Let $U_i:D\to A_i$ be homomorphisms to discrete abelian groups
varying with $N$. Suppose for every fixed prime $p$ all the
$U_i(p)$ are eventually trivial.
The joint law $\mu_N$ of $(U_i(L_i))_i$ and the product law
$\nu_N$ of $U_i(n_i)$ for independent uniform
$n_i\in[\lfloor CN\rfloor]$ satisfy
\begin{equation}\label{eq:fourierclose}
 \sup_{\chi}\left|\int\chi\,d\mu_N-\int\chi\,d\nu_N\right|=o(1)
\end{equation}
over all characters of $\prod_i A_i$.
\end{lemma}
\begin{proof}
Take any sequence of character tests, so $f_{i,N}=\chi_i\circ U_i$
tends pointwise to one on the positive integers.
Apply Lemma~\ref{lem:scalartwist} on any subsequence, passing
to a further subsequence for all fixed Dirichlet twists.
A nonzero $B$ requires exponent zero and principal twist.
This gives a constant limit density on the interval. On the
units modulo any fixed integer the nonprincipal character sums
are $o(N)$ on all subintervals. The principal character sums
follow by inclusion-exclusion from the untwisted ones since
$f_{i,N}(d)\to1$ at each divisor of the modulus. Dividing out
common divisors gives the same mean on every residue class
up to $o(1)$. Lemma~\ref{lem:ldreplace}(2) now proves the claim.
\end{proof}

\subsection{Comparing a relation one level at a time}
For each $N$ let the abelian groups $A_i$ have finite decreasing
filtrations $A_i=A_i^0\supseteq\cdots\supseteq A_i^h=0$, with
$h$ allowed to depend on $N$. The level-$k$ prefix of $x_i$
means its image in $A_i/A_i^k$. Suppose an event $E$ on
$\prod_i A_i$ is tested by successive constraints $E_0,\ldots,E_h$
on the respective prefixes with the following properties.
\begin{enumerate}
\item $E_0$ is trivial, $E_h=E$, and success at any level implies
success at the preceding levels.
\item At each level, given the prefixes in all but one slot, at
most one prefix in the remaining slot can give success.
\item For fixed successful prefixes at level $k-1$, the constraint
at level $k$ is an affine additive equation on the new coordinates
$A_i^{k-1}/A_i^k$, after choosing any lifts of the fixed prefixes.
An empty set of solutions is allowed.
\end{enumerate}
We may take $E_0$ to be the whole space or the empty set.

\begin{lemma}\label{lem:treecompare}
Suppose \eqref{eq:fourierclose} holds and $\nu_N$ is a product
measure, with $d$ fixed. Then
\[
 \mu_N(E)=\nu_N(E)+o(1).
\]
Moreover for each fixed $\eta>0$ the $\mu_N$-probability of
$E$ with at least one value having marginal $\nu_N$-mass less
than $\eta$ is at most $d\eta+o(1)$.
\end{lemma}
\begin{proof}
All our discrete measures have countable support and we can
restrict throughout to countable groups generated by the relevant
data. By character integration, \eqref{eq:fourierclose} compares
the probabilities of every coset of every subgroup, with uniform
$o(1)$ error. This includes any simultaneous list of additive
equations. The same holds for bounded linear combinations of a
bounded number of such indicators.

Mark a prefix in slot $i$ heavy if it has $\nu_N$-marginal
mass at least $\eta$, taking $0<\eta<1$. There are at most
$1/\eta$ heavy prefixes at any one level in that slot.
Write $K_i$ for the first level at which the prefix is light,
or $\infty$ if none. The event of being heavy at a given level
is a union of boundedly many cosets. So is the successful event
with only heavy final values, by taking individual tuples.
On the product space, success with some light final value costs
at most $d\eta$, by property 2 at the last level.

It remains to give the same bound on the original space.
Partition the ordered levels $1,\ldots,h$ into consecutively
ordered intervals, isolating as singletons all levels where
$\sum_i\nu_N(K_i=k)>\epsilon$. Group the others greedily into
intervals $I$ of mass $\sum_i\nu_N(K_i\in I)\le2\epsilon$.
There are $O_d(1/\epsilon)$ intervals. In an interval of small
mass the event that two or more $K_i$ lie there has product
probability at most the square of the mass. Its indicator is
a bounded combination of coset indicators, using heavy prefixes
just before and at the end of the interval. Therefore the total
cost of such events under $\mu_N$ is $O_d(\epsilon)+o(1)$ for
fixed $\eta,\epsilon$.

For a successful tuple with at least one light final value,
consider the first interval containing any $K_i$. Impose success
only to the end of this interval. If it is a singleton, prescribe
the heavy prefixes before it in all slots. There are boundedly
many choices, and by property 3 the next condition inside this
product of prefix cosets is a coset constraint or empty. Requiring
a specified slot to become light at this step just excludes boundedly
many heavy child prefixes. Thus the probability is compared with
$o(1)$ error. For a nonsingleton interval, outside the discarded
events there is a unique slot becoming light. Prescribe the heavy
prefixes of the others at the end of the interval. By property 2
the remaining prefix is determined if success is possible.
Here too all these probabilities are compared with $o(1)$ error.

The sum of the resulting product probabilities is at most $d\eta$,
even if at a singleton we count each newly light slot separately.
Indeed fix a candidate slot $i$ and the full values at all other
slots. At the end of any interval there is at most one permitted
prefix for $i$, and any two such prefixes are consistent by
properties 1 and 2. They can thus exhibit a first light prefix
in at most one of the intervals. At the end of that interval its
mass is below $\eta$. Integrate in the other slots and sum in
$i$. This gives the claimed bound after letting $\epsilon$ tend
to zero. Finally let $\eta$ tend to zero to obtain the first
conclusion.
\end{proof}

We will use the following consequence with a cutoff independent
of the initial atom size. Write $G_p=\mathbb Z_p^\times$.

\begin{lemma}\label{lem:finiteprofile}
Let $U_N:D\to H_N$ be homomorphisms to finitely generated abelian
groups and suppose there are subgroups $F_N$ of bounded order with
\[
 \sup_{B\ge2}\limsup_N\sum_{p\le B:\ U_N(p)\notin F_N}1/p<\infty.
\]
Assume $F_N$ is an $\ell$-group for a fixed prime $\ell$, or
trivial. Pass to a subsequence. For each fixed large $P\ge\ell$
there are local multipliers
\begin{equation}\label{eq:localprofile}
 s(n)=\prod_{p\le P} h_p^{v_p(n)}
        \widetilde\theta_p(n/p^{v_p(n)})\qquad (h_p\in H_N)
\end{equation}
with the following properties. Each $\widetilde\theta_p$ is a
lift to $H_N$ of a homomorphism $\theta_p$ from $G_p$ to a
quotient of $F_N$, through a fixed finite quotient of $G_p$.
We may choose any such lifts on these finite quotients.
Write $R(n)=U_N(n)/s(n)$. In the setting of Lemma~\ref{lem:moving}
the Fourier distance \eqref{eq:fourierclose} between the joint law
of $R(L_i)$ on the unrestricted polygon and the product law
of $R(n_i)$ is at most
$\epsilon(P)+o_N(1)$, where $\epsilon(P)\to0$ depends only on the
forms. Any fixed congruences at primes $\le P$ may be imposed on
the polygon variables, leaving the product law unchanged.
\end{lemma}

\begin{proof}
Identify the $F_N$ with $F$ along a subsequence. At each fixed
prime assume either $U_N(p)$ is eventually outside this subgroup
or its value stabilizes in $F$. The outside primes have finite
reciprocal sum by hypothesis. On them put $f(p)=1$ and on
the rest take the stabilized value. Call $\xi\in\widehat F$
structured if $\xi(f(p))$ equals a fixed Dirichlet character
off primes of finite reciprocal sum. They form a
subgroup, and the associated Dirichlet characters are unique on
common units by the observation after Lemma~\ref{lem:scalartwist}, so give
a homomorphism at a common modulus $q$. Write $F^0$ for the
annihilator of the structured subgroup. Duality gives a map
$(\mathbb Z/q\mathbb Z)^\times\to F/F^0$ realizing these characters.
Use its local components for $\theta_p$, trivial for $p\nmid q$.
Apply each to the unit part at $p$ to get a homomorphism on $D$.
The discrepancy $b$ between $U_N$ in $H_N/F^0$ and the product
of these homomorphisms is eventually trivial at each fixed
prime outside a set of finite reciprocal sum. Take $h_p$
lifting $b(p)$.

A character of $H_N$ nontrivial on $F^0$ gives a phase on $U_N$
with sums $o(N)$ on every interval in $[CN]$ intersected with
any fixed residue class. Otherwise take a subsequence with fixed restriction
$\xi$ to $F$ and pointwise limiting phase at all primes.
Away from primes of finite reciprocal sum this limit agrees
with $\xi(f(p))$. Dividing out common divisors and expanding
in Dirichlet characters therefore gives a nonzero twisted limit
in Lemma~\ref{lem:scalartwist}, making $\xi$ structured,
a contradiction. Thus any tuple involving such a
character gives $o(1)$ in both laws, by
Lemma~\ref{lem:ldreplace}(1) for the polygon. Indeed, truncating the valuations in $s$ to a sufficiently large
fixed bound leaves just fixed residue conditions, with arbitrarily
small loss.

For all other characters $R$ is tested through $H_N/F^0$, where
\[
 R(n)=\prod_{p>P} b(p)^{v_p(n)}\theta_p(n/p^{v_p(n)}).
\]
Split the support of $b$ up to $CN$ into the part lying
in a fixed set of finite reciprocal sum and a remainder whose
minimum tends to infinity. Use the fixed exceptional set above.
The fixed profile,
including $p\mid q$, can be truncated to finitely many primes
and bounded valuations at arbitrarily small cost by counting
multiples and using summability. For each fixed truncation use
Lemma~\ref{lem:moving} on the remaining moving factors under the
resulting residue conditions. The same one-variable comparison
holds on each independent interval, by the residue-average
argument in that lemma. Hence the moving factors contribute the
same product of means up to $o(1)$ in both laws. By the Chinese
remainder theorem and then removal of the truncation, it remains
to compare the local Fourier expectations at fixed $p>P$, sampled
on a Haar pair in $\mathbb Z_p^2$ versus independent Haar inputs
in $\mathbb Z_p$.

If any tested unit character at any such $p$ is nontrivial, both
expectations there are $o_{p\to\infty}(1)$ uniformly in the data.
Indeed $\theta_p$ factors through $\mathbb F_p^\times$ since
$p\ne\ell$. Exclude all zeros modulo $p$ at cost $O(1/p)$.
For the polygon law the remaining character sum over $[p]^2$
is $o(p^2)$ by Lemma~\ref{lem:ldreplace}(1). Extend the characters
multiplicatively by value one at $p$ and split into polygons of
constant signs of the forms. A nonprincipal character has sums
$O(\sqrt p\log p)$ on intervals of length $O(p)$ in each fixed
residue class by the Gauss sum bound and Fourier expansion,
with $O(1)$ changed terms at multiples of $p$.
Otherwise only valuations matter at every $p>P$. Their joint
law at $p$ differs from the product law in total variation by
$O(1/p^2)$. Indeed the marginals agree and two positive valuations
have this probability in either law, away from the fixed
determinants of pairs of forms. This also controls discrepancies
on the profiles with at most one positive valuation. Summing
over $p>P$ proves the lemma.
\end{proof}

\subsection{The equation on eight forms}
Take two rotations $\alpha,\beta$ exactly as in the proof of
Theorem~\ref{thm:derivative}, now with \eqref{eq:moduleidentity}
as the tested equation. Divide by $\lambda(|\alpha|^2)$ and
$\lambda(|\beta|^2)$ respectively and subtract. We obtain, on
$\gg N^2$ points of a fixed dilated polygon as in
Lemma~\ref{lem:moving}, a relation
\begin{equation}\label{eq:fourproducts}
 \sum_{i<i'} d_i\lambda(L_i)\lambda(L_{i'})w_i=0,
\end{equation}
where $d_i$ are units, $L_i$ are the same eight pairwise
nonproportional forms as in \eqref{eq:eightlines}, paired by leg,
and $w_i=w_{i'}$ is the corresponding leg vector.
All forms are positive and $\le2N$ on the polygon. Only positive
density of the relation on this polygon will be used.

For each $N$ pass to the Noetherian local
subring generated before localization over the prime field by the
$d_i$, the $\lambda(p)$ for $p\le 2N$ and their inverses.
On the submodule generated there by the two leg vectors, the
Krull intersection theorem~\cite[Tag 00IP]{Stacks} allows us to preserve all distinct
orbit values of these vectors at $n\le2N$ after quotienting by
a sufficiently high power of the maximal ideal. Use the resulting
ring $R_0$ with nilpotent maximal ideal $I$ and module $M_0$,
dividing the ring by the annihilator of the module if necessary.
Write $I^h=0$ and $U:D\to 1+I$ for the resulting homomorphism on
the primes up to $2N$, extended trivially elsewhere. Its image
is finitely generated abelian. In characteristic $\ell$ it is a
finite $\ell$-group since $g^{\ell^n}=1$ for every $g\in1+I$
as soon as $\ell^n\ge h$. In characteristic zero it is torsion-free,
since $1+g+\cdots+g^{d-1}$ is a unit for $d\ge1$.

We must test \eqref{eq:fourproducts} also on earlier quotients
by powers of $I$. In the resulting module write $H$ for the
faithful image of the units in use on the given list of vectors.
Write $H_i$ for the quotient through which $H$ acts faithfully on
$w_i$, identifying its elements with the corresponding orbit
points. In characteristic zero each $H_i$ is again torsion-free.
Indeed, if $g^d$ fixes $w_i$, then the same unit sum applied to
$(g-1)w_i$ shows that $g$ fixes $w_i$.
We assume the $w_i$ are nonzero. For units $c_i$ consider
the equation
\begin{equation}\label{eq:primaryfour}
 \sum_{i<i'} c_i g_i g_{i'}w_i=0,\qquad g_i\in H .
\end{equation}
It determines the image in $H_i$ of any one $g_i$ given the
remaining labels, since its multiplying coefficient is a unit.

\subsection{Lifting through nilpotent ideals}
\begin{proof}[Proof of Theorem~\ref{thm:primary}]
A single solution expresses $v_3$ in terms of the other two,
so its orbit map factors through their joint orbit map and it
suffices to control the legs. Use the reduction to
\eqref{eq:primaryfour} with $g_i=U(L_i)$ and $c_i=d_i$ described
above, with probability at least $\delta>0$ on our fixed polygon.
For a level $k$ reduce the module modulo $I^k M_0$ and take
$H$ to be the joint image of $U$ acting there on the two leg
vectors. Write $H_i$ for the images acting on individual $w_i$.
If a vector becomes zero, its effective orbit group is trivial.
In this case delete its pairs when testing the equation.
All the preceding lemmas apply with these pairs deleted, using
the remaining even number of forms. In the determinant proof
use as many rows as remaining pairs and the corresponding number
of permutations. With only one nonzero pair the equation is
impossible. With none it is automatic.

At level $k$ let $a_N(k)$ be the smallest, over the slots, of
the largest atom masses for $U(n)$ in $H_i$ with $n$ uniform
on $[2N]$. It starts at one at level zero and is nonincreasing.
The following claims complete the proof.
\begin{enumerate}
\item If $a_N(k)$ is bounded below along a sequence of levels
$k=k_N$, then on a subsequence it is bounded below by a constant
$c_*>0$ depending only on $\delta$, the characteristic and the fixed polygon
and forms, independently of the original lower bound. On a subset
of the actual solutions of probability bounded below, all these
level-$k$ labels are fixed at each $N$.
\item If $a_N(k-1)$ is bounded below, $a_N(k)$ cannot tend to zero.
\end{enumerate}

For the first claim apply Lemma~\ref{lem:finiteatom} in each $H_i$.
Together these give a bounded subgroup in $H$ with the same
fixed-cutoff property, by injectivity of $H\to\prod H_i$.
Use Lemma~\ref{lem:finiteprofile} for $U$ on this quotient, with
a cutoff $P$ chosen below (use $\ell=2$ in characteristic zero),
and test \eqref{eq:primaryfour} on
the labels
\begin{equation}\label{eq:primarysplit}
 g_i=s(L_i) R(n_i),
\end{equation}
where the small-prime inputs to the forms are independent Haar
pairs in $\mathbb Z_p^2$, $p\le P$, and $n_i$ are independent
uniform in $[2N]$, independent also of the local data.

Indeed, condition on the small-prime data defining $s(L_i)$,
truncating valuations to any fixed bound and using the fixed
unit quotients in Lemma~\ref{lem:finiteprofile}. Their probabilities
on the polygon converge to the local probabilities. The prefix
tests of Lemma~\ref{lem:treecompare} are reduction modulo $I^j M_0$,
$0\le j\le k$, on the effective slot quotients, with $s(L_i)$
absorbed into the coefficients. Each remaining prefix is
determined by all the others by invertibility of the coefficients.
On the subgroup fixing $w_i$ modulo $I^{j-1}M_0$ the map
$g\mapsto(g-1)w_i\bmod I^j M_0$ is additive since $g-1\in I$,
and all other principal units act trivially on these increments.
This gives the affine condition. For every fixed tolerance in
the two conclusions of Lemma~\ref{lem:treecompare}, at a fixed
light threshold, a sufficiently small Fourier distance suffices
uniformly in all the data, by contradiction along a sequence.
Choose threshold $\delta/64$, tolerance $\delta/8$ and hence $P$
depending only on the stated parameters. The comparison therefore
applies on every retained residue set for sufficiently large $N$.
Letting the truncation loss be less than $\delta/8$, the probability
of success with \eqref{eq:primarysplit} is at least $\delta/2$.
On a positive proportion of the actual solutions all the
$R(L_i)$ in the slot quotients are heavy, so we can fix their
values and those of $s(L_i)$ by pigeonholing. The number of
small-prime conditions here may depend on the initial atom bound.

In \eqref{eq:primarysplit}, conditioning on everything except
$n_i$ shows that $R(n_i)$ in $H_i$ has an atom of mass at least
$\delta/2$. To pass back to $U(n_i)$ with a uniform bound we only
need a uniform bound on the numbers of values of our chosen
lifts $\widetilde\theta_p$ for $p\le P$. Indeed truncate the valuations on $[2N]$ at cost less
than $\delta/4$. Then $s(n_i)$ takes a bounded list of values
on the retained set. In characteristic zero all unit maps are
trivial. For $p\ne\ell$ they factor through $\mathbb F_p^\times$.
Use lifts on these images.

It remains to treat $p=\ell$ in positive characteristic.
Write $\mathbb Z_\ell^\times$ as bounded torsion times a procyclic
group isomorphic to $\mathbb Z_\ell$. For cyclic image of order
$\ell^m$ take as local quotient in the preceding comparison the
product of the torsion factor and $\mathbb Z/\ell^m\mathbb Z$.
On the procyclic factor use
lifts $g^{\tau(u)}$, where $g\in H$ lifts the image of a topological
generator, and $\tau(u)$ represents the procyclic coordinate of
the unit $u$ modulo $\ell^m$ in $[0,\ell^m)$. Lift the torsion
part separately. We show $m$ is uniformly bounded.
In \eqref{eq:primarysplit} restrict to bounded
$\ell$-adic valuations, losing less than $\delta/4$, and prescribe
them and the torsion parts. Fixing all other data gives a set of
Haar probability bounded below in $\mathbb Z_\ell^2$ where
\[
 \sum_{j=1}^4 g^{t_j(z)} y_j=0 ,
\]
with $y_j$ fixed unit multiples of the leg vectors and $t_j$ the
sum of the two exponents for the corresponding pair of forms.

For $j\ne k$, the largest atom of $t_j-t_k$ modulo $\ell^b$ tends
to zero as $b\to\infty$, uniformly for $m\ge b$ even on the
restricted set. Indeed the ratio of the two products of forms is
a nonconstant rational function over $\mathbb Q_\ell$, hence has
no atoms. Passing to its procyclic coordinate has countable fibers
and the square of the largest
residue mass is bounded by the probability of agreement modulo
$\ell^b$ for two independent samples, which decreases to zero.
For sufficiently large fixed $b$, four independent samples $z_r$
from the set can thus make the 24 sums $\sum_r t_{\sigma(r)}(z_r)$,
$\sigma\in S_4$, distinct modulo $\ell^b$. For each collision
condition on all samples but one where the permutations differ,
then use a union bound. Consequently
$D(X)=\det(X^{t_j(z_r)})$ is nonzero modulo
$X^{\ell^b}-1=(X-1)^{\ell^b}$ over $\mathbb F_\ell$.
By the adjugate identity $D(g)$ kills each $y_j$. Cancelling a
factor which is a unit at $g$ shows that $g^{\ell^b}-1$ kills all
the leg vectors, contradicting faithfulness when $m>b$.
This proves the first claim.

For the second claim fix the preceding prefixes on a subset
of the solutions of probability bounded below, using the first
claim. At the new level the equation has the additive form just
described. More precisely, the previous prefixes
specify a product of cosets in $\prod_i H_i$. Within this product
the new equation is affine additive in the increments. Thus the
constraint gives a coset of a subgroup, and each slot is determined
by the others by invertibility of the coefficients. Apply
Lemma~\ref{lem:atomic} to the eight forms, retaining trivial slots
as dummy forms. If the largest atom in one slot tended to zero,
the event would have probability tending to zero, a contradiction.

Taking the first level where $a_N(k)<c_*/2$ would violate one
of these two claims on a subsequence. Thus the final orbit values
$U(n)$ have atoms of mass bounded below. The quotient
preserved all distinctions on this interval, so the original
orbit maps have atoms of mass bounded below on arbitrarily
large intervals. Lemma~\ref{lem:fixedatom} gives the assertion.
\end{proof}

\section{Lifting the finite-defect equations}\label{sec:deflift}

\subsection{Principal units}
Let $R$ be a commutative local algebra over $k=\mathbb Q$ or
$k=\mathbb F_\ell$ with maximal ideal $\mathfrak m$. We return
to the weighted probability.

\begin{lemma}\label{lem:ordinaryweighted}
If $g:D\to1+\mathfrak m$ is a homomorphism and
\[
 g(r_1)w_1+g(r_2)w_2=w_3
\]
in an $R$-module on a set of positive weighted frequency,
then $g(D)w_1$ is finite.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:primary}
and fixed-grid comparison, the orbit homomorphisms for $w_1,w_2$
have the finite-value property. Here the residue is trivial.
In the weighted calculation $g(r_i)w_i$ is therefore $g(q_i)w_i$
up to one of a fixed finite number of orbit translations, outside
a set of vanishing probability. Indeed the primes above $Y$ in the
summable exceptions are negligible by Lemma~\ref{lem:conc}.
Given $q_2$, the equation allows only boundedly many values for
$g(q_1)w_1$. If the orbit group for $w_1$ were infinite, the
largest atom of this independent first value would tend to zero.
For a prime acting with infinite order this follows by varying
its exponent. Otherwise use any fixed finite list of primes, whose
exponents tend to uniform measure on the finite group they generate,
independently of the remaining exponents. These group orders are
unbounded.
In characteristic zero this finite orbit is a singleton, since for
$x\in1+\mathfrak m$ the sum $1+x+\cdots+x^{n-1}$ is a unit for
all $n\ge1$. In particular $x^n$ fixing a vector forces $x$ to fix it.
\end{proof}

\begin{proposition}\label{prop:defprincipal}
Let $g:D\to1+\mathfrak m$ have finite defect.
\begin{enumerate}
\item In either characteristic, if
\begin{equation}\label{eq:torsionprincipal}
              g(r_1)w_1+g(r_2)w_2=w_3
\end{equation}
in an $R$-module on a set of positive weighted frequency,
then $\{g(q)w_1:q\in D\}$ is finite.
\item In characteristic zero, if for units $b_i$ we have
\[
 r_1^2g(r_1)b_1+r_2^2g(r_2)b_2=b_3
\]
in $R$ on a set of positive weighted frequency, then $g$ has
finite image.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Part 2.}
Normalize $b_3=1$. The residues of both other coefficients
are one by the equation on infinitely many slopes, since
$r_1^2+r_2^2=1$. Write
\[
            g(r_i)=e_i\,g(P_i)/g(P_3)\qquad(i=1,2)
\]
with $e_i$ in a fixed finite set of principal units. For
each choice absorb $e_i$ into $b_i$ and multiply the equation
by $P_3^2g(P_3)$. The resulting entries have equal residues.
Corollary~\ref{cor:local} with $\lambda(q)=q^2g(q)$ therefore
gives $g(r_1)b_1=g(r_2)b_2=1$ in the original notation on
solutions outside a set of triangular density zero. Now use
Lemma~\ref{lem:defatom}.

\smallskip\noindent\emph{A minimal quotient for part 1.}
Write $\Gamma=\langle g(D)\rangle$, let $B$ be generated by
the defects, and let $M$ be the given module. There is a
\emph{least} submodule $J\le M$ such that $g(D)w_1$ is finite
modulo $J$. Indeed for any such submodule the size is bounded
by a common constant. The second orbit value modulo the submodule
on the solutions is then confined to a finite list and determines
the first, so use Lemma~\ref{lem:defatom} on the two orbit
quotients of $\Gamma$ and the original solution event.
Finite intersections preserve finiteness. Thus the intersection
of all such submodules works, since any finite list of distinct
values there stays distinct at a finite intersection.

Write $x=g(r_1),y=g(r_2)$. Restrict the solutions to a positive
weighted event on which both $xw_1,yw_1$ are fixed modulo $J$.
Choose one reference pair $x_0,y_0$ there and put
$z_1=x_0w_1,z_2=y_0w_2$. Let $\Gamma_1$ be generated by
\emph{both} $x/x_0$ and $y/y_0$ on this event, and $\Gamma_2$
just by $y/y_0$. Then
\[
 c_i(t)=(t-1)z_i\in J\quad(t\in\Gamma_i),\qquad
 c_1(x/x_0)+c_2(y/y_0)=0 .
\]
Indeed the inclusions hold on generators by construction and
the equation, hence everywhere by the cocycle rule
$c_i(st)=c_i(s)+s c_i(t)$. Furthermore the submodule $C$
generated by $c_1(\Gamma_1)$ contains $c_2(\Gamma_2)$.

\smallskip\noindent\emph{Finite generation.}
Let $C'\le C$ be generated by $c_i(B\cap\Gamma_i)$ for both
$i$. It is finitely generated by the cocycle rule since the
intersections are subgroups of a finitely generated abelian
group. Write $\Lambda=\Gamma/B$ and $\Lambda_i$ for the images
of $\Gamma_i$. Then $B\cap\Gamma_1$ acts trivially on $C/C'$
by $(b-1)c_1(t)=(t-1)c_1(b)$. Thus the two cocycles descend
to $\Lambda_i$ with values in the $\Lambda_1$-module $C/C'$.

Work over $A=k[\Lambda]$ localized at augmentation, writing
$[t]$ for a monomial. The module $C/C'$ embeds in a module over
$A$ since its action already extends to the localization of
$k[\Lambda_1]$ at augmentation. Indeed each denominator acts by
a unit in $R$, and the map of localized rings is faithfully flat,
being flat and local by freeness over the subgroup ring.
In this enlarged module adjoin $e_i$ with
$([t]-1)e_i=c_i(t)$ for $t\in\Lambda_i$. This is possible since
the cocycle rule defines a module map on the augmentation ideal
of $k[\Lambda_i]$ with basis $[t]-1$ for $t\ne1$. Extend to
the generated ideal in $A$ by flatness and quotient the sum
with $Ae_1\oplus Ae_2$ by the two graphs. Projection to the
free summands shows that $C/C'$ stays embedded.

On our event
\[
 [x][x_0]^{-1}e_1+[y][y_0]^{-1}e_2=e_1+e_2 .
\]
Since $[g]$ is a homomorphism, Lemma~\ref{lem:ordinaryweighted}
gives a finite first orbit. Hence $c_1(x/x_0)$ modulo $C'$
takes finitely many values on this event. By
Lemma~\ref{lem:defatom}, $g(D)w_1$ is finite modulo $C'$.
Minimality now gives $J=C'$, so $J$ is finitely generated.

\smallskip\noindent\emph{Reduction modulo $\mathfrak m J$.}
The cocycles on $\Gamma_i$ become additive modulo $\mathfrak m J$
since all units are principal. Embed $J/\mathfrak m J$ in a
divisible abelian group and extend the two homomorphisms
to $\Gamma$. Composing with $g$ gives maps of finite defect
whose sum on $r_1,r_2$ is constant on our event.
Lemma~\ref{lem:defatom} makes the first image finite.
Thus $xw_1\bmod\mathfrak m J$ has only finitely many values
there. As before minimality gives $J=\mathfrak m J$.
Nakayama yields $J=0$, proving part 1.

\end{proof}

\subsection{The global conclusion}
Let $\Lambda$ be abelian acting linearly on a vector space $V$ over $k=\mathbb Q$ or $k=\mathbb F_\ell$, and let $g:D\to\Lambda$ have finite defect.
Use multiplicative notation for $\Lambda$.
In positive characteristic assume $(\mathrm S_\ell)$. For $j=0$ or, in characteristic zero, $j=2$, put
\[
 W_j=\{v:\{q^{-j}[g(q)]v:q\in D\}\text{ is finite}\}.
\]
Put $W_2=0$ in positive characteristic. These are $\Lambda$-submodules
and their intersection is zero.
\begin{theorem}\label{thm:deflinear}
Suppose
\begin{equation}\label{eq:defvector}
 [g(r_1)]v_1+[g(r_2)]v_2+v_3=0
\end{equation}
with positive weighted frequency. Then $v_1\in W_0\oplus W_2$.
If for every nonzero $v\in V$ and every $w$ the event
$[g(r_i)]v=w$ has weighted frequency zero for $i=1,2$,
all three vectors belong to $W_2$. In characteristic zero in this case
\[
 r_1^{-2}[g(r_1)]v_1=r_2^{-2}[g(r_2)]v_2=-v_3
\]
on the solutions outside a set of triangular density zero.
\end{theorem}
\begin{proof}
Use the subgroup generated by $g(D)$ and the module generated by
the tuple over its $k$-group algebra. Localization at all maximal
ideals jointly separates elements, since the annihilator of a
nonzero element lies in a maximal ideal. In one localization,
write $R$ for the local ring, $\mathfrak m$ for its maximal ideal,
$\kappa$ for its residue field, $G(q)=[g(q)]$ and $f(q)$ for
the residue of $G(q)$. If $f(D)$ is finite, correct $G(q)$ by
one of finitely many units to a principal-unit map of finite defect.
Fix the two corrections at $r_i$ on a subset of positive weighted
frequency. Proposition~\ref{prop:defprincipal}, part 1, gives a finite orbit of the
localized $v_1$.

Suppose $f(D)$ is infinite and the localized module is nonzero.
If $v_1$ has nonzero reduction modulo $\mathfrak m$ times the
module, apply a functional nonzero on it. An equation with just two
terms is impossible by Lemma~\ref{lem:defatom} for $r_1$ or
$r_1/r_2$, using finite defect for the latter. One term alone
is impossible. Thus we have three nonzero coefficients. In
positive characteristic this contradicts Lemma~\ref{lem:torsionscalar}.
In characteristic zero,
by Theorem~\ref{thm:defscalar} the normalized
map $q^{-2}f(q)$ has finite image, so $f(r_2)$ also has no atom,
as any one value allows only finitely many slopes.
Consequently every nonzero functional gives three nonzero
coefficients, implying a cyclic local module generated by $v_1$
by Nakayama, with the other two vectors unit multiples of $v_1$.
In the local ring modulo the annihilator of $v_1$ the equation
is scalar. Multiply the normalized monomials by one of finitely
many correcting units to give a principal-unit map with finite
defect. On a set of positive weighted frequency the corrections
at the two ratios are fixed. Apply
Proposition~\ref{prop:defprincipal}, part 2, to conclude that
the normalized orbit of the localized $v_1$ is finite.

Suppose instead that $v_1$ reduces to zero. The other two vectors
then have nonzero proportional reductions by Nakayama and one
instance of the equation. Thus $v_2$ generates the localized module.
We show $v_1$ vanishes in this localization. Divide $R$ by the
annihilator of $v_2$ and use the coordinates $b,c$ of $v_1,v_3$
relative to $v_2$. The equation is
\[
 bG(r_1)+G(r_2)+c=0,\qquad b\in\mathfrak m,\quad c\in R^\times .
\]
If $b\ne0$, identify $\kappa$ with $(b)/\mathfrak m(b)$ via $b$,
using Nakayama. Embed the additive group of $\kappa$ into a
divisible group $A$, using $\kappa$ itself in characteristic zero.
In characteristic $\ell$ map an $\mathbb F_\ell$-basis to order
$\ell$ elements in separate copies of $\mathbb Q/\mathbb Z$.
Write $\iota$ for this embedding. The homomorphism $t\mapsto t-1\bmod\mathfrak m(b)$
on the subgroup $1+(b)$, followed by this identification and
embedding, extends to an additive homomorphism on $R^\times$ with
values in $A$. Denote its composition with $G$ by $u$. It has
finite defect.

Fix one solution $(x_0,y_0)$ in the ratio variables and put
$w=G(y_0)$. Subtracting the two equations gives
$G(r_2)/w-1\in(b)$ and
\[
 u(r_2)-u(y_0)=
 \iota\big(-\bar w^{-1}(f(r_1)-f(x_0))\big).
\]
On solutions $f(r_2)$ is fixed. Lemma~\ref{lem:defmoving} thus
puts $f(r_1)$ in finite lists depending on $r,L$ with weighted
probability one. The displayed identity gives the hypothesis of
that lemma for $u$ as well. Consequently $u(r_2)$ lies in a fixed
finite list with weighted probability one. By injectivity of
$\iota$ this forces an atom for $f(r_1)$, contrary to
Lemma~\ref{lem:defatom}. Thus $b=0$ as claimed.

\smallskip
\noindent\emph{Simultaneous projections.}
Group the localizations into the two classes just obtained for
$v_1$, with finite ordinary or finite normalized orbit, putting
the vanishing projections in the first class. For each finite
product of the ordinary class, denote its monomial action by
the same notation as before. In that product the first term
of \eqref{eq:defvector} takes finitely many values, and on
solutions so does the second. The value of the second determines
the first. Use Lemma~\ref{lem:defatom} with both initial maps
$g$ and with the two quotient maps from $\Lambda$ by the
respective stabilizers of the two vectors in the product.
The size of the first image is bounded uniformly in the finite
product since the probability of the original equation is fixed
and positive. Thus it is finite on the entire product. Indeed
any finite collection of distinct values can be distinguished
in a finite subproduct.

In positive characteristic this proves $v_1\in W_0$. Under the
no-atom hypothesis it then vanishes, and so do $v_2,v_3$ by
\eqref{eq:defvector}. We continue in characteristic zero.

In each localization of the normalized class all three normalized
orbits are finite, since the module is cyclic with the three
vectors unit multiples of one another. Hence the normalized
alignment in the theorem holds there outside a set of triangular
density zero by the following finite-slope calculation. For fixed normalized
values $a,b,c$, the equation is $r_1^2(a-b)+b+c=0$. Unless
$a=b=-c$ this allows at most one slope, which has density zero. In any finite subproduct it follows
that the first normalized term is a specified constant on a
set of the original positive weighted frequency. Apply
Lemma~\ref{lem:defatom} this time with the fixed map
$q\mapsto(g(q),q^{-2})$ to $\Lambda\times\mathbb Q_{>0}$,
acting by monomials and rational scalars, and project by the
stabilizer of $v_1$. As before this gives finite image for the
normalized orbit in the whole product.

The two projections of $v_1$ can now be separated in $V$.
Choose distinct $q,t\in D$ with the same pair of orbit values
in these two finite images. Then
\[
 \frac{[g(q)][g(t)]^{-1}v_1-v_1}{(q/t)^2-1}
\]
projects to zero in the first product and to $v_1$ in the second.
The joint localization map is injective, giving the claim about
$W_0\oplus W_2$.

Finally, under the no-atom hypothesis in the theorem the
ordinary component of $v_1$ vanishes. All three normalized orbits
in the normalized product are now finite. Indeed in each such
localization the three vectors are unit multiples of each
other, so have identical stabilizers for the group of monomials
and rational scalars. Hence simultaneous alignment in that
product holds outside a set of triangular density zero by
the same finite-slope calculation. Choose one aligned solution
$(x_0,y_0)$ in the ratio variables. In $V$ the vectors
\[
 w_3=-x_0^{-2}[g(x_0)]v_1,\qquad
 w_2=-y_0^2 [g(y_0)]^{-1}w_3
\]
belong to $W_2$, vanish on the ordinary product, and agree
with $v_3,v_2$ respectively on the normalized product.
On all solutions $[g(r_2)](v_2-w_2)=-(v_3-w_3)$, as seen
in the two projections. By hypothesis this forces
$v_2=w_2,v_3=w_3$. The finite-slope calculation now applies
in $V$ itself, proving the last claim.
\end{proof}

\section{Transport over a general base}\label{sec:transport}

Consider an ergodic extension $Y|U$ of Theorem~\ref{thm:types}.
A \emph{group of phase lines with transport} consists first of
a countable abelian group $M$ and measurable phases $F_v$ on $Y$
for $v\in M$. On almost every fibre their lines are orthogonal
and multiply according to $M$, with $F_0=1$. We require continuous
surjections
\[
 H\xrightarrow{\ \sigma\ }\Lambda\xrightarrow{\ \theta\ }D
\]
with $\Lambda$ countable discrete abelian,
$H$ second countable locally compact, and $K=\ker\sigma$ compact.
We require a continuous action of $H$ by automorphisms on the countable
discrete group $M$ and a measurable cocycle $h(q,u)\in H$ such that the phase
$T_q F_v$ on the fibre at $u$ represents the line $h(q,u)v$ and
\begin{equation}\label{eq:cocyclelift}
 h(qt,u)=h(q,u)h(t,T_q u).
\end{equation}
We require
\begin{equation}\label{eq:quasilift}
 \theta\sigma h(q,u)=q,\qquad
 \sigma h(q,u)\in\gamma(q)E
\end{equation}
for a fixed finite set $E\subseteq\ker\theta$ and a map
$\gamma:D\to\Lambda$ with $\theta\gamma(q)=q$.
This map automatically has finite defect by the cocycle rule.
All such data will be used on invariant conull sets.

\begin{theorem}\label{thm:quasirec}
Use $X,B,Y,U$ as in Section~\ref{sec:obstruction}. Suppose each
type can be covered by countably many measurable families of lines
such that the union of any two families of the same type lies on
almost every fibre in one group with the above transport data
and with $M$ torsion-free. Then every finite measurable colouring
of $X$ has positive monochromatic probability in its weighted joining.
\end{theorem}

We treat two cases together. In characteristic zero take $M$
torsion-free and let $V=M\otimes\mathbb Q$. In positive characteristic
assume $(\mathrm S_\ell)$ and take $M$ killed by $\ell$, so
$V=M$ is a vector space over $\mathbb F_\ell$. In either case
$H$ acts on $V$. In characteristic zero put $R(h)=(\theta\sigma h)^{-2}h$.
As before $r=P_1/P_2$ when used in the ordinary triangle estimate,
and $r_i=P_i/P_3$.
As $K$ is normal and
has finite orbits in $V$, $\Lambda$ acts on the set of those
finite orbits.

If $v\ne0$,
then for $s=r_1,r_2,r_1/r_2$, any fixed $w$, and any fixed finite
list of errors $E'$, the event
\begin{equation}\label{eq:noquasiatom}
 gv=w\text{ for some }g\text{ with }\sigma g\in\gamma(s)E'
\end{equation}
has triangular density zero. Indeed if it occurs, $h(s,u)v$
belongs to one fixed finite list for all $u$, by
\eqref{eq:quasilift} and finiteness of the $K$-orbits. After
clearing denominators when necessary, \eqref{eq:M1} bounds this event by
summing the squared conditional correlations against that list.
In particular this holds for weighted probability as well.

For $s=r$ we also have the uniform estimate
\begin{equation}\label{eq:uniformorbits}
 \sup_w\mathbb E_N {\bf1}_{\gamma(r)Kv=Kw}\longrightarrow0
 \qquad(v\ne0).
\end{equation}
Clear any denominators in $v$. On the event for any one target,
$h(r,u)v$ belongs to a list of at most $|E|\,|Kv|$ possibilities,
uniformly in $u$ and in the target. This uses normality of $K$
and \eqref{eq:quasilift}. If the event has probability $\delta$,
two independent samples $r,r'$ therefore give the same transported
label with probability at least $\delta^2/(|E|\,|Kv|)$ at each
$u$. The integral of this collision probability over $u$ is
the left side of \eqref{eq:M2} for $F_v,\overline{F_v}$, by
fibrewise orthogonality. This proves \eqref{eq:uniformorbits}.

In positive characteristic let $\Sigma=0$. In characteristic zero put
\[
 \Sigma=\{v\in V:\{R(g)v:\sigma g\in\gamma(D)\}
                         \text{ is finite}\}.
\]
This is an $H$-submodule unchanged by allowing finitely
many errors, by commutativity modulo $K$ and finiteness of
the $K$-orbits.

\begin{lemma}\label{lem:quasiactual}
Suppose for a fixed tuple $v_i\in V$ the equation
\begin{equation}\label{eq:quasiequation}
 h_1v_1+h_2v_2+h_3v_3=0,\qquad \sigma h_i\in\gamma(P_i)E
\end{equation}
admits solutions with positive weighted frequency. Then
$v_i\in\Sigma$. In characteristic zero, outside a set of triangular density zero all
such solutions satisfy
\[
 R(h_1)v_1=R(h_2)v_2=-R(h_3)v_3 .
\]
\end{lemma}
\begin{proof}
The all-zero tuple is immediate. One surviving term is impossible,
and two are negligible by \eqref{eq:noquasiatom} and finite defect
on ratios. Assume all terms are nonzero.

Outside an exceptional set of triangular density zero the three
stabilizers in $K$ of $h_i v_i$ on a solution coincide. Indeed
apply $k-1$ to the relation for any $k\in K$ fixing one term.
The resulting two-term relation involves only finitely many
possible input differences because the original $K$-orbits are
finite. Thus \eqref{eq:noquasiatom} suffices simultaneously for
all $k$. Write $K_i$ for the normal core in $K$ of the stabilizer of
$v_i$. Conjugation on the normal subgroups of $K$ factors
through $\Lambda$. Since $h_i K_i h_i^{-1}$ coincide,
$\gamma(r_1)$ carries $K_1$ to one of finitely many conjugates
of $K_3$ on a set of positive weighted frequency. For this
assertion the finite errors may be collected at the target by
commutativity. The same holds for $\gamma(r_1/r_2)$ and $K_2$.
By Lemma~\ref{lem:defatom} applied modulo the stabilizer, the
set of images of $K_1$ under $\gamma(D)$ is finite.
One instance of the equalities expresses $K_2,K_3$ as
$\Lambda$-translates of $K_1$, so their image sets are finite too.

Let $\Lambda_1$ be the stabilizer of all three subgroups, which
is the same as the stabilizer of any one. Change $\gamma$ by
a map of finite range in the multiplicative sense to land in
$\Lambda_1$, by taking representatives of the finitely many
occurring cosets. In what follows such changes need not preserve
the time under $\theta$. We keep the original $q^{-2}$ in the
normalization at input $q$. They preserve finite defect and
\eqref{eq:noquasiatom} and the condition of finiteness of the
normalized orbit. The latter also persists upon changing a
vector by a fixed $H$-translate, by commutativity modulo $K$.

Multiply the equation by $h_3^{-1}$ and select fixed errors on
a set of positive weighted frequency. We have
\[
 g_1 w_1+g_2 w_2+v_3=0
\]
for lifts of the adjusted $\gamma(r_i)$ and fixed translates
$w_i$ of $v_i$. Each core of the new tuple is a translate of
$K_1$ and is fixed by $\Lambda_1$. Thus the intersection of
these three cores is normal in $\sigma^{-1}\Lambda_1$ and
fixes the module generated by this tuple under that group.
Restrict to this module and divide by the intersection, so
the compact kernel is now finite. The vectors in the restricted
module are still actual vectors of $V$, and all choices of
operators can be lifted back.

Pass to the centralizer of this finite kernel. Its image $\Lambda_c$ has finite index in
$\Lambda_1$. Again change $\gamma$ by finitely many corrections
to take values there and absorb the remaining fixed changes
in the first two vectors on a positive-frequency subset. The
resulting equation uses lifts in the centralizer. Indeed even
if a lift has to be changed to reach the centralizer, its
discrepancy lies in the finite kernel and can be absorbed on
the right. Work on the module generated by the new tuple under
the centralizer. In this group the kernel $K_c$ is finite
central and contains all commutators.

In positive characteristic proceed as follows.
Let $P$ be the $\ell$-primary subgroup of $K_c$. Its augmentation
ideal in $\mathbb F_\ell[P]$ is nilpotent, since it is generated
by finitely many commuting $a-1$ with
$(a-1)^{\ell^j}=a^{\ell^j}-1=0$ for large $j$. Apply a longest
product of these operators that leaves at least one tuple entry
nonzero, allowing the empty product. By centrality the same
relation persists. Now $P$ acts trivially on the new tuple and
the module it generates. The transformed entries are still actual
vectors of $V$, and all three are nonzero by the two-term
argument. This deals with possible failure of semisimplicity.

In characteristic zero put $P=\{1\}$.

Let $e$ be the exponent of $K_c$. Lifts of $\Lambda_c^e$ are central.
Modulo $\Lambda_c^e$ the defects generate a finite subgroup.
Further correcting $\gamma$ by finitely many factors, we may
assume it is a homomorphism modulo $\Lambda_c^e$. In fact
its reduction modulo the subgroup generated by the defects
in that quotient is already a homomorphism, and one can lift on
the free generators of $D$. Thus we have
\[
 \gamma(q)=f(q)z(q),\qquad
 f:D\longrightarrow\Lambda_c\text{ a homomorphism},
 \qquad z(q)\in\Lambda_c^e .
\]
We make the corresponding changes to the lifts and the two
vectors, retaining positive weighted frequency.

Extend scalars to an algebraic closure and decompose by the
characters of $K_c/P$, of order invertible in the field. For
each character with a surviving tuple, lift $f$ projectively
on this space and apply Theorem~\ref{thm:projective}.
The central lifts of $z(q)$ belong to the fixed commutative
coefficient algebra generated by the lifts of $\Lambda_c^e$ and
their inverses. The conclusion concerns the same scalar
commutators on the original character space. Intersecting over
the surviving characters gives a finite-index subgroup $D''$
such that the lifts of $f(D'')\Lambda_c^e$ commute on the module
generated by the tuple under the centralizer. Indeed the
centralizer preserves each character space. Commutation there
descends to the module over the prime field by faithfulness of
scalar extension. Thus the following argument uses only actual
vectors of $V$.

A final finite change of $\gamma$ puts it in
$f(D'')\Lambda_c^e$, and we absorb the fixed coset corrections
and finite kernel choices into the vectors as above. Choose one
lift of each adjusted $\gamma(q)$. The resulting map to the
abelian group of operators on this space has finite
defect, because the remaining kernel in the group of lifts is
finite. Use these chosen lifts on the ratios, fixing any residual
kernel corrections on a set of positive weighted frequency.
Theorem~\ref{thm:deflinear} applies by \eqref{eq:noquasiatom}.
In positive characteristic it gives a contradiction, since the
tuple is nonzero. In characteristic zero the three vectors have
finite normalized orbits for these operators. Reversing all changes
gives $v_i\in\Sigma$, since the discarded kernel acts trivially
on the module being used. Finally in \eqref{eq:quasiequation}
the normalized values range over finite sets. The finite-slope
calculation in Theorem~\ref{thm:deflinear} proves the stated alignment.
\end{proof}

\subsection{Reducing the normalized action}

The next two lemmas concern only characteristic zero.
In positive characteristic we keep the original coordinates,
$M(u)=M$, and use \eqref{eq:uniformorbits} directly in place of
the quotient estimate.

\begin{lemma}\label{lem:reduceframe}
After a finite-valued change of rational coordinates on $V$
we may assume that the whole normalized action $R(H)$ on
$\Sigma$ has finite orbits. In the new coordinates the integral
labels on the fibre at $u$ can constitute a subgroup $M(u)\le V$
depending measurably on $u$ and taking finitely many values.
Transport gives isomorphisms between the corresponding groups.
Estimates \eqref{eq:noquasiatom}, \eqref{eq:uniformorbits}
and Lemma~\ref{lem:quasiactual} persist.
\end{lemma}
\begin{proof}
Replace $\Lambda$ by the group generated by $\gamma(D)$ and $E$,
and $H$ by its preimage. Let $B_0$ be the finitely generated
subgroup generated by $E$ and the defects. On the set of
$K$-orbits in $\Sigma$ the normalized action factors through
$\Lambda$. Enumerate this set, and let $L_n$ be the subgroup
fixing the first $n$ members. Use all members if there are
fewer than $n$. The image of $\gamma(D)$ modulo $L_n$ is finite
by the definition of $\Sigma$. Thus the torsion-free rank of
$\Lambda/L_n$ is at most the rank of $B_0$, since the further
quotient by $B_0$ is finite. Choose $n$ at which this rank
is maximal. Then $L_n/L_j$ is torsion for every $j\ge n$.

Consider the projected cocycle modulo $L_n$, in additive
notation for this paragraph. Its values over all times and
almost all base points lie in a fixed finite set. Put
\[
 S(u)=\{\sigma h(q,u)\bmod L_n:q\in D\}.
\]
It is a nonempty finite set with
$S(u)=\sigma h(q,u)+S(T_q u)$ in the quotient.
By ergodicity these sets are translates of a single set $S_0$.
Choose a finite-valued measurable $b(u)$ with $S(u)=b(u)+S_0$,
and lift its values to $a(u)\in H$. Then
\[
 h'(q,u)=a(u)^{-1}h(q,u)a(T_q u)
\]
projects modulo $L_n$ into the finite stabilizer of $S_0$.
Let $L$ be the subgroup of $\Lambda$ generated by the projections
$\sigma h'(q,u)$ on an invariant conull set. For $j\ge n$ these
generators have finite image modulo $L_j$ by \eqref{eq:quasilift}
and finiteness of the image of $\gamma(D)$ there. That image
of the generators consists of torsion elements since $L_n/L_j$
is torsion and the image of $L$ modulo $L_n$ is finite.
Consequently the image of $L$ modulo each $L_j$ is finite.
The normalized action of $\sigma^{-1}L$ on $\Sigma$ thus has
finite orbits, first on $K$-orbits and then on vectors.

The lift $a(u)$ need not have trivial time. Accordingly change
the coordinates by $R(a(u))$, taking
$M(u)=R(a(u))^{-1}M$ and reading $v\in M(u)$ as the old label
$R(a(u))v$. Use the new group and quotient
\[
 D\times\sigma^{-1}L\longrightarrow D\times L
          \longrightarrow D ,
\]
where $(t,g)$ acts on $V$ by $t^2R(g)$ and the time is $t$.
The new cocycle is $(q,h'(q,u))$, which gives the required
transport by construction. For each $q$ take as new map
$\gamma'$ a value of $(q,\sigma h'(q,u))$ occurring at that
time. Condition \eqref{eq:quasilift} still holds with a finite
set of errors. The operators over $\gamma'(q)$ are the old
ones over $\gamma(q)$ up to left multiplication by operators
in a fixed finite union of $K$-cosets and by one of finitely
many rational scalars. This follows by conjugation modulo $K$
and the finite choices of $a$. The converse comparison holds
as well in the ambient space of operators. Thus $\Sigma$ is
unchanged and both estimates persist.
In \eqref{eq:uniformorbits} a single target orbit for the new
map allows only a bounded number of target orbits for the old
one, by applying the inverse corrections.
Lemma~\ref{lem:quasiactual} uses only \eqref{eq:noquasiatom}
and the rational representation. It therefore still
applies. We return to the original notation for the new data.
\end{proof}

\subsection{The quotient by all normalized finite orbits}

We can now use $\Sigma$ itself, without choosing a further
submodule for each possible discrepancy. This will also give
information on \emph{all} the lines in the weighted joining.

\begin{lemma}\label{lem:sigmadispersion}
In the coordinates of Lemma~\ref{lem:reduceframe},
for each $v\notin\Sigma$,
writing bars for images in this quotient, we have
\[
 \sup_{w\in V/\Sigma}
 \mathbb P_{1\le n<m\le N}
 \{\gamma(r)K\bar v=Kw\}\longrightarrow0,\qquad
 r=P_1/P_2 .
\]
\end{lemma}
\begin{proof}
Put $z=\bar v$. If $r\mapsto\gamma(r)Kz$ is injective,
the estimate follows since a fixed ratio determines the slope
and has probability $O(1/N)$ uniformly. Otherwise compare two
distinct ratios with the same image. Choose lifts of their
images under $\gamma$, adjusting one lift on the left by $K$
so the two lifts take $z$ to the same vector. Their quotient
gives $g\in H$ such that $gz=z$ and $t=\theta\sigma g\ne1$.

The operator $g-1$ is invertible on $\Sigma$. In fact, on
the span of any finite normalized orbit, $g=t^2R(g)$ with
$R(g)$ of finite order, so the assertion holds on that span.
These spans cover $\Sigma$. Thus there is $v'\in v+\Sigma$
with $gv'=v'$. For every $a\in\operatorname{Stab}_H(z)$,
$av'\in v'+\Sigma$ is fixed by $aga^{-1}=gk$ for some $k\in K$.
Consequently
\[
 (gk-1)(av'-v')=-(gk-1)v' .
\]
The right side belongs to a finite list in $\Sigma$, since
$Kv'$ is finite. Span the normalized orbits of this list to form
a finite-dimensional invariant space $N_0\subseteq\Sigma$.
The inverses of $gk-1$ on $\Sigma$ preserve $N_0$ and have
only finitely many restrictions there, by the same calculation
with time $t$ and the finite image on $N_0$. Thus
$\operatorname{Stab}_H(z)v'$ is finite. The set of values of
$av'$ above any specified value of $az$ has the same finite
size, by translating this orbit. A specified $K$-orbit of
$az$ has size $|Kz|$. Consequently a single target downstairs
allows only a uniformly bounded number of targets upstairs.
Apply \eqref{eq:uniformorbits} to $v'\ne0$.
\end{proof}

\subsection{A match of any two positions}

Work now with \emph{any} ergodic extension $Y|U$ of
Theorem~\ref{thm:types}, using only $M(Y|U)$ and the indicated
factor $\mathcal Q_*$. Use a group of lines in either characteristic with
the transport data of this section, in the indicated coordinates. It need not contain the lines of every type.
As previously let $F_v(y)$ represent the line of $v$ on
the fibre $u$ for $v\in M(u)$, and set it equal to zero off
that domain. Put $\epsilon_1=\epsilon_2=1,\epsilon_3=-1$.

\begin{proposition}\label{prop:sigmamatch}
For any two distinct slots $i,j$, if $F_{v_i},F_{v_j}$ are
matched in the conditional triple on a set of positive parameter
measure where both are defined, then $v_i,v_j\in\Sigma$.
There is no requirement on the partner in the remaining slot.

In addition, in characteristic zero let $N_0\subseteq\Sigma$ be any finite-dimensional
$H$-invariant subspace. Write $\rho(h)=R(h)|_{N_0}$ with finite
image $F$. Adjoin a uniform independent $z\in F$ to the system,
transported by $z\mapsto\rho(h(q,u))^{-1}z$. Take the weighted
joining of this extension. For $v_i,v_j\in N_0$, almost surely
on the pullback of the matching event we have
\begin{equation}\label{eq:sigmamatch}
         \epsilon_i z_i^{-1}v_i=\epsilon_j z_j^{-1}v_j .
\end{equation}
One may include any finite number of other such frames.
\end{proposition}
\begin{proof}
Write $s$ for the remaining position. We prove both assertions
by the same conditional calculation. In the first use all
$v=(v_i,v_j)\in V^2$, with class
\[
         c(v)=(v_i\bmod\Sigma,v_j\bmod\Sigma).
\]
In the second use only $v\in N_0^2$, with class
\[
         c(v)=\epsilon_i z_i^{-1}v_i-\epsilon_j z_j^{-1}v_j .
\]
The frames in the second assertion define a probability-preserving
action by \eqref{eq:cocyclelift}. In either setting use the
weighted joining, projecting to the original joining in the
case with frames. Let $V_0$ be generated by the \emph{whole}
state $y_s$, by $u_i,u_j$ and by all frame coordinates in use.
Put
\[
 G_v=F_{v_i}(y_i)F_{v_j}(y_j),\qquad
 Z=V_0\vee\sigma(G_v:v),\qquad
 W_0=V_0\vee\sigma({\bf1}_{c(v)=0}G_v:v).
\]
Here $\sigma(\cdot)$ with random variables as arguments denotes
their generated $\sigma$-field. Both $Z,W_0$ are invariant.
Indeed, pullback by $q$ sends the two labels to $g_i v_i,g_j v_j$
with $g_a=h(q,u_a)$, up to $V_0$-measurable factors. There
are only finitely many possible images for fixed $q,v$.
In the first case the quotient coordinates change separately
by $g_i,g_j$. In the second the new class at the starting
frames equals $q^2$ times the original class at the shifted
frames, since $g_a=q^2\rho(g_a)$ on $N_0$.
All supports are base measurable.

We claim that
\begin{equation}\label{eq:sigmaorth}
 \mathbb E({\bf1}_{c(v)\ne0}G_v\mid W_0)=0 .
\end{equation}
It suffices to condition first on $V_0$, since multiplication by
any zero-class generators or their conjugates preserves nonzero
class on the support. This uses the multiplication law for
the lines and the fact that the classes are additive.

Test with products of bounded functions of $y_s,u_i,u_j$,
fixing the finitely many frame values when present. The class
indicator is then constant. On each fibre over $U$ project
the test at $s$ onto the closed span of the group of lines.
The orthogonal part gives zero already on actual translates.
Indeed the transported product at $i,j$, when nonzero, belongs
to a line in $M(u)$ at the starting point. Transport at $s$
is onto this group, and the starting frame values are independent
of the fibre. This proves the vanishing by fibrewise orthogonality.
Approximate the projected part in $L^2$ by finitely many
$F_{v_s}$ with bounded base coefficients, using the conditional
Fourier expansion. The error is controlled by its $L^2$ norm
and the bounds on the other tests by fixed marginals.

Each remaining term requires an actual equation
\eqref{eq:quasiequation} for a fixed tuple, with $h_a=h(P_a,u)$.
By Lemma~\ref{lem:quasiactual}, up to weighted frequency zero
such an equation forces all labels into $\Sigma$ and in
characteristic zero
\[
 \epsilon_i R(h_i)v_i=\epsilon_j R(h_j)v_j .
\]
In the second case the actual frames are
$z_a=\rho(h_a)^{-1}z$. Hence in both cases nonzero class
precludes the equation. This proves \eqref{eq:sigmaorth}.

We check \eqref{eq:M2} for $Z|W_0$. By \eqref{eq:sigmaorth}
it suffices to use a $V_0$-multiple of a nonzero-class generator
paired with a $V_0$-multiple of any generator. Indeed their
linear spans before centering are dense by the multiplication
rule, and one can use uniformly bounded approximation by the
bounded generating algebra, then center. The conditional expectation
vanishes unless the two classes after transport by $r,r'$ cancel.
In the first case choose a nonzero quotient coordinate. Passing
to $K$-orbits requires $\gamma(r)$ to carry this orbit to
a specified orbit depending on $r'$, up to a fixed finite list
of errors. Lemma~\ref{lem:sigmadispersion} or \eqref{eq:uniformorbits}
makes the probability
tend to zero uniformly in $r'$. In the second case we require
$r^2 c+(r')^2 c'=0$ for values from fixed finite lists with
$c\ne0$. For each $r'$ this permits only boundedly many $r$,
so again the probability tends to zero. This proves \eqref{eq:M2}.

On the full joining the least factor above $W_0$ with relative
mixing contains $y_s$
and the pullback of $\mathcal Q_*$ by functoriality.
Lemma~\ref{lem:preserve}, applied to the factor $Z$ with base
$W_0$, proves that the test in \eqref{eq:sigmaorth} has zero
conditional expectation also on $V_0\vee\mathcal Q_*$.
On a match, however, $G_v$ is a phase determined by $y_s$
and $\mathcal Q_*$ where both labels are defined. The event
of a match is parameter measurable. Thus it has zero probability
wherever the class is nonzero, proving the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quasirec}]
Use positions 2 and 3 in Theorem~\ref{thm:obstruction}.
On a positive-measure subset of its $A$ fix the types and
families of the first $M$ lines, by countability.
For each of the finitely many pairs of distinct
indices of the same type fix the corresponding group in the
theorem, making the coordinate changes of Lemma~\ref{lem:reduceframe}.
Shrink again so the two rational labels in each such group
are fixed. They are distinct, and conjugation negates a label
and preserves its type.

By Proposition~\ref{prop:sigmamatch} the required matches to
conjugates are already impossible unless both labels lie in
$\Sigma$. For each remaining pair take $N_0$ spanned by their
finite normalized orbits. Adjoin the finitely many independent
uniform frames of the proposition. In the weighted joining of
this extension there is positive probability of the region
\eqref{eq:obstructionregion} with the shrunk $A$ and with
$z_2=z_3$ in every frame. In detail, take the same indicator
of $A$ times a prescribed frame value at positions 2 and 3.
Its integral is positive on some ergodic component of the finite
extension. There are only finitely many such components, since
any positive invariant event has conditional probability over
the ergodic $Y$ constant and at least the reciprocal of the
number of frame values. Each component projects to $Y$ with
its original law. The test at 1 from $B$ has positive mean
on each and belongs to its least factor
$\mathsf C(\cdot\mid\mathbf0)$ by functoriality. Thus
Proposition~\ref{prop:independentB} gives strict positivity.

On this event \eqref{eq:sigmamatch} for a match to a conjugate
would identify the two distinct labels. Applying the proposition
simultaneously to the finite list contradicts
Theorem~\ref{thm:obstruction}.
\end{proof}

\section{The geometry of the sets of labels}\label{sec:blocks}

The structure behind the finite
defects in Section~\ref{sec:transport} is a lift of translations
of the Kronecker factor. We need such a lift only for two
specified families of labels at a time.

\begin{theorem}\label{thm:connectedgroups}
In the setting of Theorem~\ref{thm:types}, for each type $A$
there is a countable cover of its lines by measurable families
with the following property. Any two of the families sit in
one group of phase lines over $U$ with transport
\eqref{eq:cocyclelift}, \eqref{eq:quasilift} for a compact kernel
and a discrete abelian quotient as in Section~\ref{sec:transport}.
The group is generated by lines of type $A$ and is a subgroup
on almost every fibre of the exact group at almost every
component $d\in A$. This assertion about transport permits
torsion.
\end{theorem}

\begin{corollary}\label{cor:connectedgroups}
Suppose the exact groups of the weighted procedure in
Theorem~\ref{thm:types} are torsion-free almost surely. With
$B=\mathsf C(X|\mathcal H)$, every finite colouring of $X$ has
positive monochromatic probability in its weighted joining.
\end{corollary}
\begin{proof}
The groups in the theorem are then torsion-free. Apply
Theorem~\ref{thm:quasirec}.
\end{proof}

\subsection{A space of finite sets over the rotation factor}
Fix a type $A$. Write $Z$ for the Kronecker factor of $U$,
a compact metrizable abelian group with Haar measure $dz$
and translations by $\alpha(q)$ for $q\in D$ with dense image.
Write $z(u)$ for its coordinate. Recall the following
description of the ergodic decomposition of $\nu\otimes\nu$
on $U^2$. For a fixed difference $b\in Z$, take $z$ Haar,
then sample independently from the conditional laws on $U$
at $z$ and $z+b$. These are the ergodic components for almost
every $b$. Indeed the invariant subspace on the product is
spanned by paired eigenfunctions with opposite eigencharacters.
This follows for instance by viewing invariant kernels as
Hilbert--Schmidt operators commuting with the action. Their
singular spaces at nonzero singular values are finite-dimensional,
so spanned by eigenfunctions. Ergodicity makes each eigenspace
one-dimensional. The usual rotation representation follows by
taking a countable system of unit eigenfunctions as coordinates.
Their joint distribution is Haar on a coset of the image closure,
by invariance and ergodicity. Thus the invariant field on the
product is generated by the difference, giving the assertion.

The law of $(u_1,u_2)$ averaged over the components $d$ is
$\nu\otimes\nu$. Hence at almost every $d$ the pair law is
as above with $b=b(d)$ fixed, by uniqueness of ergodic
decomposition. In particular $b(d)$ has Haar distribution
before restriction to $A$. For each of the other pairs there is
also a fixed difference in a given ergodic component, though we
will use only the pair $1,2$.

Take $M=M_{12}$, $\zeta=\zeta_A$ as in Theorem~\ref{thm:types}.
We work on real $L^2(\zeta)$. For almost every $y=(u,l)\in Z_A$,
the probability kernel of $M$ has a density $\psi(y)$ with
respect to $\zeta$, bounded by $1/\rho(A)$. Indeed before
conditioning on $d\in A$ the second base point has law $\nu$
given the first. For a prescribed first label its unique
match on this event chooses just one label at the second point.
Thus for nonnegative tests we have the asserted domination by
counting on the second fibre. The kernel density can be chosen
jointly measurably by taking the density of the two-point law
with respect to $\zeta\otimes\zeta$. In particular
\[
 0<\|\psi(y)\|_2\le \rho(A)^{-1/2},\qquad
 Mf(y)=\langle f,\psi(y)\rangle .
\]
The values belong almost surely to the closed span
$\mathcal R$ of the ranges of $M,M^*$, by testing a countable
dense set in its orthogonal complement.

For a typical $d\in A$ put $K_d=K_{12}^d$.
On matched pairs under the lifted law at $d$ we have
\[
 \psi(y_2)=K_d^*\psi(y_1).
\]
Indeed for $f$ on a countable dense list,
$Mf(y_2)=K_d Mf(y_1)$ by the isometry assertion of
Theorem~\ref{thm:types}, and $K_d M=M K_d$ there and on the
orthogonal complement. The same calculation holds for
deterministic forward transport by $D$, with its Koopman operator
in place of $K_d$. Thus the points
\[
 w(y)=(z(u),\psi(y))\in
 \mathcal W=Z\times(\mathcal R\setminus\{0\})
\]
are moved by translations of $Z$ and orthogonal maps of
$\mathcal R$. Give $Z$ an invariant metric and use the product
metric with the Hilbert norm. Denote by $S_d$ and $S_q$
these isometries for matching at $d$ and for forward time $q$,
respectively. The $S_q$ commute with all of them. The family
$S_d$ is measurable in $d$ by the kernel assertion of
Theorem~\ref{thm:types} and separability.

Let $\lambda$ be the image of $\zeta$ on $\mathcal W$. It is
invariant under these isometries and locally finite. For the
latter assertion, near any nonzero vector choose $f$ with
$|\langle f,\psi\rangle|$ bounded below and use
$\int|\langle f,\psi\rangle|^2\,d\lambda=\|Mf\|_2^2$.
In each fibre over almost every $u$, the multiset of $\psi$
is discrete and closed away from zero, with finite multiplicities.
Indeed, for countably many dense $f$, the sums over the fibre
of the squares of these inner products are finite. The same
reasoning near each nonzero vector then applies within the
fibre. Choose also a strictly positive $f_0\in L^2(\zeta)$.
The scores $\langle f_0,\psi\rangle$ are positive at every
label of a typical fibre, and there are finitely many above
each positive threshold.

Call the labels with the same point $w$ a block. We claim
that the multiset of points and the relations among their
labels depend just on $z$, up to permutations within blocks.
Here a relation is an integer word in the labels giving the
constant line, with negative integers meaning conjugation.
These are measurable countable data. The labels of type $A$
generate a group of pairwise orthogonal lines, since they lie
in an exact group for a typical fixed $d\in A$. Each matching
at such a $d$ preserves all the relations, by the group
isomorphism property. Transport by $D$ preserves them as well.

To make the data precise, enumerate the points by decreasing
score, breaking ties measurably by a fixed Borel order, and
enumerate the members of each block. Record all truth values of
word relations as a binary sequence. For any fixed block sizes
one can choose a canonical sequence under the product of the
finite block permutation groups, by lexicographic minimization
in its compact orbit. This is measurable even with varying
block sizes, since any finite set of truth values involves only
finitely many blocks. One may use finite dummy entries for
missing indices. Two sequences have the same canonical form
exactly when the labelled tables are equivalent. A permutation
giving the canonical form, or any specified equivalence, can
also be chosen measurably by successive finite choices allowing
completion. Whether completion is possible can be tested on all
finite restrictions by compactness.

Fix one typical $d\in A$. The first multiset and its table
determine the second up to this equivalence by $S_d$, which
is invertible. The two base points are independent conditionally
on the two rotation points $z,z+b(d)$. Thus each of the two
data sets is almost surely deterministic given its own rotation
point. This proves the claim. Denote the resulting multiset
over $z$ by $\mathcal W_z$, and use the canonical choice of the
relations there. We have in particular
\[
 \lambda=\int_Z \sum_{w\in\mathcal W_z}\delta_w\,dz
\]
counting multiplicities. For each generating isometry, the
multisets and tables are carried to one another at almost all
$z$, with the indicated rotation shift, allowing permutations
within blocks. The null sets here can depend on the isometry.

\subsection{A discrete quotient from small motions}

Choose a compact subset of positive $\rho$-measure of the good
$d\in A$ on which $d\mapsto S_d$ is continuous, by Lusin's
theorem. Let $G$ be the subgroup generated by these $S_d$ and
all $S_q$, in $Z\times\mathrm O(\mathcal R)$ with the strong
operator topology on the orthogonal group. We use the group
itself, without taking its closure. It is second countable,
metrizable and $\sigma$-compact, by using finite products of
the compact generators, their inverses and the countably many
$S_q$. Every fixed $g\in G$ transports the multisets and tables
almost everywhere by the preceding result for the generators.
All such transport tests are jointly measurable in $(g,z)$.
Indeed check that the indicated maps of blocks are bijections
preserving sizes and that each finite list of word relations
and their converses admits the requisite within-block permutations.
These are countable tests with finite choices, sufficient by
compactness.

Let $\beta:G\to Z$ be the translation coordinate. Its image
contains a compact set of positive Haar measure, by the law
of $b(d)$. Hence it contains a neighbourhood of zero by taking
differences, and is all of $Z$ since it contains $\alpha(D)$.
We shall also use two consequences for any open subgroup
$G'\le G$ containing all $S_q$.
\begin{itemize}
\item $\beta(G')=Z$. Indeed $G'$ is $\sigma$-compact, as an
open subspace of a metrizable $\sigma$-compact space, and has
countable index by second countability. So $\beta(G')$ is
measurable of countable index, hence of positive measure, and
the same argument applies.
\item $\beta|_{G'}$ has a Borel section with image contained
in a compact subset of $G'$. Some compact subset has image
of positive measure. Taking differences and finitely many
translates gives a compact subset mapping onto $Z$. Select
inside it using successive choices of nested compact sets of
decreasing diameters meeting the desired fibre. The tests are
Borel since images of compact sets are closed.
\end{itemize}

Put $N=\ker\beta$. For almost every $z$ the entire group $N$
preserves the set of block points over $z$. Indeed a countable
dense subgroup does so simultaneously, and the set is closed
and discrete in $\mathcal W$. Also choose a section of $\beta$
as above. By Fubini, for almost every $z$ its values transport
the block list over $z$ to the corresponding lists over almost
every target rotation point. Fix one such $z$ with both
properties. The countably many $G$-orbits of the block points
at this $z$ therefore contain almost every block point.
Each orbit is a countable union of compact sets, hence Borel.

On any one of these orbits $\mathcal O$ there is $\delta>0$
such that
\[
    n\in N,\ w\in\mathcal O,\ nw\ne w
       \quad\Longrightarrow\quad d(nw,w)\ge\delta ,
\]
where $d$ denotes the metric on $\mathcal W$. At the chosen
reference point of the orbit this follows by discreteness.
The same bound holds everywhere by normality of $N$ and the
isometric action of $G$. Partition $\mathcal O$ into the
components for chains of steps shorter than $\delta/3$ inside
the orbit. These components are relatively open, thus Borel
and countable in number, and $G$ permutes them. Importantly,
if $n\in N$ fixes a point it fixes that whole component.
Indeed for a nearby point $w'$ and a fixed point $w$,
\[
 d(nw',w')\le 2d(w',w)<\delta ,
\]
so $nw'=w'$, and we iterate along a chain.

Take the labels in each such component as the countably many
families of the theorem. Fix two components $C_1,C_2$ and points
$w_i\in C_i$. Write $\Omega$ for the union of the two components
and all their $D$-translates. Take a symmetric open neighbourhood
$V$ of the identity in $G$ preserving both components individually
and small enough that every commutator of two members fixes
$w_1,w_2$. Indeed the components are relatively open, the
commutators lie in $N$, and the two point stabilizers are
open in $N$. Let $G'$ be generated by $V$ and the central
$S_q$. It is open and preserves $\Omega$. Each commutator from
$V$ fixes $\Omega$ pointwise by the chain argument and centrality.
Therefore $G'$ acts on $\Omega$ through an abelian group. Put
\[
 L_0=G'\cap N,\qquad
 J=\{g\in L_0:g|_\Omega=\mathrm{id}\},\qquad L=L_0/J .
\]
The subgroup $J$ is open in $L_0$, since fixing $w_1,w_2$ suffices.
Consequently $L$ is countable discrete abelian.

\subsection{Lifting the labels}
Choose a Borel section $s:Z\to G'$ as above. Restrict the lists
and tables to the blocks in $\Omega$. We may take a reference
point $z_0$ with both of the following properties.
\begin{enumerate}
\item Every element of $L$ preserves its restricted blocks and
table up to the within-block permutations.
\item For Haar-almost every $t\in Z$, the map $s(t)$ carries
the reference blocks and table to those at $z_0+t$ up to those
permutations.
\end{enumerate}
For the first use one lift in $L_0$ of each element of the
countable group $L$. For the second use Fubini for $s(t)$ and
the transport assertion for each fixed group element. Take also
the usual conull conditions on the reference point, including
that the table describes a group of orthogonal lines.

Write $M$ for the countable abelian group presented by the
reference labels and their word relations. Let $\widetilde L$
consist of pairs $(l,\phi)$ with $l\in L$ and $\phi$ an
automorphism of $M$ taking the generating labels bijectively
to one another with block map prescribed by $l$. Topologize
by discrete $L$ and pointwise permutation convergence.
The projection to $L$ is onto by property 1. Its kernel is
a closed subgroup of the product of the finite within-block
permutation groups, since preserving each word relation and
its converse is a closed condition. Thus $\widetilde L$ is
second countable locally compact with compact kernel.

By property 2, for almost every $u$ we can identify the reference
labels with those of $\Omega$ at $u$ by the map on blocks
induced by $s(z(u)-z_0)$ and by suitable finite permutations.
Choose these identifications measurably as above. They extend
to identifications of the generated groups. Pick measurable
phase representatives for the labels and use one word per
element of $M$ for representatives of all the lines. The
orthogonality follows from containment in the exact group for
almost every $d\in A$ on almost every fibre, by Theorem~\ref{thm:types}.

In these coordinates pullback by time $q$ is an automorphism
of $M$ whose block map is induced by
\begin{equation}\label{eq:sectionlift}
 s(z-z_0)^{-1} S_q^{-1} s(z+\alpha(q)-z_0)\in L_0,\qquad z=z(u).
\end{equation}
The induced automorphism and the class in $L$ of this element
form an element of $\widetilde L$. They obey the pullback
cocycle rule, since the middle sections cancel in composition
and actual pullback is functorial. Use
\[
 H=D\times\widetilde L,\qquad \Lambda=D\times L
\]
with first coordinate $q$ and action through the automorphism
of $M$. Define $\gamma(q)$ to have first coordinate $q$ and
second coordinate the class of $S_q^{-1}s(\alpha(q))$ in $L$.
The discrepancy between \eqref{eq:sectionlift} and this last
element in $L_0$ is a product of three section values or their
inverses, since $S_q$ is central. These products lie in a compact
subset of $L_0$, as $L_0$ is closed in $G'$ and the section has
relatively compact image. Thus they have finite image in $L$,
giving \eqref{eq:quasilift} and completing the proof of
Theorem~\ref{thm:connectedgroups}.

\begin{theorem}\label{thm:torsionreduction}
In Theorem~\ref{thm:types}, assume $(\mathrm S_\ell)$. Almost surely
the weighted exact groups have no elements of order $\ell$.
Consequently $(\mathrm S_\ell)$ for every prime $\ell$ implies
partition regularity for any finite number of colours.
\end{theorem}

\begin{proof}
For a fixed type and any pair of families from
Theorem~\ref{thm:connectedgroups}, restrict their transport
to $M[\ell]=\{v\in M:\ell v=0\}$. Proposition~\ref{prop:sigmamatch}
in characteristic $\ell$ rules out a match of nonzero order-$\ell$
labels in slots 2 and 3 of this group, regardless of the first
partner. Take the countable union over types, pairs of families and
labels. Every element of order $\ell$ in a typical exact group
would supply such a match, since matching is an isomorphism
preserving type. Thus almost surely these groups have no elements
of order $\ell$. Any element of finite order greater than one generates a subgroup
containing an element of prime order, so the result for all primes gives
Corollary~\ref{cor:connectedgroups}. For the passage to integer
colourings see the proof of Theorem~\ref{thm:allcolours} below.
\end{proof}

\section{Algebraic relations for multiplicative functions in positive characteristic}
\label{sec:sensors}

We now prove $(\mathrm S_\ell)$. We use a stronger statement
in which the multiplicative function and the coefficients may vary.
Fix a prime $\ell$ throughout. Let $k_N$ be algebraically closed
fields of characteristic $\ell$ and $\lambda_N:D\to k_N^\times$
homomorphisms. Write
\[
 f_N(t)=\lambda_N(|t|)\quad(t\in\mathbb Z\setminus\{0\}),\qquad
 f_N(0)=0 .
\]
Call the sequence diffuse if, for every fixed $C>0$,
\begin{equation}\label{eq:facemass}
 \max_{a\in k_N}\#\{t\in[-CN,CN]\cap\mathbb Z:f_N(t)=a\}=o(N).
\end{equation}
All statements allow $N$ to run through a subsequence.
A family of sets of integer tuples of length $m$ is called dense
if it has size $\gg N^m$ inside $[-CN,CN]^m$ for some fixed $C$,
along a subsequence. Constants in the definition may change
each time we pass to a dense family.

A \emph{face function} of $d$ integers is a $k_N$-valued function
of all but one of them. It may ignore more coordinates.
A list of such functions has bounded length, although their values
and their definitions can depend on $N$. We say a value $y$ is
\emph{determined algebraically} by a list $c$ on a family of sets
if
\begin{equation}\label{eq:algsensor}
 P_N(y,c)=0,\qquad P_N(U,c)\ne 0\quad\text{in }k_N[U]
\end{equation}
there, for polynomials $P_N$ of bounded total degree. The second
condition is pointwise. Coefficients may vary with $N$ and are
constant across the set at each $N$.

\begin{theorem}\label{thm:faces}
For a diffuse sequence and any fixed $d\ge1$, the value
$f_N(x_1+\cdots+x_d)$ cannot be determined algebraically by a
list of face functions on a dense family of sets.
\end{theorem}

The idea is to minimize the number of functions on one particular
face. Independent choices of the omitted coordinate then recover
all the information carried by that face, up to algebraic
extensions. The resulting array
of independent shifts realizes rational projective incidence.
Passing to differentials turns the integer indices into
coefficients in characteristic $\ell$. Multiplication of an
index by $\ell$ now forces a factorization through Frobenius.
Iterating produces a large inseparable degree. A separate incidence
argument lets us move a dilation from one axis to another. Applied
to two congruent primes, multiplicativity will force the same
degree to remain bounded.

\subsection{From a scalar relation to face functions}

\begin{corollary}\label{cor:scalarpositive}
For a diffuse sequence and any nonzero $a_{1,N},a_{2,N},a_{3,N}$
in $k_N$, the number of pairs $1\le n<m\le N$ satisfying
\[
 a_{1,N}\lambda_N(P_1)+a_{2,N}\lambda_N(P_2)
                  +a_{3,N}\lambda_N(P_3)=0
\]
is $o(N^2)$. In particular $(\mathrm S_\ell)$ holds.
\end{corollary}
\begin{proof}[Deduction from Theorem~\ref{thm:faces}]
Suppose there is a dense family of solutions. Use the two
rotations in the proof of Theorem~\ref{thm:derivative}. For fixed
Gaussian integers $\alpha,\beta$ of distinct odd prime norms there
are $\gg N^2$ points $w\in[-N,N]^2\cap\mathbb Z^2$ on a subsequence
such that both $\alpha w$ and $\beta w$ are solutions, identifying
the plane with $\mathbb C$. At each of the two points divide the
equation by the value of $\lambda_N$ at the corresponding prime
norm. Subtraction cancels the common term
$a_{3,N}\lambda_N(|w|^2)$. We obtain
\begin{equation}\label{eq:fourprod}
 \sum_{j=1}^4 b_{j,N} f_N(L_{2j-1}(w)) f_N(L_{2j}(w))=0,
 \qquad b_{j,N}\ne0 ,
\end{equation}
with the eight pairwise nonproportional integral linear forms
described after \eqref{eq:eightlines}. All their values are
nonzero. This reasoning applies also when $\ell=2$, since
$\lambda_N(2)$ is a unit.

For $j=2,\ldots,8$ choose $v_j\in\mathbb Q^2$ with $L_j(v_j)=0$
and $L_1(v_j)=1$. The map $V(t)=\sum_{j=2}^8 t_jv_j$ has rank
two. There is a fixed integer $M>0$ such that each of the above
points $w$ gives $\gg N^5$ integer tuples $t$ of size $O(N)$ with
$V(t)=Mw$. Indeed, clear denominators in a rational right inverse
and add integral combinations of five independent integral kernel
vectors with coefficients in $[N]$. The relation \eqref{eq:fourprod}
holds at $Mw$ by homogeneity. There $L_1(Mw)=\sum t_j$ and each
$L_j(V(t))$ for $j\ge2$ is independent of $t_j$. Use
$f_N(L_j(V(t)))$ as a face function, assigning arbitrary values
where its argument is nonintegral. The coefficient of the first
value in \eqref{eq:fourprod} is nonzero. This contradicts
Theorem~\ref{thm:faces} with $d=7$.

Finally, a fixed homomorphism into the multiplicative group of
\emph{any} field of characteristic $\ell$ without the finite-value
property satisfies \eqref{eq:facemass}.
Indeed otherwise use Lemma~\ref{lem:fixedatom} on an interval
of comparable length, observing that signs at most double the
multiplicity of a nonzero value.
This proves $(\mathrm S_\ell)$.
\end{proof}

\subsection{Grids and generic samples}

A \emph{generic sample} of integer tuples in fixed boxes of
size $O(N)$ means an ultrafilter on those tuples together with
their index $N$, excluding every family of relative size $o(1)$.
We may impose any conditions whose finite subsystems each hold
on a dense family, by the finite intersection property. Evaluate
the functions at this sample in the ultraproduct of $k_N$.
If a value is algebraic over the field generated by any collection
of these evaluations, it has a single witness
\eqref{eq:algsensor} in finitely many of the functions on a dense
family. Indeed clear denominators and transfer the resulting
polynomial identities and nonvanishing conditions. In particular
we can then freeze any chosen subset of the integer variables
by averaging, still retaining density in the remaining variables.

We use three elementary facts about bounded-degree determinations
over an algebraically closed field $k$. Bounds may depend on the
fixed tuple lengths.

\smallskip\noindent
\emph{Composition.}
One may eliminate any bounded number of intermediate entries.
Suppose $P(t,X)=0$ and $Q(y,t,X)=0$, with the pointwise
nonvanishing conditions in \eqref{eq:algsensor}. Cut $P$ off at
its actual degree in the first variable after evaluation of $X$.
Form
\[
 R(U,s,X)=\operatorname{Res}_{T}
        \big(P(T,X),Q(U,T,X)+s\big).
\]
At the given $X$, this is a nonzero scalar times the product
of $Q(U,t_i,X)+s$ over the roots of $P(T,X)$ with multiplicity.
Take the lowest coefficient in $s$ that remains nonzero as a
polynomial in $U$ at that $X$. It contains the factor $Q(U,t,X)$,
so gives the required determination of $y$ by $X$. The Sylvester
determinant bounds the resulting total degree by $2D^2$ if both
original degrees are at most $D$. Eliminate intermediate entries
in reverse order.

\smallskip\noindent
\emph{Reversal.}
If $X,Y$ are each algebraically independent tuples of length $r$
and $Y$ is determined by $X$ with degree bound $D$, the reverse
determination has bounded degree too. For each $Y_j$ let $a_j(X)$
be the actual leading coefficient and $d_j$ the degree in
$Y_j$ of its equation. Put $L=D^r(rD+1)^r$. Fix $i$ and take the
$(L+1)^{r+1}$ monomials in $X_i,Y_1,\ldots,Y_r$ with all exponents
at most $L$. Multiply them by $(\prod_j a_j(X))^L$, and use the
equations to reduce the degree in each $Y_j$ below $d_j$. This
costs at most $L$ factors of each $a_j$ and leaves the total
degree in $X$ at most $(rD+1)L$. The results therefore span a
space of dimension at most
\[
        D^r((rD+1)L+1)^r \le L(L+1)^r.
\]
A nontrivial linear relation over $k$ among the original monomials
now determines $X_i$ by $Y$, since the coordinates of $Y$ are
algebraically independent.

\smallskip\noindent
\emph{Descent.}
If $k(X,Y)$ and $k(B)$ are linearly disjoint over $k$,
a determination of $Y$ by $X$ over $k(B)$ descends to one
over $k$ of no greater degree. Expand the witness coefficients
in a $k$-basis of their span in $k(B)$. Linear disjointness
makes each component vanish at the designated entry of $Y$,
and at least one component remains a nonzero polynomial in the
target variable.

We also use the following consequence of multidimensional
Szemer\'edi.
\begin{lemma}\label{lem:gridshift}
Given a dense family $E_N$ of $m$-tuples and any finite list of
integral linear maps $A:\mathbb Z^a\to\mathbb Z^m$, there is a
dense family of $(w,h)$ with $w\in E_N$ and
$w+Ah\in E_N$ simultaneously for all the maps. The components
of $h$ may be required to be positive and at most $N$.
\end{lemma}
\begin{proof}
First suppose $a=1$. Include zero among the prescribed directions.
By the finite multidimensional Szemer\'edi theorem
of Furstenberg and Katznelson~\cite{FK}, a sufficiently dense subset
of $[M]^m$ contains a translate of a positive integral dilate of
this pattern, for a sufficiently large fixed $M$. More explicitly,
for any $1\le h_0\le N/M$ count the copies $b+h_0[M]^m$ with
$b$ in a box of radius $(C+2)N$ where $E_N\subset[-CN,CN]^m$.
Summing the number of hits over $b$ gives $M^m |E_N|$, so
$\gg N^m$ choices have density bounded below independently of
$M$. Choose $M$ for this lower bound. Each such copy gives a
desired configuration with step $h=h_0 j$, $1\le j\le M$,
taking $j=1$ for a trivial pattern. Each $(w,h)$ arises
$O_M(1)$ times, by fixing $j$ and the initial point in $[M]^m$.
This gives $\gg N^{m+1}$ configurations. For more variables
first impose the shifts from the first column of each map,
then apply the same argument to the resulting dense family
of $(w,h_1)$, shifting only $w$ by the second columns. Iterating
allows even all combinations of the columns.
\end{proof}

\subsection{Two facts about fields indexed by integer vectors}

Let $k$ be algebraically closed of characteristic $\ell>0$ (see~\cite[Tag 09HD]{Stacks} for background on purely inseparable extensions), and
write $\operatorname{acl}$ and $\operatorname{sc}$ for algebraic
and separable algebraic closures in a common algebraically closed
overfield, always including $k$. Rank is transcendence degree over $k$.
Independence of fields means rank additivity on finite tuples,
one per index in any finite subfamily. We use that over an algebraically
closed base, independent fields and also their algebraic closures
are linearly disjoint. Indeed for finitely generated subfields the
tensor product is a domain by geometric integrality
(\href{https://stacks.math.columbia.edu/tag/05P3}{Stacks Project,
Tag 05P3}), and the map to the compositum is injective by
dimension, using finitely generated subalgebras and localizing.
Pass to unions for general fields.

For nonzero vectors $u$ of the
lattice $\Lambda=\mathbb Z^3$
suppose we have tuples $Z_u$ of transcendence degree $r$,
with $A_u=\operatorname{acl}(Z_u)$. Assume the following.

\begin{itemize}
\item independent vectors over $\mathbb Q$ give independent fields,
\item $Z_u,Z_{-u}$ generate the same field and $Z_{u+v}$ has
degree at most $D$ over $k(Z_u,Z_v)$ whenever the indices are nonzero.
\end{itemize}
Every list has rank $r$ times the rational rank of its indices,
by addition and clearing denominators.

\begin{lemma}\label{lem:frobslopes}
Put $C=\lceil\log_\ell D\rceil$. For $\ell\nmid n$ and
$\ell^M\mid m\ne0$, with $M>2C$,
\[
 [k(Z_{nu},Z_{mu}):k(Z_{mu})]\ge \ell^{r(M-2C)}.
\]
\end{lemma}
\begin{proof}
Write $B_u=\operatorname{sc}(Z_u)$ and $F^{[j]}=F^{\ell^j}$,
allowing negative $j$. We first construct separably closed fields
\begin{equation}\label{eq:adjustfrob}
 B_u^{[C]}\subset P_u=P_{-u}\subset B_u^{[-C]},\qquad
 P_{u+w}\subset\operatorname{sc}(P_uP_w)\quad(u,w\text{ independent}).
\end{equation}

We use three field calculations. For the first, an element
of degree at most $D$ over a field $F$ has $\ell^C$-th power
separable over $F$, by separating off the inseparable degree.

\smallskip\noindent\emph{Detecting separability by coefficients.}
For independent algebraically
closed fields $A,H$ and a tuple $z$ algebraic over $AH$, there
is a finite list $L\subset A$ detecting separability as follows.
For any algebraically closed $A'\supset A$ independent of $H$
and any separably closed $P\subset A'$ with $A'/P$ algebraic,
\[
 z\in\operatorname{sc}(PH)\quad\Longleftrightarrow\quad L\subset P.
\]
Indeed the minimal polynomials of the entries over $AH$ remain
irreducible over $A'H$, since $A'$ and $\operatorname{acl}(AH)$
are linearly disjoint over $A$. Their coefficients
must and need only lie in $PH$, since $A'H$ is perfect and purely
inseparable over $PH$. Indeed adjoining purely inseparable
elements leaves every irreducible separable polynomial irreducible.
Conversely the minimal polynomials over $A'H$ are separable since
$A'H$ is perfect.
Write each coefficient as a quotient of
$A$-linear combinations of a finite $k$-independent list in $H$.
Take for $L$ the entries of the reduced row echelon matrices of
the linear relations over $A$ among that list and its multiples
by the coefficient. Any nonzero relation recovers the quotient.
The matrices are unchanged over $A'$ and, for coefficients in
$PH$, are computed already over $P$ by linear disjointness.

\smallskip\noindent\emph{Intersecting fields.}
For independent separably closed fields $P,Q$
that are separable closures of finitely generated fields,
and an algebraically closed $H$ independent of both jointly, we use
\[
 \operatorname{sc}(P\overline Q H)
 \cap\operatorname{sc}(\overline P Q H)=\operatorname{sc}(PQH),
 \qquad \overline P\cap\operatorname{sc}(PH)=P ,
\]
where bars mean algebraic closure. To see this, choose separating transcendence bases
$\mathbf t,\mathbf z$ of the two finitely generated fields.
These are $\ell$-bases of $P,Q$, and their union is an
$\ell$-basis of $\operatorname{sc}(PQH)$. In fact the latter
is separable algebraic over $H(\mathbf t,\mathbf z)$, and the
differentials of the variables give a basis before and after
a separable algebraic extension
(\href{https://stacks.math.columbia.edu/tag/07P2}{Stacks Project,
Tag 07P2} for the $\ell$-basis criterion). Thus adjoining all
$\ell^j$-th roots of the entries of $\mathbf t,\mathbf z$ gives
degree $\ell^{j(|\mathbf t|+|\mathbf z|)}$. The two sets of
roots generate linearly disjoint extensions. Taking their unions
proves the intersection assertions, since perfecting a field
just adjoins all these roots of its own basis. For the second
assertion the same monomial bases over $P$ remain independent
over $\operatorname{sc}(PH)$.

\smallskip\noindent\emph{Construction of the fields $P_u$.}
For any finite union $W$ of rational affine planes covering $\mathbb Q u$,
take the lists $L$ just constructed for $A=A_u$, $H=A_v$,
$z=Z_{u+v}$ for every $v\notin W$. Their separable closure
has rank $r$ by independence of $Z_{u+v}$ from $A_v$, since
the coefficients of the minimal polynomials use only the lists
and $A_v$. It lies in $B_u^{[-C]}$ by the degree bound, since
$Z_{u+v}^{\ell^C}$ is separable over $k(Z_u,Z_v)$, so the
list criterion applies with $P=B_u^{[-C]}$. Conversely
take the separable closure $P$ of just one list. This already
has rank $r$, and $Z_{u+v}\in\operatorname{sc}(P A_v)$.
Now $Z_u$ has degree at most $D$ over $k(Z_{u+v},Z_v)$ by
subtraction. Hence
$Z_u^{\ell^C}\in A_u\cap\operatorname{sc}(P A_v)=P$,
giving the lower bound $B_u^{[C]}\subset P$.
All intermediate separably closed fields between the two bounds
are separable closures of finitely generated fields. Indeed
$B_u^{[-C]}/B_u^{[C]}$ is finite by the $\ell$-basis calculation,
so one can adjoin finitely many generators to the lower field.
As $W$ increases these fields decrease, hence stabilize by
finite degree. Take the stable field as $P_u$.

For independent $u,w$ choose $v$ outside a sufficiently large
finite union of affine planes, so $u,w,v$ are independent and
$w+v,u+v$ avoid the exceptional planes for $u,w$ respectively. Then
\[
 Z_{u+w+v}\in\operatorname{sc}(P_u A_{w+v})
                 \cap\operatorname{sc}(P_w A_{u+v})
 \subset\operatorname{sc}(P_uP_w A_v).
\]
Apply the list criterion for $A_{u+w},A_v$, enlarging the first
field to $\operatorname{acl}(A_uA_w)$ and using
$P=\operatorname{sc}(P_uP_w)$. Thus every list for $u+w$ outside
these finitely many exceptional planes lies in $P$. This gives
\eqref{eq:adjustfrob}. The sign equality follows by replacing
$(u,v)$ by $(-u,-v)$, since the condition determining a list
is unchanged when replacing $Z_{u+v}$ by $Z_{-u-v}$.
Indeed the separable closures of the two lists have full
rank in $A_u$, so either one can serve as $P$ in the criterion,
and must contain the other list.

\smallskip\noindent\emph{Passing to differentials.}
We have $P_{ju}\subset P_u$ for every nonzero integer $j$.
Indeed $P_{ju+v}\subset\operatorname{sc}(P_uP_v)$ by repeated
addition for an independent $v$. Subtract $v$ and intersect
with $A_u$. For three independent $a,b,c$ put
$S=\operatorname{sc}(P_a P_b P_c)$. For indices in their integer
span let $V_u$ be the span of the differentials of $P_u$ in
$\Omega_{S/k}$. Thus $V_a,V_b,V_c$ are complementary $r$-spaces.
For independent $u,v$ any two of $V_u,V_v,V_{u+v}$ have the same
sum by \eqref{eq:adjustfrob}. Indeed differentiating a separable
minimal polynomial puts the differential of its root in the
span of the differentials of the coefficients.
Identify the three coordinate spaces
so $V_{a+b},V_{a+c}$ are the two diagonals, possible since each
has dimension at most $r$ and projects onto both summands.
Then $V_{b-c}$ is the antidiagonal by intersecting
$V_{a+b}+V_{a+c}$ with $V_b+V_c$. Inductively
\[
 V_{ja+b}=\{(jt,t,0)\},\qquad V_{ja+b-c}=\{(jt,t,-t)\}.
\]
Indeed intersect $V_{ja+b}+V_c$ with $V_a+V_{b-c}$ for the
second equality, then $V_{ja+b-c}+V_{a+c}$ with $V_a+V_b$
for the first at $j+1$. Each space projects onto $V_b$.

It follows that $V_{ja}=V_a$ if $\ell\nmid j$ and $V_{ja}=0$
otherwise, since $V_{ja}\subset V_a$ and
$V_{ja}+V_b=V_{ja+b}+V_b$. Thus $P_{ja}=P_a$ in the first
case. Indeed $P_a/P_{ja}$ is finite purely inseparable
since both are separably closed of the same rank and $P_a$ is
the separable closure of a finitely generated field. Adjoining
its generators to $P_{ja}$ already gives $P_a$. Now
full rank gives $P_{ja}P_a^\ell=P_a$ by the $\ell$-basis
criterion. Iterating gives equality of the fields. In the
second case $P_{ja}\subset P_a^{[1]}$ by the kernel of the
differential
(\href{https://stacks.math.columbia.edu/tag/031W}{Stacks Project,
Tag 031W}). Here the differentials of an $\ell$-basis of
$P_a$ stay independent in $S$ by the same disjoint-bases
calculation.
Iterating with arbitrary $a$
gives $P_{mu}\subset P_u^{[M]}=P_{nu}^{[M]}$.
By \eqref{eq:adjustfrob}, $B_{mu}\subset B_{nu}^{[M-2C]}$.
The latter field has index $\ell^{r(M-2C)}$ in $B_{nu}$,
which remains purely inseparable over it and is generated over
it by $Z_{nu}$ by separability. This gives the bound.
\end{proof}

\begin{lemma}\label{lem:transferaxes}
Suppose we have a two-axis array $Z_{u,v}$ as above separately
on each axis. Suppose also that a $3$ by $3$ grid of independent
choices on each axis has joint rank $9r$. For $n>0$ and any
$u,v$, there is a tuple $Y$ independent of $Z_{u,v}$ such that,
over $k(Y)$, $Z_{nu,v}$ and $Z_{u,nv}$ are connected by four
successive additions of entries of $Y$ on single axes.
\end{lemma}
\begin{proof}
Take $u,v$ nonzero and extend them to bases over $\mathbb Q$
with integral vectors, writing $s,t$ for the respective second
basis vectors. Rational directions
are allowed when discussing algebraic closure by clearing
denominators. Pair the spaces by a nonsingular bilinear form
with matrix
\[
 \begin{pmatrix}1&n\\n&-n\end{pmatrix}\oplus(1).
\]
Take as $Y$ the entries at
\[
 (nu-s,v),\quad(s,v+t),\quad(u+s,t),\quad(u,nv-t).
\]
These are orthogonal pairs for the displayed form. Subtract
the first in the first axis from $(nu,v)$ to reach $(s,v)$.
Using the second, then the third, then the fourth, reach
$(s,t)$, $(u,t)$ and $(u,nv)$ in turn, allowing signs as in
the hypotheses.

Indeed all entries on orthogonal pairs together are independent
of $Z_{u,v}$. Choose dual bases $a_i,b_i$ starting with $u,v$, possible
since their pairing is one.
The orthogonal entries are algebraic over just eight of them,
at $(a_i,b_j)$ for $i\ne j$ and
$(a_1+a_i,b_1-b_i)$ for $i=2,3$. To see this view the two
projective planes as points and lines, with orthogonality
meaning incidence. If two flags at a point or on a line are
known, all there are known by rational linear combinations
on one axis. The eight flags give all flags at the three
coordinate points and on the three coordinate lines, hence
also at the two extra points $a_1+a_i$. Points and lines
thus obtained are closed under joins and meets. In the chart
$[1:x:y]$ we have the origin, both unit steps and the two
directions at infinity. Horizontal and vertical lines and
the diagonals of the unit square give the integer grid by
translation. Intersecting lines from the origin through
integer points with $x=1$ gives all rational heights,
hence all rational points and lines.
Adding $(a_1,b_1)$ now recovers both other diagonal entries,
by using the two extra flags and off-diagonal entries.
The full grid has rank $9r$, proving the independence.
\end{proof}

\subsection{One minimal face}

Suppose Theorem~\ref{thm:faces} fails. For this diffuse sequence
take the least possible $d$ along any subsequence, allowing
arbitrary fixed bounds in the definition. We have $d\ge2$ by
\eqref{eq:facemass}. Put $b=d-1$, $X=(x_1,\ldots,x_b)$,
$z=x_d$, $S(X)=\sum_{i\le b}x_i$, and
$Y(X,z)=f_N(S(X)+z)$. On a dense family $E_N$ suppose $Y$ is
determined algebraically by lists
\[
 F(X),\quad G_i(X_{\widehat i},z)\quad (1\le i\le b),
\]
of lengths $r,s_i$, where $X_{\widehat i}$ omits $x_i$.
Minimize only $r$. Each length is positive, since otherwise we
could freeze the corresponding omitted variable, translating one
remaining variable to absorb its value.

We first arrange that each $G_i$ can be eliminated using finitely
many additional evaluations. There is a dense family
$\widetilde E_N$ of tuples $(X,z,\mathbf a)$ over $E_N$,
where $\mathbf a=(a_{ij}:1\le i\le b,1\le j\le s_i)$, with
the following properties. For each $i$ write $a_j=a_{ij}$,
$a_0=x_i$ and $X_j$ for $X$ with $x_i$ replaced by $a_j$.
Then
\begin{equation}\label{eq:probetwo}
 (X_j,z),\ (X,z+a_j-x_i)\in E_N\qquad (0\le j\le s_i).
\end{equation}
Moreover $Y(X,z)$ is determined algebraically by the original
lists other than $G_i$ at all $(X_j,z)$, together with
$Y(X_j,z)$ for $1\le j\le s_i$.

Indeed append the parameters one axis at a time. With $s=s_i$
use Lemma~\ref{lem:gridshift} on the current family to impose
membership simultaneously under
\[
 (x_i,z)\longmapsto(x_i+u_j,z+u_k-u_j)
              \qquad(0\le j,k\le s),
\]
with $u_0=0$ and $s$ new variables, fixing all earlier
parameters. At a generic sample the $s+1$ outputs with $k=j$
are algebraic over the same $s$ entries of $G_i$ together
with the other lists and polynomial coefficients. Hence one
output is algebraic over the others and these data excluding
$G_i$. Fix that index $j$ and a witness on a dense family.
Recenter $x_i$ at $x_i+u_j$ and take the other positions as
the $a_{il}$, an invertible change since $u_0=0$.
The memberships with $k=j$ and with the recentered first
index give \eqref{eq:probetwo} and preserve the earlier
conclusions.

\subsection{An array with two dilation laws}

For arbitrarily large $M$ take a unit class modulo $\ell^M$
in which the primes have divergent reciprocal sum, possible
by the divergence over all primes. Choose distinct primes $p,q$
in this class and a dense family of $(X,T,\mathbf a)$ with
\[
 (X,\delta T-S(X),\mathbf a)\in\widetilde E_N
                       \qquad(\delta=p,q).
\]
Indeed in the variables $(X,y=S(X)+z,\mathbf a)$ count the
prime divisors of $y$ from a fixed finite set of such primes
of large reciprocal sum $H$. On a surrounding box the count
has mean $H+o(1)$ and variance at most $H+o(1)$ by the Chinese
remainder theorem. Thus the sum of the sizes of the preimages
under $y=\delta T$ exceeds twice the surrounding box size for
$H$ large enough in terms of the density. Some fixed pair
has dense overlap on a subsequence.

Add variables $t_j\in[N]$ for $1\le j\le r$ and
$h_i\in[N]^3$ for $1\le i\le b$. Write $H_i=pq h_i$,
$z_{\delta j}=\delta(T+t_j)-S(X)$. Take a generic sample with
\begin{equation}\label{eq:genericface}
 (X+L(H), z_{\delta j}+L_0(H),\mathbf a)\in\widetilde E_N
\end{equation}
for both primes, every $j$ and all integral linear maps $L,L_0$
to $\mathbb Z^b,\mathbb Z$ respectively.
For any finite list use Lemma~\ref{lem:gridshift} on the
overlap with shifts
$\Delta X=L(H)$, $\Delta T=t_j+(L_0(H)+S(L(H)))/\delta$
and $\Delta\mathbf a=0$, which are integral by design.

In the ultraproduct let $K$ be the algebraic closure of the
field generated by evaluations of all functions missing one
whole vector $h_i$. For indices $v=(v_i)_{i\le b}$,
$v_i\in\mathbb Z^3\setminus\{0\}$, put
\[
 W(v)=(v_i\cdot H_i)_{i\le b},\quad U_v=F(X+W(v)),\quad
 Y_{\delta,v}=(Y(X+W(v),z_{\delta j}))_{j\le r}.
\]
We need the following facts over $K$. All degree bounds are
independent of the primes and indices.

\paragraph{Independence and bounded degrees.}
Each $Y_{\delta,v}$ has transcendence degree $r$.
Otherwise one entry is algebraic over the others and functions
missing whole vectors $h_i$, since dependence persists on
removing the algebraic closure in $K$. Take a witness on a
dense family. Freeze $X,T,\mathbf a$, all $t_k$ except the
selected $t_j$, and in each $h_i$ all but one coordinate
with nonzero coefficient in $v_i$. Use the free coordinates
\[
          X'=X+W(v),\qquad z'=z_{\delta j}.
\]
This is an injective change into a box of size $O(N)$, as
the primes and indices are fixed before sampling. On its
dense image in $E_N$ the other $r-1$ outputs depend on $X'$
alone. Every function missing $h_i$ misses $x'_i$ and can be
assigned to list $G_i$, extending arbitrarily off the coordinate
images. This contradicts minimality of $r$.
The original witnesses give bounded-degree determinations of
$Y_{\delta,v}$ by $U_v$, since each $G_i$ misses $h_i$.
Thus the two tuples are interalgebraic with both
determinations of bounded total degree, by reversal.

Take three independent choices of $v_i$ on each axis.
All the tuples $U_v$ on the resulting grid are jointly
independent. Otherwise an entry of one tuple is algebraic
over the rest and the generating functions of $K$.
Again take a witness and make the preceding change with
the indices of that tuple and $\delta=p$, except that
on each axis $i$ we first change $h_i$ to the three values of
$x_i+v_i\cdot H_i$ and then freeze the other two.
The change is injective by independence. Every other tuple
misses at least one $x'_i$,
so the chosen entry of $F(X')$ is determined by its other
$r-1$ entries and functions each missing one $x'_k$. Together
with the original witness on $E_N$ this gives an algebraic
determination of $Y(X',z')$ using just $r-1$ entries on the
chosen face. Formally take another generic sample of this dense
image to apply transitivity and clear denominators. This too
contradicts minimality.

\paragraph{Addition on each axis.}
Fix all but $v_i=u$, writing $U(u)=U_v$.
For $u,u',u+u'\ne0$, $U(u+u')$ has a determination of bounded total degree over
$K(U(u),U(u'))$. To see this let $X(t)$ be $X$ with the fixed
shifts $v_k\cdot H_k$ for $k\ne i$ and shift $t$ on axis $i$.
Write $t=u\cdot H_i$, $t'=u'\cdot H_i$, $z=z_{pj}$.
For each $j$ recover
\[
       Y(X(t+t'),z)=Y(X(t),z+t').
\]
Apply the elimination of $G_i$ at $(X(t),z+t',\mathbf a)$,
available by \eqref{eq:genericface}. Here $F(X(t))=U(u)$
and each retained $G_k$ misses $h_k$ even at $z+t'$.
At an additional position $a=a_{il}$ the list $F$ misses $h_i$.
The additional output there equals
\[
           Y(X(t'),z+a-x_i)
\]
by equality of sums. This last input is in $E_N$ by
\eqref{eq:probetwo} applied at $(X(t'),z+t',\mathbf a)$.
Its last coordinate is independent of the $h_k$, so the
original presentation determines the additional output over
$U(u')$ with bounded degree. Apply composition to recover
all the outputs and then $U(u+u')$ using the reverse bound.

\paragraph{Simultaneous dilation.}
The two tuples $U_{pv}$ and $U_{qv}$ determine one another
with bounded total degree. Indeed
\[
 (Y_{\delta,\delta v})_j
 =\lambda_N(\delta)f_N\big(T+t_j+S(W(v))\big)\quad(\delta=p,q),
\]
where the first factors lie in $K^\times$. Thus the output
tuples determine one another linearly, and the claim follows
from the preceding bounds.

\paragraph{Contradiction.}
Replace each $U_v$ by the tuple $Z_v$ of all $2^b$ sign variants
of its indices. Each $Z_v$ is determined by $U_v$ with bounded
total degree. Indeed on one axis take independent $u,w$. The pair
$(U(-u),U(u+w))$ determines $(U(w),U(u+w))$ with bounded degree
by addition. Each pair has $2r$ independent entries, so reversal
and composition show that $U(-u)$ is determined by $U(u),U(w)$
with bounded degree. Repeat with a third independent vector $w'$.
The two algebraic closures intersect in
$\operatorname{acl}(U(u))$ by the joint rank $3r$. Thus
$K(U(u),U(-u))$ and $K(U(w))$ are independent, hence linearly
disjoint over $K$. Descent gives the determination of $U(-u)$
by $U(u)$ with bounded degree. Apply this on each axis to
obtain the claim. In particular $Z_v$ has rank $r$.

The arrays $Z$ satisfy both field lemmas, with a common degree
bound $D$. In fact each sign variant of a sum is obtained
by adding the two correspondingly signed inputs. Hence the
determinations also have uniformly bounded total degree.
Moreover for any positive integer $n$, on any two axes
$Z_{nu,v}$ and $Z_{u,nv}$ determine one another with bounded
total degree independently of $n$. The four additions of
Lemma~\ref{lem:transferaxes} give both determinations over
$K(Y)$ by composition. The pair of tuples is algebraic over
$K(Z_{u,v})$ by repeated integer additions, with no uniform
degree needed here. Thus the joint field of the pair is
independent of $K(Y)$ over $K$. Use linear disjointness and
descent to obtain both bounds over $K$.

Fix $e=e_1$ and use $Z(j)=Z_{je,e,\ldots,e}$. By moving each
prime factor to the first axis and applying simultaneous dilation,
$Z(p^b)$ and $Z(q^b)$ determine each other with bounded total
degree. Their difference in the index gives $Z(p^b-q^b)$,
again with bounded total degree over $Z(p^b)$. To bound the
degree in reverse, first restrict the last determination to the
unsigned tuples $U$, using composition and the bounded
determination of each sign tuple by its unsigned one. Apply
reversal to the two length-$r$ tuples of rank $r$, then
recover the sign tuple again by composition. This contradicts Lemma~\ref{lem:frobslopes}
for large $M$, since $p\equiv q\pmod{\ell^M}$. This proves
Theorem~\ref{thm:faces}.

\section{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:allcolours}]
Corollary~\ref{cor:scalarpositive} establishes $(\mathrm S_\ell)$
for every prime. Thus Theorem~\ref{thm:torsionreduction} excludes
torsion for the weighted joining in every ergodic system, with
$B=\mathsf C(X|\mathcal H)$. Corollary~\ref{cor:connectedgroups}
gives positive monochromatic probability in this joining.

If \eqref{eq:allcolours} failed, pass to the factor generated by
the countably many translates of the colouring, and choose
$N_j\to\infty$ along which the mean is summable. On almost every
ergodic component the mean still tends to zero along these $N_j$.
Fix such a component and call its averages $\epsilon_j$.
Use one common sequence of sizes for the innermost weighted limit,
\[
 D_j=\min(\sqrt{N_j},\epsilon_j^{-1/4}),\qquad
 M_j=\lfloor N_j/D_j\rfloor ,
\]
with $\epsilon_j^{-1/4}=+\infty$ at a zero mean.
Both sizes tend to infinity. For each fixed grid the map
from the weighted support of side $M_j$ is eventually injective
into the triangle of side $N_j$. The weights are $O_L(M_j^{-2})$
after normalization, so the monochromatic probability on this
grid is $O_L(D_j^2\epsilon_j)=o(1)$. The successive outer
limits are still zero. This contradicts
the weighted conclusion.

Finally, by a compactness and correspondence argument (cf.~\cite{Furstenberg}), an avoiding colouring of the integers would yield an
avoiding colouring of $D$. Indeed every finite subset can be
coloured by clearing denominators with a common multiplier, so
compactness gives a simultaneous colouring. These avoiding
colourings form a nonempty closed shift-invariant subspace of
the compact space of all colourings of $D$. The abelian group
$D$ preserves some probability measure there by amenability.
Testing \eqref{eq:allcolours} with the colour at $1$ gives a
contradiction since each $(P_1,P_2,P_3)$ is Pythagorean.
\end{proof}

\begin{corollary}\label{cor:syndeticall}
If finitely many translates of a measurable set $A$ cover a
probability-preserving $D$-system up to null sets, then
\[
 \liminf_{N\to\infty}\mathbb E_N
 \,\mu(T_{P_1}^{-1}A\cap T_{P_2}^{-1}A\cap T_{P_3}^{-1}A)>0 .
\]
\end{corollary}
\begin{proof}
Partition the space measurably into subsets of the translates.
Each monochromatic term for this partition is bounded by the
displayed intersection measure by commutation and invariance.
Apply Theorem~\ref{thm:allcolours} and divide by the number
of translates.
\end{proof}

\end{document}